\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage[width=157mm,height=239mm,headheight=14pt,headsep=6mm,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{link}{RGB}{21,69,99}
\usepackage[colorlinks=true,allcolors=link,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Central orders and localization ranks for abelian twists of geometric Galois representations},
 pdfauthor={Wenxuan Chen},pdflang={en},
 pdfsubject={Central orders, localization ranks and Mazur's growth number conjecture}}
\usepackage{bookmark}
\usepackage{needspace}
\AddToHook{cmd/section/before}{\par\Needspace{7\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{5\baselineskip}}
\AddToHook{env/mainthm/before}{\par\Needspace{7\baselineskip}}
\AddToHook{env/theorem/before}{\par\Needspace{5\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{4\baselineskip}}
\AddToHook{env/corollary/before}{\par\Needspace{5\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{5\baselineskip}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\atc}[2]{\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/The-arithmetic-tensor-curve-December-30-2026/#1/paper.tex}{#2}}
\newcommand{\artinlink}[1]{\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/Artin-twists-and-the-equivariant-Birch-and-Swinnerton-Dyer-conjecture-December-25-2026/build/main.tex}{#1}}
\newcommand{\Qp}{\Q_p}
\newcommand{\Qb}{\overline{\Q}}
\newcommand{\Qpb}{\overline{\Q}_p}
\newcommand{\Zp}{\Z_p}
\newcommand{\Dd}{D_{\dR}}
\newcommand{\Dcris}{D_{\mathrm{cris}}}
\newcommand{\Ga}{\Gamma}
\newcommand{\La}{\Lambda}
\newcommand{\one}{\mathbf 1}
\newcommand{\fH}{H^1_f}
\newcommand{\locp}{\operatorname{loc}_p}
\newcommand{\wk}{\mathop{\bigwedge}\nolimits}
\newcommand{\vp}{v_p}
\newcommand{\Q}{\mathbf{Q}}
\newcommand{\C}{\mathbf{C}}
\newcommand{\Z}{\mathbf{Z}}
\newcommand{\A}{\mathbf{A}}
\newcommand{\R}{\mathbf{R}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\Iw}{\mathrm{Iw}}
\newcommand{\BK}{\mathrm{BK}}
\newcommand{\Tate}{\mathrm{Tate}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cP}{\mathcal{P}}

\newcommand{\cM}{\mathcal{M}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Fil}{\operatorname{Fil}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\GL}{\operatorname{GL}}

\newcommand{\Sel}{\operatorname{Sel}}
\DeclareFontFamily{U}{shacyr}{}
\DeclareFontShape{U}{shacyr}{m}{n}{<->wncyr10}{}
\DeclareSymbolFont{cyrletters}{U}{shacyr}{m}{n}
\DeclareMathSymbol{\Sha}{\mathord}{cyrletters}{"58}
\newcommand{\codim}{\operatorname{codim}}

\newcommand{\loc}{\operatorname{loc}}

\newcommand{\Sym}{\operatorname{Sym}}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\parbox{.94\textwidth}{\centering\Large\bfseries \@title\par}\end{center}}
\renewcommand{\@setauthors}{\vskip7pt\begin{center}\large
 \href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip8pt}
\makeatother
\title[Central orders of abelian twists]{Central orders and localization ranks for abelian twists of geometric Galois representations}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{2 January 2027}
\begin{document}
\begin{abstract}
We compute central orders for twists of pure geometric Galois
representations of weight $-1$ by finite characters in $\mathbf Z_p^r$-extensions
of number fields. Under local hypotheses at $p$ there are only
finitely many exceptions in the entire tower. If $p$ splits completely,
all characters of $p$-power order unramified outside a fixed finite
set are allowed. After induction to $\mathbf Q$, each absolutely
irreducible constituent has order one if it admits an alternating
Tate pairing and has root number $-1$, and order zero otherwise. We compare
deformations of Selmer classes with periods of extensions of length
three, using OpenAI's arithmetic tensor curve series. We deduce
Mazur's growth number conjecture for elliptic curves at every prime
of good ordinary reduction. In the cyclotomic direction we prove
uniform nonvanishing and compute localization ranks for all integral
Tate twists, with separate local conditions at the places above $p$.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

A cyclotomic twist of large conductor can remove a central zero.
In several variables a functional equation can force zeros to persist.
Even a positive total root number can hide two such zeros. We compute
the order on each simple constituent after induction to $\Q$.
Section~\ref{sec:inputs} specifies the results we use from OpenAI's
\emph{The arithmetic tensor curve}, 30 December 2026 edition.

\subsection{Central orders in several variables}
Fix a number field $K$, a prime $p$ and a finite extension $E/\Qp$.
A geometric representation of $G_K$ is a continuous
finite dimensional $E$-representation unramified almost
everywhere and de Rham above $p$. We extend coefficients as needed
and use vector space dimensions over the resulting field. We write
$X^!=X^\vee(1)$ and use geometric weights. The cyclotomic character
$\chi$ has weight $-2$ and Hodge--Tate label $1$. A pure coefficient
of weight $w$ is semisimple with geometric Frobenius eigenvalues
of absolute value $(Nv)^{w/2}$ at good places for all complex
embeddings. Fix an embedding $\Qpb\hookrightarrow\C$.
Our $L_K(X,s)$ includes all finite Euler factors, using geometric
Frobenius on $(\ker N)^{I_v}$, also at $p$. Thus
$L_K(X(a),s)=L_K(X,s+a)$. We use $\fH$ for the Bloch--Kato
Selmer group with vector space coefficients.

For $V$ geometric, fix a finite set $S$ containing the infinite places,
those above $p$ and all bad places of $V$. Write $G_{K,S}$ for the
Galois group unramified outside $S$ and fix a continuous quotient
\[
                \rho\colon G_{K,S}\twoheadrightarrow
                               \Gamma\simeq \Zp^r,\qquad r\ge1.
\]
At each $v\mid p$ choose at least one of the following hypotheses.
\begin{enumerate}
\item[(C)] On inertia at $v$, $\rho$ factors through the cyclotomic
character. Equivalently, after tensoring the target with $\Qp$,
its restriction to $G_{K_v}$ is a vector times $\log_p\chi$ plus
an unramified homomorphism.
\item[(P)] There is a $G_{K_v}$-stable subspace $V_v^+\subset V$
whose Hodge--Tate labels are strictly positive at every embedding of
$K_v$, with all labels of $V/V_v^+$ nonpositive at every embedding.
\end{enumerate}
Condition (C) holds automatically over $\Qp$ by local class field
theory. Condition (P) is a Panchishkin condition. It includes the
covariant Tate module of an abelian variety with good ordinary
reduction at $v$, by the connected and \'etale parts of its
$p$-divisible group.

\begin{mainthm}[Central orders]\label{thm:multi}
Let $V$ be pure geometric of weight $-1$ and suppose that at every
$v\mid p$ either \textup{(C)} or \textup{(P)} holds.
For all but finitely many finite order characters $\theta$ of
$\Gamma$ the following assertions hold simultaneously. Put
$W_\theta=V\otimes(\theta\circ\rho)^{-1}$ and decompose
\[
             \Ind_{G_K}^{G_\Q} W_\theta=\bigoplus_J J^{m_J}
\]
over $\Qpb$ into distinct absolutely irreducible types $J$.
For every such $J$,
\begin{equation}\label{eq:mainmulti}
 \dim\fH(\Q,J)=\ord_{s=0}L_\Q(J,s)=
 \begin{cases}
       1 &\text{for $J$ of alternating type and }
                                   \epsilon(J)=-1,\\
       0 &\text{otherwise}.
 \end{cases}
\end{equation}
Alternating type means that $J$ admits a nondegenerate equivariant
alternating pairing $J\otimes J\to\Qpb(1)$. We write $\epsilon(J)$ for the root number of
the completed function centered at zero in the self-dual case.
Writing $b_\theta$ for the sum of the right side of
\eqref{eq:mainmulti} with multiplicities $m_J$, and
$Q=[K:\Q]\dim V/2$, we have
\begin{align}
 \dim\fH(K,W_\theta)&=\ord_{s=0}L_K(W_\theta,s)=b_\theta,
                                                    \label{eq:multisum}\\
 H^2(G_{K,S},W_\theta)&=0,\qquad
 \dim H^1(G_{K,S},W_\theta)=Q .                    \label{eq:multicoh}
\end{align}
Localization of this $H^1$ at the places above $p$ is injective.
Its rank after quotienting by the finite local subspaces is $Q-b_\theta$.
\end{mainthm}

In particular, if $p$ splits completely in $K$, the conclusion
holds for \emph{all} finite characters of $p$-power order unramified
outside $S$, with just finitely many exceptions in the entire set.
The same is true if \textup{(P)} holds at every $v\mid p$. Indeed
the maximal abelian pro-$p$ quotient has finite torsion and free part
of finite rank. One absorbs the finitely many torsion characters into
$V$. Both local hypotheses persist under fixed finite twists.
We can also replace $V$ by its tensor product with a fixed representation
of finite image. An odd weight $w$ is reduced to weight $-1$ by a Tate
twist by $(w+1)/2$.

\begin{corollary}[Uniformity in the cyclotomic direction]\label{cor:diagonal}
Under Theorem~\ref{thm:multi}, the orders of the restrictions
$(\theta\circ\rho)\circ\operatorname{Ver}_{K/\Q}$ are bounded among
all twists with a central zero. Here $\operatorname{Ver}_{K/\Q}$
is transfer from $G_\Q^{\rm ab}$ to $G_K^{\rm ab}$.
In particular, if $K$ is imaginary quadratic and $p$ splits, then
for all sufficiently large $n$,
\begin{equation}\label{eq:anti}
     L_K(V\otimes\omega|_{G_K}\otimes\nu,0)\ne0,\qquad
     \fH(K,V\otimes\omega|_{G_K}\otimes\nu)=0
\end{equation}
for every primitive Dirichlet character $\omega$ of conductor $p^n$
and every finite character $\nu$ of the anticyclotomic $\Zp$-extension.
The bound on $n$ is independent of the conductor of $\nu$.
\end{corollary}

A further consequence of the central order calculation is an exact
growth law. If $K_n$ is the field cut out by $p^n\Gamma$, the Selmer
dimension and the central order over $K_n$ are eventually a single
polynomial in $p^n$ with integer coefficients. We prove this in
\S\ref{sec:growth}. When $p$ splits completely, we also describe
each locus of characters of order of vanishing at least a given
integer as a finite union of translates of character subgroups.
The degree bound in Corollary~\ref{cor:quad} depends only on
quadratic extensions between subfields of $K$. In particular, if
$[K:\Q]$ is odd, only finitely many characters in the tower can
give central zeros.

\Needspace{9\baselineskip}
\subsection{Mazur's growth number conjecture}\label{sec:mazurstatement}

For an elliptic curve $A/\Q$ and a number field $D$ set
\[
 r_p(A/D)=\rank_{\Zp} T_p\Sel_{p^\infty}(A/D),\qquad
 T_p B=\Hom(\Qp/\Zp,B).
\]
This is the $\Zp$-corank of the classical $p^\infty$-Selmer group.
For $K$ imaginary quadratic, let $K^-/K$ be the anticyclotomic
$\Zp$-extension. Following Mazur \cite[\S\S5--6, p.~191]{Mazur},
call $(A,K)$ \emph{exceptional} if $A$ has complex multiplication
by an order in $K$, and \emph{generic} otherwise. In particular,
complex multiplication by a different field is generic. Define
\[
 s(A,K)=
 \begin{cases}
 w(A/K)&\text{in the generic case},\\
 w(\phi)&\text{in the exceptional case},
 \end{cases}
\]
where in the second case $\phi$ is a Hecke character of $K$ with
$L(A/\Q,s)=L(\phi,s)$. The exceptional sign is thus $w(A/\Q)$.
The two conjugate factors of $L(A/K,s)$ then have the same sign,
so their product always has sign $+1$.

\begin{corollary}[Mazur's growth number conjecture]\label{cor:mazur}
Let $A/\Q$ be an elliptic curve, $K$ an imaginary quadratic field
and $p$ any prime of good ordinary reduction for $A$, including
$p=2$. Let $L/K$ be any $\Zp$-extension, with layers $[L_n:K]=p^n$.
For every $n\ge0$ one has
\begin{equation}\label{eq:mazurgrowth}
 r_p(A/L_n)=a p^n+e_n,\qquad
 a=\begin{cases}
  0 & L\ne K^-\ \text{or}\ s(A,K)=+1,\\
  1 & L=K^-,\ s(A,K)=-1,\ (A,K)\ \text{generic},\\
  2 & L=K^-,\ s(A,K)=-1,\ (A,K)\ \text{exceptional}.
 \end{cases}
\end{equation}
The integers $e_n$ are nonnegative, nondecreasing and eventually
constant. The central order $\ord_{s=1}L(A/L_n,s)$ and the
Mordell--Weil rank of $A(L_n)$ equal the same expression.
\end{corollary}

Since $a=\lim_{n\to\infty}p^{-n}r_p(A/L_n)$, this determines the
growth number of \cite[\S18, p.~201]{Mazur}. The numerical formula
holds without the connectedness assumption on the N\'eron fibres
at primes that split completely in $L/K$ used in Mazur's proposition
on universal norms. Our proof in \S\ref{sec:mazurproof} computes
the contribution of each finite character. The identification with
the Mordell--Weil rank uses \cite[Theorem 1.1]{Artin}.

For a non-CM elliptic curve and an odd prime split in $K$ we also
allow arbitrary reduction at $p$. In the compositum of the cyclotomic
and anticyclotomic extensions, with finitely many exceptions among
\emph{all} pairs of characters, the order is one on the anticyclotomic
line if the sign over $K$ is negative, and zero in every other case.
Corollary~\ref{cor:acline} gives a formula valid over every finite
intermediate field and describes where the full group of points
is defined.

\subsection{All integral twists in the cyclotomic tower}
Here and in the cyclotomic results below, $\omega$ of level $n$
means a primitive Dirichlet character of conductor $p^n$, restricted
to $G_K$ when necessary. The level is measured before restriction.
There is no local hypothesis on $V$ beyond being de Rham at $p$.
We give two proofs of the next theorem, one using
Corollary~\ref{cor:diagonal} and one using an exterior determinant.

\begin{mainthm}[Central nonvanishing]\label{thm:central}
Let $V$ be a pure geometric representation of weight $-1$ over $K$.
For all sufficiently large $n$
and every $\omega$ of level $n$,
\[
               \fH(K,V\otimes\omega)=0,\qquad
               L_K(V\otimes\omega,0)\ne0 .
\]
The value is finite. The result allows any fixed additional tensor
factor of finite image. For pure odd weight $w$, the corresponding
central point is $(w+1)/2$.
\end{mainthm}

For $Y=V(a)\otimes\omega$ put $Y^!=Y^\vee(1)$ and
\begin{align*}
  q(Y)&=\sum_{v\ \mathrm{real}}\dim Y^{c_v=-1}
              +\sum_{v\ \mathrm{complex}}\dim Y,\\
  f_v(Y)&=\dim_E\Fil^0 D_{\dR,K_v}(Y),\qquad
  f(Y)=\sum_{v\mid p}f_v(Y).
\end{align*}
In $f_v$ we count all embeddings of $K_v$, with the coefficient extension
understood. Thus $f_v(Y)=\dim_E\Fil^a D_{\dR,K_v}(V)$. Write
$H_v(Y)=H^1(K_v,Y)$, $U_v(Y)=\fH(K_v,Y)$ and
\[
 \lambda_Y\colon H^1(G_{K,S},Y)\longrightarrow
                   \bigoplus_{v\mid p}H_v(Y)/U_v(Y).
\]
Let $x_+=\max(x,0)$.

\begin{mainthm}[Uniform localization]\label{thm:rank}
For a geometric $V$ there is an $n_0(V,K,p,S)$ such that for every
$n\ge n_0$, every $\omega$ of level $n$ and \emph{every} $a\in\Z$,
\begin{equation}\label{eq:degree}
 H^2(G_{K,S},Y)=0,\qquad
 \dim H^1(G_{K,S},Y)=q(Y).
\end{equation}
Localization at all places above $p$ before passage to the quotients is
injective. If $V$ is pure, then
\begin{align}
 \rank\lambda_Y&=\min\{q(Y),f(Y)\},\label{eq:mainrank}\\
 \dim\fH(K,Y)&=\ord_{s=0}L_K(Y^!,s)=(q(Y)-f(Y))_+ .\label{eq:order}
\end{align}
For general $V$, sum the right sides of \eqref{eq:mainrank}
and \eqref{eq:order} over the pure weight grades of $Y$.
The same threshold works for all geometric representations unramified
outside $S$ built by successive extensions from a fixed finite list of
simple coefficients, with arbitrary multiplicities.
\end{mainthm}

The two dimensions in \eqref{eq:mainrank} are the actual dimensions of
the source and target. At weight $-1$ both are
$[K:\Q]\dim V/2$, and $\lambda_Y$ is an isomorphism.
Over $\Q$ the number $q(Y)$ is just the dimension of the minus space
of complex conjugation. The distinction between a total minimum and a
sum of minima matters for mixed coefficients, even over $\Q$.

\begin{mainthm}[Choice of places]\label{thm:places}
Suppose $V$ is geometric, absolutely irreducible over $K$ and of odd weight. Write
$d=\dim V$, $Q=[K:\Q]d/2$, $d_v=[K_v:\Qp]d$. Partition the places above
$p$ as $T\sqcup M\sqcup R$. For all sufficiently high levels, uniformly
in $\omega$, $a$ and the partition, the map
\[
 H^1(G_{K,S},Y)\longrightarrow
       \bigoplus_{v\in T}H_v(Y)\ \oplus\
       \bigoplus_{v\in M} H_v(Y)/U_v(Y)
\]
has rank $\min\{Q,\sum_{v\in T}d_v+\sum_{v\in M} f_v(Y)\}$.
Its kernel consists of classes that are zero on $T$, finite on $M$,
unrestricted on $R$ and finite away from $p$.
\end{mainthm}

For example, consider an abelian variety of dimension $g$ with
$\End_K^0(A)=\Q$ and put $V=V_pA$. At $a=0$ the kernel in
Theorem~\ref{thm:places} has dimension
$g(\sum_{v\in R}[K_v:\Qp]-\sum_{v\in T}[K_v:\Qp])_+$.
No simplicity assumption on the induction of $V$ to $\Q$ is needed.
In \S\ref{sec:refine} we let the conditions vary with the level.
Under absolute irreducibility over the normal closure we obtain a
map between local spaces at disjoint sets of places for which every
square minor is nonzero in the bases specified there.

\subsection{Earlier results and the scope of the argument}

In the exceptional CM case the Mordell--Weil rank formula is
classical. For the ranks off and on the anticyclotomic
line, including the coefficient two, see Greenberg
\cite[Theorems 1.7, 1.8(ii) and (1.9)]{Greenberg}.
In the generic case Gajek-Leonard, Hatley, Kundu and Lei
\cite[Theorem A]{GHKL} give criteria at ordinary and supersingular
primes, and Kundu and Lei \cite{KL} treat a rank one setting.
Under their Assumption 2.1, Tan, Trihan and Tsoi
\cite[Theorem 1.1(iii)--(v)]{TTT} prove finiteness of the lines
on which the two variable $p$-adic $L$-function specializes to zero.
They prove uniqueness of the exceptional line under further hypotheses
on the rank, the Tate--Shafarevich group and the cyclotomic regulator.
Corollary~\ref{cor:mazur} imposes no restriction on the rank over $K$.

For imaginary quadratic fields, Van Order
\cite[Conjecture 1.1(i)]{VO1} asks for simultaneous nonvanishing
of values or first derivatives. Part (ii) separately concerns
nonvanishing of Galois averages. Our results concern individual
characters. In the setting of ordinary
forms of weight two, the author's revision
\cite[Theorem 1.3(2)]{VO2} treats specified torsion branches,
including the trivial branch. It bounds the number of exceptional
Galois orbits at each sufficiently large order and gives nonvanishing when
both order exponents are large and sufficiently separated.
In \eqref{eq:anti} one exponent alone is required to be large.
The bound applies when the exponents coincide as well.
Theorem~\ref{thm:multi} also addresses the sign on each simple type.
For a related finite generation statement for points, modulo
anticyclotomic points in the negative sign case, see
\cite[Theorem 1.5]{VO3} under the hypotheses there.

The relation between support in character space and growth in towers
is central to the questions of Mazur and Rubin \cite[\S3]{MR}.
For the geometry of torsion zeros see Monsky \cite{Monsky},
and for generic Selmer coranks on flats in $\Zp^d$-extensions see
Tan \cite[Remark 1.9.2]{Tan}.
Once dimensions are described by finitely many flats, the polynomial
count is elementary. Our argument identifies the generic contribution
on each flat from the induced constituents and their root numbers.
We allow translates and signed coefficients in \eqref{eq:flats}.

Rohrlich's nonvanishing theorems \cite{Roh84,Roh88} are a starting
point for this question. For modular forms see also
Kato \cite[Theorems 13.5 and 14.4]{Kato}. In the direction of uniformity
as $p$ varies, Pa\c{s}ol and \c{T}urca\c{s} \cite[Theorems 1 and 2]{PT}
give the bound $n\ge4$ for a fixed holomorphic newform of even weight
and all sufficiently large primes. Our prime is fixed, and our argument
gives no numerical bound for $n_0$.

In higher rank, Dimitrov, Januszewski and Raghuram
\cite[Theorems A and 4.8]{DJR} treat cohomological cuspidal
representations of $\GL_{2r}$ admitting a Shalika model over a totally
real field. Williams \cite[Theorem B]{Williams} treats regular algebraic
cuspidal representations of symplectic type over number fields.
Their central nonvanishing results use a gap in the middle of the weight
and an ordinarity condition for the $(r,r)$ parabolic at the places over
$p$, with spherical local components there. A noncentral critical value
can certify that a bounded $p$-adic $L$-function is nonzero. Here a
determinant of cohomology classes plays that role. The test point may lie
far outside the critical range. For examples beyond ordinary standard
$L$-functions, Rockwood \cite[Theorem 2]{Rockwood} uses bounded signed
distributions under a Pollack condition over $\Q$. Januszewski
\cite[Theorem B]{Jan} proves nonvanishing for nearly ordinary
Rankin--Selberg pairs on $\GL_{r+1}\times\GL_r$ over number fields
with balanced weights and another critical point. We give our
automorphic consequence, with its reciprocity input, in \S\ref{sec:apps}.

A different aspect of the conductor is varied in
\cite[Theorem 59.1]{XVB}. For finitely many nonparallel Hecke lines
of arithmetic weight one and prescribed $p$, one can choose an
auxiliary prime $l\ne p$ and a cyclic subfield of $\Q(\mu_l)$
of prescribed large $p$-power degree, obtaining simultaneous central
nonvanishing above a fixed character order. See also
\cite[Theorem 14.1]{Artin} for abelian varieties and large $p$.
In Theorem~\ref{thm:multi} we keep the abelian tower fixed.

For abelian varieties there is a direct overlap with two recent
preprints. Price \cite[Theorem A]{Price} proves that
$A(K(\mu_{p^\infty}))=A(K(\mu_{p^m}))$ for some $m$, using
the inputs specified there from Fan and Wan \cite{FW} and OpenAI
\cite{MT}. The Artin formula of \cite[Theorem 1.1]{Artin} identifies the
order of a twist at $1$ with its multiplicity in the complexified group
of points. Together these results already imply central nonvanishing
for abelian varieties, even with a fixed Artin twist. We spell out the
deduction in \S\ref{sec:apps}. The same conclusion about points follows
here from Selmer vanishing. The proofs of Theorems~\ref{thm:multi}--\ref{thm:places}
are independent of both the point stabilization theorem and the Artin
order formula. We use the latter for the Mordell--Weil rank in
Corollary~\ref{cor:mazur} and \eqref{eq:acrank}.

In fact \cite[Theorem 1.1]{XVII} extends this prior implication to
every pure coefficient of weight $-1$ with all Hodge--Tate labels
in $\{0,1\}$. Each absolute simple summand has both labels among
its embeddings by the weight symmetry. It is therefore a summand
of the Tate module of an abelian variety over the given field.
By \cite[Theorem 1.1]{XII} each summand has nonnegative central
order, so order zero for the whole twist forces order zero on
every summand. Wider ranges of labels arise already for
$\Sym^3(V_p A)(-1)$ with $A$ an elliptic curve, whose labels are
$-1,0,1,2$. The localization statements also control projections
to individual places for the Tate modules themselves.

There is also a methodological overlap. Price
\cite[Lemmas 3.1, 4.1, 4.2, 4.4 and Proposition 4.3]{Price} uses
bounded local coordinates, finite character translation and coefficient
conjugacy in one layer. His argument uses first derivatives and compares
transcendence degrees of heights. Our proof for several variables replaces point
heights by central coordinates of geometric extensions of length three.
It allows a separate local obstruction at each place and uses global
reciprocity to eliminate their sum. In our second proof, for cyclotomic
twists, we work with the values of the dual exponential in every Tate degree. What we need from periods is joint
variation of several \emph{global localization spaces} at a single
test point. A determinant in exterior powers then compares these spaces
with a moving local condition at every sufficiently high level.

Some numerical conclusions away from the center have shorter proofs.
For a pure $Y$ of weight at least zero, strict weights in
\cite[Theorem 2.5]{XIII} give $\fH(K,Y)=0$.
For weight at most $-2$ the same applies to $Y^!$, and Selmer duality
gives the dimension of $\fH(K,Y)$ once the invariants vanish.
See also \cite[Proposition 6.4]{XIII} and
\cite[Proposition 50.5]{XXIX} for the order calculation and the global
cohomology of nonnegative weights over $\Q$, respectively.
At weight $-1$ duality alone gives a difference of zero. The issue
is to force both groups to vanish.

\subsection{How the two arguments work}

For Theorem~\ref{thm:multi} assume there are infinitely many exceptions.
On a suitable quotient the orders of the values of the characters on
successive basis elements are separated by growing powers of $p$.
A finite list of translations in the first coordinate then consists
of conjugate characters. The reciprocity identity of \S\ref{sec:mvobs}
expresses a weighted sum of central periods for each translate by a
first derivative. The local comparison of \S\ref{sec:mvlocal} and
simultaneous lifting in \S\ref{sec:mvlifting} express all these sums
using one matrix per place. The number of matrix entries is fixed.
In \S\ref{sec:mvperiods} commutators in the unipotent radical give
independent translations of the central periods, exceeding that
number of parameters. The alternating case has a precise cancellation
for a single class. A second independent class restores the contradiction.
We complete the argument and deduce \eqref{eq:anti} in
\S\ref{sec:mvproof}.

For Theorems~\ref{thm:central}--\ref{thm:places} the only local
transport we need is in \S\ref{sec:transport}.
The finite test of \S\ref{sec:det} and the local constructions of
\S\S\ref{sec:spec}--\ref{sec:transport} use classical results only.
The following small case explains the test.

Suppose $K=\Q$, $d=2$ and $q=f=1$. Transport two translates of the
global line to a single local plane. If one twist has a nonzero finite
class, coefficient conjugacy forces both translated lines into the same
finite line. Their determinant vanishes. At a large positive Tate twist,
the two lines can instead be viewed in logarithm coordinates. Independent
translations of extension classes show that they are distinct there.
A nonzero bounded Laurent series has no zeros sufficiently near the
outer boundary, where all the high conductor characters lie.

In dimension $d$ we use $\binom dq$ translates and take the exterior
product of a basis in each. For induction with multiplicities we need
polynomials of higher degree in these coordinates.
Section~\ref{sec:det} proves both versions of the criterion.
Section~\ref{sec:period} verifies its hypotheses, and
\S\S\ref{sec:weights} and \ref{sec:places} pass to mixed coefficients and
individual places.

\section{Results from the arithmetic tensor curve}\label{sec:inputs}
We use the following results of OpenAI, \emph{The arithmetic tensor
curve}, 30 December 2026 edition. The references link to the source
at a single revision. We state the parts needed here to make the
dependencies of the argument explicit. The proofs of these preprint
results and their upstream inputs are external to this paper.

\begin{enumerate}
\item \emph{Weights.} By \cite[Proposition 2.1 and Theorem 2.5]{XIII}
a simple geometric coefficient has integral weight. Induction and
restriction preserve pure semisimplicity and weight. General geometric
coefficients have a strict, exact weight filtration with pure grades.
For coefficients of nonnegative weights the space of geometric unit
extensions $H_g^1$ vanishes. For the Hodge labels at infinity we use
\cite[Theorem 1.1(ii),(iii)]{VI}, with the weight sign translated
as in \cite[proof of Lemma 6.3]{XIII}.
\item \emph{Simultaneous realization.} Fix one of the admissible choices
of \cite[Theorem 2.2]{I}. By \cite[Definition 9.1 and Theorem 9.2]{XXIX}
there is a rational neutral Tannakian category $\cM$ over $\Q$ with
exact Betti and filtered de Rham realizations and semisimple pure
grades. Its scalar extension to $\Qp$ realizes the geometric
representations. It contains the Tate and Artin objects. The finite
extensions of the unit by a rational object $D$ have a rational space
$E_f(D)$ with
\begin{equation}\label{eq:rational}
 E_f(D)\otimes_\Q\Qp \simeq \fH(\Q,D_p).
\end{equation}
Here we use \cite[Theorem 42.3]{XXIX} with empty exceptional set.
\item \emph{Local comparison.} Put $k_0=\Qb$ with its chosen embedding
in $\Qpb$. By \cite[Theorem 43.1]{XXIX} the local Weil fibre $\Omega$
with monodromy is defined over $k_0$, and the spaces of local
Weil--Deligne arrows realize the actual ones after scalar extension,
also at the coefficient prime. Let $D$ now denote the de Rham fibre
functor. Consider the geometric component $\mathcal Z_*$ containing
the actual comparison $J_p$ in
$\operatorname{Isom}^{\otimes}_{k_0}(\Omega,D_{k_0})$.
We use the invariant period assertion of \cite[Proposition 50.3]{XXIX}.
If $H$ is generated on the right by the Weil closure and monodromy
translations, evaluation at $J_p$ is injective on
$\cO(\mathcal Z_*)^{H^\circ}$. Equivalently for the functions used
below, one may enlarge a finite tensor stage to contain the Kummer
object $K(p)$ of that paper and make the comparison generic on its
component by the allowed torus and monodromy adjustments. These fix
every Weil invariant killed by monodromy.
\item \emph{Orders.} For semisimple $D$ of weight $-1$ over any
number field, \cite[Theorem 1.1]{XII} gives
$\ord_{s=0}L_K(D,s)=\dim\fH(K,D)$. In arbitrary weights, including
mixed coefficients, \cite[Theorem 1.1]{XIII} gives meromorphic
continuation and
\begin{equation}\label{eq:ATCorder}
 \ord_{s=0} L_K(Y^!,s)
          =\dim\fH(K,Y)-\dim H^0(K,Y).
\end{equation}
We use the \emph{empty} set of deleted Euler factors, independently
of the set $S$ defining $G_{K,S}$. In applying a statement made
for an isomorphism $\Qpb\simeq\C$, one may match the chosen embedding
on algebraic numbers by \cite[Lemma 2.2]{XIII}. The local Euler
polynomials are unchanged.
\end{enumerate}

For the central argument we also use surjectivity of finite extension
classes under a quotient \cite[Theorem 5.1]{XIII}. The functional
equation with its local factors follows from
\cite[Theorems 1.1 and 1.2]{VI} and
\cite[Theorems 1.1 and 18.1]{VIII}. We spell out the normalization in
\S\ref{sec:mvproof}. The order formulas enter only in the passage from
Selmer dimensions to orders, including the parity calculation.

\section{Specialization near the boundary}\label{sec:spec}

\subsection{Characters and coefficients}
Identify $\Ga=\Gal(\Q(\mu_{p^\infty})/\Q)$ with $\Zp^\times$
by $\chi$. Use the same group locally over $\Qp$. Write
\[
  \Ga=\Delta\times\Ga_*,\qquad
  \Ga_*=1+p^e\Zp,\qquad
  e=\begin{cases}1&p\ne2,\\2&p=2,\end{cases}
\]
where $\Delta$ is the torsion subgroup. Fix a topological generator
$\gamma$ of $\Ga_*$ and put $Z=[\gamma]-1$. We may assume that $E$
contains the values of the characters of $\Delta$.
A branch fixes the restriction of a character to $\Delta$.
On a branch $\La=\cO_E[[\Ga]][1/p]$ has factor
$\La_0=\cO_E[[Z]][1/p]$.
For $\eta=\chi^j\theta$, with $\theta$ of level $n$, set
$\alpha_\eta=\eta(\gamma)-1$. A specialization of a representation
$X$ will mean $X_\eta=X\eta^{-1}$. In the notation of the introduction
$\eta=\chi^{-a}\omega^{-1}$.

\begin{lemma}\label{lem:orbit}
For all sufficiently large $n$,
\begin{equation}\label{eq:radius}
 \vp(\alpha_\eta)=\frac{1}{\varphi(p^{n-e})}
\end{equation}
for every $j\in\Z$, where $\vp(p)=1$ and $\varphi$ is Euler's function.
Given finitely many finite order characters $\delta$ trivial on
$\Delta$, every $\eta\delta$ is conjugate to $\eta$ over $E$ for
all such $j$ and sufficiently large $n$.
\end{lemma}
\begin{proof}
The order of $\theta(\gamma)$ is $p^{n-e}$, whereas
$\chi^j(\gamma)\in1+p^e\Zp$. This proves \eqref{eq:radius}.
Write $m=n-e$ and bound the orders of the $\delta$ by $p^c$.
Multiplication of $\theta(\gamma)$ by $\delta(\gamma)$ acts on this
primitive root by a power congruent to $1$ modulo $p^{m-c}$.
The intersection $E\cap\Qp(\mu_{p^\infty})$ lies in a fixed finite
layer. Thus for large $m$ this power is induced by an automorphism
over $E$ fixing the tame and Tate factors. The same reasoning works
over $E(\mu_{p^{m-c}})$ once $m-c$ exceeds the fixed layer.
\end{proof}

\subsection{Local dimensions}
At $v\nmid p$ the finite condition is unramified cohomology. At
$v\mid p$ it is the kernel of extension of coefficients to
$B_{\rm cris}\otimes_{\Qp}Y$. We use the exponential condition $H_e^1$
defined with $B_{\rm cris}^{\varphi=1}$ and the de Rham condition
$H_g^1$ defined with $B_{\dR}$. The global finite condition is imposed at
all finite places. The following observations will be used over several
base fields.

\begin{lemma}\label{lem:localdim}
For a fixed geometric $V/K$ and all sufficiently high levels, uniformly
in $a$, both $Y$ and $Y^!$ have zero invariants at every finite
$v\in S$. At $v\nmid p$ in $S$ we have $H_v(Y)=0$. At $v\mid p$ the
crystalline modules of both twists vanish, $\dim H_v(Y)=d_v$, and
there is an exact sequence
\begin{equation}\label{eq:localexp}
 0\longrightarrow D_{\dR,K_v}(Y)/\Fil^0
 \xrightarrow{\exp} H_v(Y)\xrightarrow{\exp^*}
 \Fil^0 D_{\dR,K_v}(Y)\longrightarrow0 .
\end{equation}
The image of $\exp$ is $U_v(Y)$ and $H_e^1=H_f^1=H_g^1$ locally.
The assertions on local representations hold also for extensions of
any length of a fixed finite list, with one threshold.
\end{lemma}
\begin{proof}
At $p$ the Weil--Deligne inertia of each fixed coefficient has finite
image. The cyclotomic image of local inertia is open in $\Zp^\times$,
also after passage to the kernel of this finite action. A primitive
character of sufficiently high level is nontrivial on that kernel.
Tate twists have trivial Weil inertia. Thus the twisted Weil modules
have no inertia invariants, which implies the assertions about
crystalline modules and $H^0$. Here and below we use potential
semistability for de Rham representations \cite{Berger}.

At a place of residue cardinality $b$ prime to $p$, use a fixed
arithmetic Frobenius lift. For each eigenvalue $\beta$ of its action on
the original representation, the condition
$\beta b^a\omega(b)=1$ allows at most one $a$, since $b>1$ has
infinite order. The order of $\omega(b)$ tends to infinity with $n$,
since the projection of $b$ to $\Ga_*$ is a fixed nonidentity element.
Apply this also to the dual. The local Euler characteristic and
Tate duality now give the dimensions of $H^1$.

The two exponential sequences of Bloch and Kato and the orthogonality
of finite conditions \cite[Proposition 3.8 and Corollary 3.8.4]{BK}
give \eqref{eq:localexp}. We take $\exp^*$ adjoint to the exponential
on the Tate dual, using the local trace. In particular the dimensions
of its target and of $H_v/U_v$ are $f_v(Y)$. Invariants vanish on
an extension if they vanish on both ends. The same applies to
crystalline periods, so the bound for a list of constituents suffices.
\end{proof}

We write $\log_{\BK}$ for the inverse of $\exp$ on $U_v$ in
\eqref{eq:localexp}. A global finite class descends to $G_{K,S}$,
since inertia outside $S$ acts trivially on the coefficient and the
cocycle restricts to zero there. Consequently at these levels
$\ker\lambda_Y=\fH(K,Y)$.

\subsection{Iwasawa cohomology}
For now take $K=\Q$. Use $G=G_{\Q,S}$ or $G_{\Qp}$, a stable lattice
$T_X$ and the compact coefficient
$\cO_E[[\Ga]]^\iota\otimes_{\cO_E}T_X$, where $g$ acts on the first
factor by $[\bar g]^{-1}$ for its image $\bar g\in\Ga$.
Denote its degree $i$ cohomology after inverting $p$ by $M^i_G(X)$.
Shapiro's lemma identifies it with the inverse limit under
corestriction at the cyclotomic layers, taken on the lattice before
inverting $p$. See \cite[\S II.1]{CC} and \cite[Appendix A]{LZ}.

\begin{lemma}\label{lem:spec}
The $M^i_G(X)$ are finitely generated over $\La$. After finite scalar
extension to contain the values of $\eta$ and restriction to its
branch there are natural exact sequences
\begin{equation}\label{eq:spec}
 0\longrightarrow M^i_G(X)/(Z-\alpha_\eta)
 \longrightarrow H^i(G,X_\eta)
 \longrightarrow M^{i+1}_G(X)[Z-\alpha_\eta]\longrightarrow0.
\end{equation}
Away from finitely many points of the branch the right term is zero,
and a basis over the fraction field chosen in $M^i_G(X)$ specializes
to a basis of the middle term.
\end{lemma}
\begin{proof}
The cohomology with compact coefficients is the inverse limit for
finite coefficient quotients. The preceding cohomology groups of
these quotients are finite, so the derived limit vanishes.
We use the usual finiteness theorems for local fields and for
$G_{\Q,S}$ with $p\in S$ \cite[Chapters I and II]{Milne}.
Modulo $Z$ the integral cohomology injects into the cohomology for a
finite free $\cO_E$-module. The latter modulo a uniformizer injects
into cohomology with finite coefficients. Compact Nakayama, first
over $\cO_E$ and then over $\cO_E[[Z]]$, gives finite generation.
Multiplication by $Z-\alpha_\eta$ on the coefficient module is
injective. Its quotient retains the regular $\Delta$ factor.
The long exact sequence, followed by inversion of $p$ and projection
to the chosen branch, gives \eqref{eq:spec}. This order of operations
avoids an integral idempotent at $p=2$.

A finitely generated torsion module over $\La_0$ is killed by one
nonzero bounded power series, which has only finitely many zeros in
the open disc by Weierstrass preparation. Apply this to the torsion
of $M^{i+1}_G$ and to the kernel and cokernel of the map defined by
the chosen basis. In degree two this argument includes $M^3_G$.
\end{proof}

On a branch put $q=\dim(X_\eta)^{c=-1}$, constant because $-1\in\Delta$.
We use the rational Euler formula
\[
 h^1(G_{\Q,S},X_\eta)-h^0(G_{\Q,S},X_\eta)
                   =q+h^2(G_{\Q,S},X_\eta).
\]
This is the usual Tate formula with ordinary invariants at infinity,
also at $2$ after inverting $2$ \cite{Tate,Milne,Lu}.
In the duality sequence the real Tate terms are killed by $2$.
In the Euler count one retains the ordinary plus dimensions.
If $H^2(G_{\Q,S},X_\tau)=0$ at one point $\tau$, then $M^2$ is torsion
on that branch by \eqref{eq:spec} and Nakayama at the point.
Thus at all sufficiently high levels $H^2=0$ and $h^1=q$.
Here we used \eqref{eq:radius} and Lemma~\ref{lem:localdim}.
Locally the analogous generic dimensions are $0$ and $\dim X$,
by the same argument starting at any sufficiently high level.

\subsection{The pairing}
For $B=X^!$ there is a local pairing
\[
 M^1_{G_{\Qp}}(X)\times M^1_{G_{\Qp}}(B)\longrightarrow\La,\qquad
 (x,y)\longmapsto [x,y]_{\Iw}.
\]
It is linear in the first variable and uses $[\sigma]\mapsto[\sigma^{-1}]$
in the second. At a finite layer with group $G_n$ use
$\sum_{\sigma\in G_n}\langle x_n,\sigma y_n\rangle_{\Tate}[\sigma]$.
The projection formula gives compatibility. In particular
\begin{equation}\label{eq:pair}
 [x,y]_{\Iw}(\tau)=
       \langle x(\tau),y(\tau^{-1})\rangle_{\Tate}.
\end{equation}
Indeed modulo any fixed power of a uniformizer the character factors
through a sufficiently high finite layer. Specialization is twisted
corestriction there. Moving one corestriction across the pairing
leaves the sum of conjugates on the other side, with coefficient
$\tau(\sigma)$. Passing to the limit proves \eqref{eq:pair} without
division by $|G_n|$. Compare \cite[Definition 2.3 and Lemma 2.4]{LZ}.

\section{Translation on local cohomology}\label{sec:transport}

Let $B$ be any de Rham representation of $G_{\Qp}$ of dimension $d$.
Set
\[
 \cH_\eta(B)=H^1(\Qp,B\eta^{-1}),\qquad
 U_\eta(B)=\fH(\Qp,B\eta^{-1}).
\]
A basis of the de Rham line of $\eta^{-1}$ lets us regard $\exp^*_\eta$
as taking values in $\Dd(B)$ and the finite logarithm as taking values
in a quotient of $\Dd(B)$. Changing that basis scales each map.

\subsection{The bounded ring}
On each branch let $\cB_E$ be the union, over $r>0$, of the rings
$\cB_{E,r}$ of series
\begin{equation}\label{eq:ring}
 \lambda(Z)=\sum_{h\in\Z} c_h Z^h,\qquad
 \inf_h\vp(c_h)>-\infty,\qquad
 \vp(c_{-h})-rh\longrightarrow+\infty\quad(h\to+\infty).
\end{equation}
They converge for $0<\vp(Z)\le r$. Write $\cB_E(\Ga)$ for the product
over the branches. We evaluate only a fixed finite list of functions
at a time, on an annulus common to that list.

\begin{lemma}\label{lem:boundary}
A nonzero element of $\cB_E$ has no zeros for $0<\vp(Z)\ll1$.
The ring is a field. Inversion of $1+Z$ and multiplication of $1+Z$
by a fixed root of unity of $p$-power order preserve the ring, after
adjoining the root.
\end{lemma}
\begin{proof}
As $E$ is discretely valued there is a smallest coefficient valuation
$\mu$. Let $h_0$ be the least index attaining it. For $s=\vp(Z)>0$
small enough the term at $h_0$ has strictly smaller valuation
$\mu+h_0s$ than all others. Indeed the indices $h>h_0$ are immediate,
the far negative tail is controlled by \eqref{eq:ring} uniformly for
$s<r/2$, and finitely many indices remain. Inverting the dominant
monomial and using the geometric series gives an analytic inverse on
a smaller outer annulus. Its Gauss norms stay bounded as $s\to0$, so
its Laurent coefficients are bounded. The substitutions preserve
each circle sufficiently near the boundary and have inverses of the same type.
\end{proof}

The following comparison is a version of the character translation
used in \cite[\S\S3--4]{Price}. We need one matrix for all integral
degrees, including degrees at which the finite subspace is the whole
local cohomology group.

\begin{proposition}\label{prop:transport}
Fix a finite order character $\delta$ trivial on $\Delta$. In bases
specialized from local Iwasawa cohomology there is a matrix
$A_{\delta,B}\in\GL_d(\cB_E(\Ga))$, after a fixed finite enlargement
of $E$, inducing isomorphisms
\begin{equation}\label{eq:transport}
 A_{\delta,B}(\eta)\colon\cH_{\eta\delta}(B)
                      \longrightarrow\cH_\eta(B)
\end{equation}
for all sufficiently high levels, uniformly in $j$. These maps are
functorial for maps of representations. In compatible line coordinates
they satisfy
\begin{equation}\label{eq:dualexp}
        \exp^*_\eta A_{\delta,B}(\eta)=\exp^*_{\eta\delta}.
\end{equation}
In particular they identify the two finite subspaces. One may use
one threshold for any fixed finite set of representations, maps and
translations.
\end{proposition}

\subsection{Construction of the matrix}
We give the proof in several steps. Put $F_n=\Qp(\mu_{p^n})$,
$G_n=\Gal(F_n/\Qp)$ and $F_\infty=\bigcup_n F_n$. Let $D(B)$
be the \'etale $(\varphi,\Ga)$-module, $D^\dagger(B)$ its bounded
overconvergent module, and $\psi$ the usual left inverse of Frobenius.
The period variable is $\pi$, and $X=1+\pi$ satisfies
$\varphi X=X^p$ and $\sigma_b X=X^b$ for $b=\chi(\sigma_b)$.
The group variable is $Z$.

Cherbonnier and Colmez \cite[Theorem II.1.3 and Proposition III.3.2]{CC}
identify
\[
 M^1_{G_{\Qp}}(B)\simeq D(B)^{\psi=1}\subset D^\dagger(B).
\]
Use the natural Galois action on the finite layers. Thus specialization
at $\eta$ takes the inverse twist, as in \eqref{eq:spec}.
By Colmez \cite[Theorem I.5.2 and Corollary V.1.13(i)]{Col},
$C_B=(1-\varphi)D(B)^{\psi=1}$ is free of rank $d$ over $\La$, and
\begin{equation}\label{eq:colmez}
 \cB_E(\Ga)\otimes_\La C_B
       \ \simeq\ D^\dagger(B)^{\psi=0}.
\end{equation}
One first applies the integral results to a stable lattice.
The kernel of $1-\varphi$ on the source is $B^{G_{F_\infty}}$,
finite dimensional over $E$ and hence torsion on each branch.
The cited results apply in arbitrary rank. In Corollary V.1.13(i)
the right hand side is the module restricted to $\Zp^\times$. In
the coordinate $Z$ the fixed radii for the group ring are $r_{b-e}$,
where $r_i=1/((p-1)p^{i-1})$ and $b$ is sufficiently large. After
inverting $p$, the condition at such a radius is \eqref{eq:ring}.
We shall use this fixed radius form as well as the union in
\eqref{eq:colmez}.

Choose a $\La$-basis $u_i=(1-\varphi)x_i$ of $C_B$, and denote the
classes corresponding to $x_i$ by $y_i$. Lemma~\ref{lem:spec} makes
$y_i(\eta)$ a basis of $\cH_\eta(B)$ at all high levels. Given
$m\ge e$ such that $\delta$ factors modulo $p^m$, write
\begin{equation}\label{eq:blocks}
 u=\sum_{b\in(\Z/p^m)^\times} X^b\varphi^m u_b,\qquad
 u_b=\psi^m(X^{-b}u),\qquad
 M_\delta u=\sum_b\delta(b)X^b\varphi^m u_b .
\end{equation}
The usual decomposition over all residue classes gives the first
equality since the terms with $p\mid b$ vanish for $\psi u=0$.
The summands are independent of the integral representatives. Subdivision
of a class leaves the operator unchanged. All these operations preserve
bounded overconvergence, allowing a change of radius.

For $\lambda\in\cB_E(\Ga)$ let
$(\operatorname{Tw}_\delta\lambda)(\eta)=\lambda(\eta\delta)$,
that is, substitute $\delta(\gamma)(1+Z)-1$ for $Z$ on the branch.
Then
\begin{equation}\label{eq:tw}
 M_\delta(\lambda u)=(\operatorname{Tw}_\delta\lambda)M_\delta u.
\end{equation}
Indeed a group element $\sigma_c$ sends the $b$ block to the $cb$
block. The ring of the open subgroup $1+p^m\Zp$ acts on each block,
and the full ring decomposes over the subgroup by cosets
\cite[Lemma V.1.11 and Proposition V.1.14]{Col}. This proves the
identity also for negative Laurent powers. Since $M_{\delta^{-1}}$
is the inverse, writing
\[
             M_\delta u_i=\sum_s A_{\delta,B;si} u_s
\]
gives an invertible matrix over the bounded ring. Formula
\eqref{eq:tw} explains why the source in \eqref{eq:transport} is at
$\eta\delta$ and the matrix is evaluated at $\eta$.
All operations commute with morphisms of representations. This proves
functoriality after specialization, by applying \eqref{eq:tw} to the
matrix of the morphism in the two bases.

\subsection{Taking coefficients on a fixed annulus}

Choose compatible primitive roots $\zeta_{p^n}$. For a fixed radius
model and all large $n$ the usual localization is
\[
 \iota_n u=\varphi^{-n}u\in
        (F_n\otimes_{\Qp}\Dd(B))((t)),\qquad
 \iota_n X=\zeta_{p^n}\exp(t/p^n).
\]
We use the de Rham identification after inverting $t$. A basis of
$\Dd(B)$ becomes a basis of the differential module at a finite
stage and remains one thereafter. On a fixed model the bound on $n$
is uniform in its elements, by expanding the finitely many basis
vectors and the scalar ring. See \cite[proof of Theorem IV.2.1(iii)]{CC}
and \cite[\S2]{Nak}.

For $\eta=\chi^j\theta$ of level $n$ in its finite part, let
\[
 e_\theta=\frac1{|G_n|}\sum_{b\in G_n}\theta(b)^{-1}\sigma_b,\qquad
 b_\theta=e_\theta\zeta_{p^n},\qquad
 Q_\eta(u)=b_\theta^{-1}e_\theta[t^j]\iota_n u.
\]
Here the action is on $F_n$ alone. Division means taking the
coordinate in the one dimensional $\theta$ line after adjoining
character values. The vector $b_\theta$ spans that line by
nonvanishing of the primitive Gauss sum and the normal basis theorem.
Together with a basis vector of the representation line,
$t^j b_\theta$ gives our de Rham coordinate for $\eta^{-1}$.

We claim that for fixed $\lambda$ and $u$, on all sufficiently high
levels and for every $j$,
\begin{equation}\label{eq:evaluate}
             Q_\eta(\lambda u)=\lambda(\eta)Q_\eta(u).
\end{equation}
For group elements this follows from equivariance and
$\sigma_b(t)=bt$. Project to the branch of $\eta$ and choose a fixed
model as in \eqref{eq:colmez} with group radius $r$. By
\eqref{eq:radius}, $0<\vp(\alpha_\eta)<r$ for all levels in question.
Writing $\alpha=\alpha_\eta$, the difference
$\lambda(Z)-\lambda(\alpha)$ is divisible by $Z-\alpha$ in
\emph{the same} ring $\cB_{E',r}$, after finite scalar extension.
Indeed the coefficients of the quotient at indices $i\ge0$ and
$-i<0$ are respectively
\[
 \sum_{\ell\ge0} c_{i+1+\ell}\alpha^\ell,\qquad
 -\sum_{\ell\ge i} c_{-\ell}\alpha^{-(\ell-i+1)} .
\]
The former are bounded. The valuation of the latter minus $ri$ is at
least $\inf_{\ell\ge i}(\vp(c_{-\ell})-r\ell)-\vp(\alpha)$, which
tends to infinity. The quotient times $u$ therefore still admits
localization at this $n$. Applying the group element case to it
proves \eqref{eq:evaluate}.

\subsection{The dual exponential and the character line}

Cherbonnier and Colmez \cite[Theorem IV.2.1(ii),(iii)]{CC} express
the entire Laurent expansion of $p^{-n}\iota_n x_i$ by dual
exponentials of the moments on $F_n$. The coefficient of $t^j$
uses the $\chi^{-j}$ moment and $B(-j)$. Its $\theta$ projection
computes the additional $\theta^{-1}$ twist. More explicitly,
restricting the specialized class back to $F_n$ gives the sum of the
conjugates of the moment, weighted by $\theta(b)^{-1}$, after the
character line is removed. This is restriction after corestriction
in Shapiro's description. The dual exponential commutes with
restriction, so in the indicated line coordinates
\begin{equation}\label{eq:CC}
       \exp^*_\eta(y_i(\eta))=|G_n|p^{-n}Q_\eta(u_i).
\end{equation}
We have used $\iota_n\varphi x_i=\iota_{n-1} x_i$, whose coefficients
are in the preceding layer and hence killed by $e_\theta$. In
particular $x_i$ may be replaced by $u_i$. The common factor in
\eqref{eq:CC} depends only on the layer. The use of the entire
expansion gives a single bound on $n$ for all $j$.

Choose $n>2m$ with $n-m$ large enough for the finitely many $u_b$
in \eqref{eq:blocks}. In the direct sum
\[
 F_n=\bigoplus_{b\bmod p^m}\zeta_{p^n}^{\,b}F_{n-m}
\]
let $P_\delta$ multiply the unit summands by $\delta(b)$ and kill
the others, extending scalars on the coefficient side. The nonunit
summands add up to $F_{n-1}$. Since
$\sigma_cP_\delta=\delta(c)^{-1}P_\delta\sigma_c$, we have
$e_\theta P_\delta=P_\delta e_{\theta\delta}$.
In particular $P_\delta b_{\theta\delta}=b_\theta$, as it fixes
$\zeta_{p^n}$, and it identifies these two primitive lines.
For each block
\[
 \iota_n(X^b\varphi^m u_b)
       =\zeta_{p^n}^{\,b}\exp(bt/p^n)\iota_{n-m}u_b .
\]
Every Laurent coefficient has its field part in the indicated summand.
Consequently $Q_\eta(M_\delta u_i)=Q_{\eta\delta}(u_i)$. Expanding
the left hand side by \eqref{eq:evaluate} and applying \eqref{eq:CC}
gives \eqref{eq:dualexp}. By Lemma~\ref{lem:localdim} the kernel
of each dual exponential is the finite subspace. This completes the
proof of Proposition~\ref{prop:transport}.

\subsection{Transport of logarithms}\label{sec:adjoint}
For a local coefficient $X$ let $B=X^!$. Define $J_{\delta,X}(\eta)$
by the perfect local Tate pairings, with $x\in\cH_{\eta\delta}(X)$
and $y\in\cH_{\eta^{-1}}(B)$, through
\begin{equation}\label{eq:J}
 \langle J_{\delta,X}(\eta)x,y\rangle_\eta
   =\langle x,A_{\delta,B}((\eta\delta)^{-1})y\rangle_{\eta\delta}.
\end{equation}
It takes $\cH_{\eta\delta}(X)$ isomorphically to $\cH_\eta(X)$ and
is natural in $X$. By orthogonality of finite subspaces it identifies
$U_{\eta\delta}(X)$ with $U_\eta(X)$. By adjunction between $\exp$
and $\exp^*$, there is a scalar $c_{\delta,\eta}$ such that
\begin{equation}\label{eq:log}
       \log_{\BK,\eta}(J_{\delta,X}(\eta)x)
                 =c_{\delta,\eta}\log_{\BK,\eta\delta}(x),
       \qquad x\in U_{\eta\delta}(X),\quad c_{\delta,\eta}\ne0 .
\end{equation}
Indeed the dual exponential of $B$ is onto the dual of the logarithm
target. The scalar accounts for the choice of bases of paired
character lines. This adjoint construction suffices for
Theorems~\ref{thm:central}--\ref{thm:places} in the cyclotomic tower.

\section{A reciprocity identity for extensions of length three}
\label{sec:mvobs}

The first variation of a global class gives one relation among local
periods. We compute it for a general additive character, allowing several
places above $p$. The calculation serves the purpose of the lifting
argument in \cite[Proposition 6.3]{Price}. The use of the sum of the
local invariants will allow the individual obstructions to be nonzero.

\subsection{The local derivative}
Write $B_e=B_{\rm cris}^{\varphi=1}$ and $T=E(1)$. If $L/\Qp$ is
finite and $M$ is de Rham over $L$, put $D_L(M)=D_{\dR,L}(M)$.
We use the identification
\begin{equation}\label{mvobs:dR}
 D_L(M)\ \xrightarrow{\ \sim\ }\ H^1(L,B_{\dR}\otimes_{\Qp}M),
 \qquad d\longmapsto [g\mapsto \log_p\chi(g)\,d].
\end{equation}
The image from $H^1(L,B_{\dR}^+\otimes_{\Qp} M)$ is
$\Fil^0 D_L(M)$, and $H^2(L,B_{\dR}^+\otimes_{\Qp} M)=0$.
Indeed, by \cite[Theorem 2.21]{Nak} one can use the two term complexes
of the differential modules. In a filtered basis of $D_L(M)$, a
vector of filtration degree $j$ contributes a lattice
$t^{-j}L_\infty[[t]]$ in $L_\infty((t))$, with
$L_\infty=L(\mu_{p^\infty})$. At a sufficiently large finite level
the operator $\gamma-1$ for a generator of the procyclic subgroup
acts invertibly on the terms of nonzero degree, by multiplication
by $\chi(\gamma)^h-1$ in degree $h$. Only the constant term
contributes to the cokernel. It occurs in the lattice precisely for
$j\geq 0$. Dividing the value on $\gamma$ by $\log_p\chi(\gamma)$
is compatible with restriction to higher levels. Taking invariants
under the finite quotient gives \eqref{mvobs:dR} and the asserted
image. One can perform the calculation over the underlying $\Qp$-space
and retain the coefficient action throughout.

Let $\ell:G_{K,S}\to\Qp$ be a continuous additive character. Define
$a_v\in K_v$ for $v\mid p$ to be the coordinate of $\ell|_{G_{K_v}}$
in \eqref{mvobs:dR} for $M=\Qp$. If this restriction is $a\log_p\chi$
plus an unramified character, then $a_v=a$. In fact the kernel of
$H^1(K_v,\Qp)\to H^1(K_v,B_{\dR})$ is exactly the unramified line.
By local duality and the finite dimension formulas
\cite[Proposition 3.8 and Corollary 3.8.4]{BK},
$H_g^1(K_v,\Qp)=H_f^1(K_v,\Qp)$ has dimension one, since
$D_{{\rm cris},K_v}(\Qp(1))^{\varphi=1}=0$. The unramified line
is crystalline. In particular if $\ell\ne0$, some $a_v$ is nonzero.
Otherwise $\ell$ would be unramified everywhere, since units away
from $p$ admit no nonzero continuous additive character into $\Qp$.
Such a global character factors through a finite narrow class group.

For a representation $M$ write $M_s=M(1-s\ell)$ over $E[s]/(s^2)$,
so the action of $g$ is multiplied by $1-s\ell(g)$. Denote the
cochain differential for this action by $d_s$ and the original one
by $d$. Suppose $H^0(L,B_e\otimes M)=0$, with $L=K_v$.
Then the Bloch--Kato exponential identifies
$D_L(M)/\Fil^0$ with $\fH(L,M)=H_e^1(L,M)$.
For $z_s\in H^1(L,M_s)$ reducing to $x\in\fH(L,M)$ choose
cocycles with $z_s\bmod s=x$ and write $x=du$ over $B_e$. Set
\begin{equation}\label{eq:mvderivative}
 \partial_e z_s=
 \left[\frac{z_s-d_su}{s}\right]_{\dR}\in D_L(M),
\end{equation}
where the brackets take the class over $B_{\dR}$ and then the
inverse of \eqref{mvobs:dR}. The numerator takes values in
$s(B_e\otimes M_s)$, canonically identified with $B_e\otimes M$
after division by $s$. The primitive $u$ is unique. Changing the
representative by $d_s(m_0+sm_1)$ changes $u$ by $m_0$ and the
quotient by $dm_1$.

With the difference map from $B_e\oplus B_{\dR}^+$ to $B_{\dR}$,
the class of $u$ modulo the positive lattice represents
$\log_{\BK}x$. Choose a lift $d_x\in D_L(M)$ of this logarithm.
Writing $z_s=x+sz_1$, the cocycle in \eqref{eq:mvderivative} at $g$
is $z_1(g)+\ell(g)gu$. Its difference from $\ell(g)d_x$ is a
cocycle in $B_{\dR}^+\otimes M$, since $gu-d_x=g(u-d_x)$.
Thus
\begin{equation}\label{eq:mvmod}
           \partial_e z_s\bmod\Fil^0=a_v\log_{\BK}x.
\end{equation}
This proof works for arbitrary $a_v\in K_v$ arising from $\ell$.

\subsection{The central coordinate}
Take $W=V\theta^{-1}$ over $K$, with $\theta$ of finite order.
For the calculation assume that at every $v\mid p$ the
$B_e$-invariants of $W$ and $W^!$ vanish, and at every finite
$v\nmid p$ we have $H^0(K_v,W)=H^1(K_v,W)=0$.
These hypotheses hold for a pure coefficient of weight $-1$ and
all its finite twists. Indeed, in a local monodromy string of length
$h+1$ the geometric Frobenius eigenvalues on its terminal space have
absolute value $(Nv)^{(-1-h)/2}$, by
\cite[Proposition 2.1]{XIII}. This excludes Weil invariants in the
monodromy kernel for both $W$ and $W^!$. At $p$ these invariants
compute crystalline periods fixed by $\varphi$, and away from $p$
the assertion in degree one follows by local duality and Euler
characteristic.

Given $x\in\fH(K,W)$ and $y\in\fH(K,W^!)$, denote by $N_y$ the
extension of $\one$ by $W^!$ representing $y$. Put $D_y=N_y^!$.
Choose a finite class $r$ above $x$ in the sequence
\begin{equation}\label{mvobs:three}
 0\longrightarrow T\longrightarrow D_y\longrightarrow W
       \longrightarrow0,\qquad
 r\in\fH(K,D_y),\qquad
 0\longrightarrow D_y\longrightarrow N\longrightarrow\one
       \longrightarrow0 ,
\end{equation}
where the last extension represents $r$. Existence follows from
\cite[Theorem 5.1]{XIII}. The identity below holds for any such lift.

Fix $v\mid p$ and put $L=K_v$, $F_v=\Fil^0D_L(W)$ and
$Q_v=D_L(W)/F_v$. Choose an $L\otimes_{\Qp}E$-linear complement
to $F_v$ and use it to view $Q_v$ as a subspace. Write $\pr_{F_v}$
for projection along it. For several twists of $V$ we tensor the
same complement with the respective de Rham lines. Since $y_v$ is
exponential, the unit has a unique invariant lift over $B_e$ in
$N_y$. Dualizing gives an equivariant splitting $j$ of
$D_y\to W$ over $B_e$. Extending $j$ to $B_{\dR}$ gives coordinates
\[
       D_L(D_y)=D_L(W)\oplus D_L(T),\qquad D_L(T)=L\otimes_{\Qp}E .
\]
In the last identification we use the Tate basis for which the
Kummer logarithm is $\log_p$ on units. Since $\Fil^0D_L(T)=0$,
strictness and the vanishing of $H^0(L,B_e\otimes D_y)$ give unique
coordinates
\begin{align}
 \Fil^0 D_L(D_y)&=\{(f,\beta_{y,v}(f)):f\in F_v\},
       \label{mvobs:graph}\\
 \log_{\BK}r_v&=[(w_v,c_v)],\qquad
          w_v=\log_{\BK}x_v\in Q_v,\quad c_v\in L\otimes_{\Qp}E .
       \label{mvobs:centre}
\end{align}
Here $H^0$ vanishes by the sequence for $D_y$ and vanishing for
$T$ and $W$. In the splitting of $N_y$ the difference of a filtered
unit lift and the invariant lift represents $\log_{\BK}y_v$.
A filtration zero map from $N_y$ to $T$ kills that filtered lift.
Consequently $\beta_{y,v}(f)$ is the negative of the evaluation of
$\log_{\BK}y_v$ on $f$, with the difference convention above. In
particular the graph uses only a period of the first extension.

\begin{proposition}[Reciprocity for the central coordinates]
\label{mvobs:identity}
If $z_s\in H^1(G_{K,S},W_s)$ reduces to $x$, then
\begin{equation}\label{mvobs:sum}
 \sum_{v\mid p}\operatorname{Tr}_{K_v/\Qp}
    \left(a_v c_v+
       \beta_{y,v}\bigl(\pr_{F_v}\partial_e z_{s,v}\bigr)\right)=0 .
\end{equation}
The trace is extended $E$-linearly.
\end{proposition}
\begin{proof}
Choose representatives of $r$ and $z_s$ with identical projection
to $W$. We may enlarge $S$ to contain all ramified places. Lift the
pair to a continuous one-cochain $q_s$ using
\[
 0\longrightarrow sT\longrightarrow (D_y)_s
   \longrightarrow D_y\times_W W_s\longrightarrow0 .
\]
The class $\mathcal O=[d_s q_s/s]\in H^2(G_{K,S},T)$ has local
invariants summing to zero by global reciprocity
\cite[Theorem I.4.10]{Milne}, applied to the finite Tate modules
and then by passage to rational coefficients. At a finite place away
from $p$, $H^1(K_v,W_s)=0$ by the exact sequence with both ends
$W$. Also $r_v=0$, since the unramified subspace has dimension
$h^0(K_v,D_y)=0$. The pair is locally zero in cohomology by
$H^0(K_v,W)=0$ and the exact sequence defining the fibre product.
The archimedean terms vanish over $E$.

At $v\mid p$ omit the place subscript and write $r=du$ over
$B_e\otimes D_y$, with projection $u_W$ to $B_e\otimes W$.
In $B_e\otimes (D_y)_s$ the cocycle
\[
 b_s=d_su+s\,j\left(\frac{z_s-d_su_W}{s}\right)
\]
lifts the same pair. Indeed the quotient inside $j$ is a cocycle for
the original action and the summand containing it is multiplied by $s$.
Thus $b=(q_s-b_s)/s$ is a one-cochain in $B_e\otimes T$ and
$db=d_s q_s/s$. Choose $b^+$ in $B_{\dR}^+\otimes T$ of degree one
with $db^+=db$, possible by the vanishing in degree two above.
In the fundamental sequence tensored with $T$, the connecting
homomorphism sends
\[
                h=[b-b^+]_{\dR}\in D_L(T)
\]
to $\mathcal O_v$, since the cochain pair $(b,b^+)$ has differential
$(db,db)$.

Let $d_r=(w,c)$ in \eqref{mvobs:centre}. Then $u-d_r$ is in
$B_{\dR}^+\otimes D_y$. After inclusion into $B_{\dR}\otimes D_y$,
the cocycle representing $h$ differs from
\[
   g\longmapsto \ell(g)d_r-
                 j\left(\frac{z_s-d_su_W}{s}\right)(g)
\]
by a cocycle in the positive lattice. Indeed the difference consists
of the coefficient of $s$ in $q_s$, the term $\ell(g)g(u-d_r)$
and $-b^+$. This calculation applies $j$ before passing to the
filtration quotient. By \eqref{mvobs:dR}, in $D_L(D_y)/\Fil^0$ we get
\[
        [(0,h)]=[(a_vw-\partial_e z_s,\ a_vc)] .
\]
The first coordinate on the right is $-\pr_{F_v}\partial_e z_s$
by \eqref{eq:mvmod}. Subtracting the corresponding graph vector of
\eqref{mvobs:graph} gives $h=a_vc+\beta_y(\pr_{F_v}\partial_e z_s)$.

Finally the local invariant of the boundary of $h$ is
$\pm\operatorname{Tr}_{L/\Qp}h$, with one common sign. Indeed
\eqref{mvobs:dR} represents the class as a cup product of
$\log_p\chi$ and $h$ in degree zero. Its boundary is, up to the
cup product sign, $\log_p\chi$ paired with $\exp_T(h)$. For small
$h\in L$ the latter is the Kummer class of $\exp(h)$, so local
reciprocity gives $\pm\log_p N_{L/\Qp}\exp(h)=
\pm\operatorname{Tr}_{L/\Qp}h$. Extend by linearity and sum the local
invariants to obtain \eqref{mvobs:sum}.
\end{proof}

\section{A local comparison to first order}\label{sec:mvlocal}

The argument of \cite[\S4]{Price} compares several deformations by
moving their local conditions into a common space. We need to vary the
unramified character as well, and to allow arbitrary Hodge--Tate
weights. We shall read both the logarithm and the derivative from
one inclusion of differential period lattices.

For a de Rham representation $B$ over a finite extension $L/\Qp$, put
\[
 D_0=D_{\dR,L}(B),\qquad F=\Fil^0 D_0,\qquad Q=D_0/F.
\]
Fix a splitting of this quotient and let $\pr_F$ be the resulting
projection. We extend coefficients to a finite extension $E'/E$
containing the data at the point under consideration. Write
$R_s=E'[s]/(s^2)$. For a local tower with group $P$ write
\[
 \cH_P(B)=H^1(L,T_B\otimes_{\cO_E}\cO_E[[P]]^\iota)[1/p]
\]
with the convention of Section~\ref{sec:spec}. A character
$\kappa_s=\kappa(1+s\ell)$ gives the coefficient
$B\kappa^{-1}(1-s\ell)$, and $\partial_e$ denotes
\eqref{eq:mvderivative}. We remove finite character lines on the
de Rham side using the same basis for the logarithm and the derivative.

For $L=\Qp$ take $P=\Ga\times U$, where $U$ is the Galois group of
the unramified $\Zp$ extension, with arithmetic Frobenius $\sigma$.
Write $Y=[\sigma]-1$. On each branch use the ring
\begin{equation}\label{mvloc:ring}
 \mathcal A=
 \left\{\sum_{h\in\Z}a_h(Y)Z^h\ \middle|\,
 \begin{aligned}
 &a_h\in\cO_E[[Y]][1/p],\quad \inf_h\vp(a_h)>-\infty,\\
 &\vp(a_{-h})\ge rh-c\quad(h>0)\text{ for some }r>0,\ c\in\R
 \end{aligned}\right\}.
\end{equation}
The valuation of a series is the infimum over its coefficients.
The series converge for $0<\vp(Z)<r$ and $|Y|_p<1$.
In particular one can evaluate a fixed finite list, including first
derivatives, on a common domain of this form.

\begin{proposition}\label{mvloc:comparison}
Let $d=\dim_E B$. Over $\Qp$ there is a linear map of modules over
the Iwasawa algebra, on each branch,
\[
            \mathsf C_B:\cH_{\Ga\times U}(B)\longrightarrow
                                  \mathcal A^d .
\]
Fix finitely many pairs $(\xi_i,\tau_i)$ of finite characters of
$\Ga$ and $U$, with $\xi_i|_\Delta=1$. Write
\[
 \omega_s=\omega(1+sa\log_p\chi),\quad
 \rho_s=\rho(1+s\mu),\quad \ell=a\log_p\chi+\mu ,
\]
where $\omega$ has conductor $p^n$, $\rho$ has finite order on $U$,
$a\in\Qp$, and $\mu:U\to\Qp$ is continuous and additive.
Let $z_{i,s}$ be combinations over
$R_s$ of Iwasawa classes specialized at
$(\omega_s\xi_i,\rho_s\tau_i)$. Form their columns $X_{i,s}$ by
taking the same combinations of the columns of $\mathsf C_B$
evaluated there and multiplying on the left by
$A_{\xi_i,B}(\omega_s)$ from Proposition~\ref{prop:transport}.

For all sufficiently large $n$ there is a subspace
$C_\omega\subset (E')^d$ of dimension $\dim_E Q$ such that
\begin{equation}\label{mvloc:condition}
        x_i=z_{i,0}\text{ is finite}\quad\Longleftrightarrow\quad
                              X_{i,0}\in C_\omega .
\end{equation}
Suppose the $x_i$ are finite and the $X_{i,s}$ belong to a common
free direct summand $C_s\subset R_s^d$ reducing to $C_\omega$.
There is then one $E'$-linear map $A:Q_{E'}\to F_{E'}$ with
\begin{equation}\label{mvloc:common}
       \pr_F\partial_e z_{i,s}=A\log_{\BK}x_i\qquad\text{for all }i .
\end{equation}
The threshold is independent of $\rho,a,\mu$, including $a=0$.

Over any finite $L/\Qp$ one may instead use just its unramified
$\Zp$ extension, with parameter $Y$ defined by the local arithmetic
Frobenius. There is a linear map from $\cH_U(B)$ to a finite free
$\cO_E[[Y]][1/p]$-module for which \eqref{mvloc:condition} holds
with $C=0$ at characters of sufficiently large order. If the columns
vanish to first order for an unramified deformation, then
$\partial_e z_{i,s}=0$, so \eqref{mvloc:common} holds with $A=0$.
\end{proposition}

We prove the proposition in stages. First we construct the columns
and check their specialization over $R_s$. We then compute the
derivative using an auxiliary module with a larger period lattice.

\subsection{Bounded columns in two variables}

Write $L_m/\Qp$ for the unramified extension of degree $p^m$,
$U_m=\Gal(L_m/\Qp)$, and $S_m=\Zp[U_m]$. Choose
$\beta_m\in\cO_{L_m}$ compatible under trace, with $\beta_0=1$.
Such choices exist by surjectivity of the unramified traces.
As in the construction of the Yager module in \cite[\S3]{LZ}, put
\[
 g_m=\sum_{u\in U_m}u(\beta_m)[u]^{-1}\in\cO_{L_m}[U_m].
\]
The $g_m$ are compatible units. Indeed their augmentations are $1$
and $U_m$ is a $p$-group. Acting on the unramified coefficients gives
$g(g_m)=[\bar g]g_m$ and $\varphi g_m=[\sigma]g_m$.
Thus for $D_T=D(T_B)$, changing basis in Fontaine's ring and taking
$\ker\chi$ invariants gives
\[
 D(T_B\otimes_{\Zp}S_m^\iota)=g_m(D_T\otimes_{\Zp}S_m).
\]
In this basis $\Ga$ acts as before, while Frobenius and its left
inverse become $[\sigma]\varphi$ and $[\sigma]^{-1}\psi$.

Start with an integral class in the two towers. Shapiro at $L_m$
and the integral isomorphism of \cite[Theorem II.1.3]{CC} in the
cyclotomic tower give compatible representatives
\begin{equation}\label{mvloc:representatives}
  g_m x_m,\qquad \psi x_m=[\sigma]x_m,\qquad
  y_m=(1-[\sigma]\varphi)x_m\in D_T^{\psi=0}\otimes_{\Zp}S_m .
\end{equation}
Compatibility here is under the group ring projections, by
functoriality in the induced coefficient. Choose the $u_i$ of
Section~\ref{sec:transport} from an integral basis of
$(1-\varphi)D_T^{\psi=1}$. We show that the expansions of all group
coefficients of $y_m$ in this basis have a common bound on their
negative Laurent tails.

Since $\psi^{p^m}x_m=x_m$, every coefficient of $x_m$ lies in the
compact lattice $D_T^\sharp$. Indeed, for a periodic vector, apply
\cite[Remark II.6.6(ii)]{ColMir} to a lattice containing it, using
arbitrarily large multiples of the period, and intersect the
$D_T^\sharp+p^bD_T$ over $b$. Hence the coefficients of $y_m$ lie in
the compact additive group
\[
             H=(D_T^\sharp+\varphi D_T^\sharp)\cap\ker\psi .
\]
By \cite[Corollary II.7.2]{ColMir} the lattice $D_T^\sharp$ lies in
a fixed overconvergent model. The integral forms of
\cite[Theorem I.5.2(ii) and Corollary V.1.13(i)]{Col} therefore give
unique expansions of elements of $H$ with integral, bounded,
overconvergent coefficients. Work here in the full group ring,
writing the coefficients on the group elements of $\Delta$.

For clarity, a compactness argument gives the uniform estimate.
Let $L_b$ be the additive group of integral Laurent series on these
components satisfying $\vp(c_{-h})\ge h/b-b$ for $h>0$.
It is compact in the coefficient topology. The map
$(\lambda_i)\mapsto\sum_i\lambda_i u_i$ from $L_b^d$ to $D_T$
is continuous for the weak topology. For the positive part use
continuity of the Iwasawa action on the chosen lifts of the $u_i$.
The negative tail vanishes uniformly modulo each fixed power of $p$,
since $Z^{-h}u_i\in D_T$ by the integral isomorphism of
\cite[Theorem I.5.2(ii)]{Col}. The image intersects $H$ in a closed
subgroup, and these subgroups, for integers $b\ge1$, increase to $H$.
By Baire's theorem one has interior and hence finite index.
Increasing $b$ to include finitely many coset representatives gives
a single bound for all of $H$.

Expand $y_m$ and take the inverse limit of each coefficient using
$\varprojlim_m\cO_E[U_m]=\cO_E[[Y]]$. The estimate survives since
divisibility by a fixed power of a uniformizer can be tested in
every finite quotient. The resulting coordinates give $\mathsf C_B$
after inverting $p$ and taking a branch. Linearity follows from the
finite level constructions. This order of operations covers $p=2$.

\subsection{Specialization over the dual numbers}

We check that the power series just constructed give the required
classes even when both variables move. Write $(\omega_s,\rho_s)$ for
the point, absorbing a translation into its finite parts for now.
By scaling $s$ we can take values in
$R_s^+=\cO_{E'}[s]/(s^2)$. Modulo $p^b$, $\rho_s$ factors through
some $U_m$. Evaluating \eqref{mvloc:representatives} and passing to
the limit over $b$ gives
\[
 \begin{split}
 &g_{\rho_s}\in
   (\widehat{\cO}_{L_\infty}\otimes_{\Zp}R_s^+)^\times,\qquad
   x_s\in D_T\otimes_{\cO_E}R_s^+,\\
 &u_s=\rho_s(\sigma),\qquad
   \Phi_{u_s}=u_s\varphi,\quad \Psi_{u_s}=u_s^{-1}\psi,\qquad
   \Psi_{u_s}x_s=x_s .
 \end{split}
\]
Here $L_\infty=\bigcup L_m$. The completed unramified integers
embed into $W(\overline{\mathbf F}_p)$ in the period rings.
In particular $g_{\rho_s}$ times the basis of the inverse
unramified character is a crystalline period. The coordinates of
$(1-\Phi_{u_s})x_s$ are exactly the specialization of $\mathsf C_B$
in $Y$, since the negative tails truncate uniformly modulo $p^b$.
The vector $x_s$ also lies in a fixed overconvergent model.
Indeed, in an integral $\cO_E$-basis of $R_s^+$, every coordinate
of a finite level evaluation is a sum of integral multiples of
coefficients of $x_m$ and lies in $D_T^\sharp$. This lattice is
compact for the weak topology, hence closed, so the same holds at
the limit. Apply \cite[Corollary II.7.2]{ColMir} once more.

To see the compatibility with cohomology, the map
$T_B\otimes S_m^\iota\to
 T_B\otimes R_s^+(\rho_s^{-1})/p^b$ sending $t\otimes[v]$ to
$t\otimes\rho_s(v)$ is equivariant. Inside the sum of the two
lattices before reduction take the sublattice of pairs agreeing
under this map modulo $p^b$. It is stable and finite free.
The pair $(g_m x_m,g_{\rho_s}x_s)$ belongs to its module of
$\psi$ invariants, as one sees over Fontaine's integral ring before
taking $\ker\chi$ invariants. Apply the two projections and
functoriality of \cite[Theorem II.1.3]{CC}. The resulting classes
agree modulo $p^b$ at every finite cyclotomic layer. Passing to
the limit shows that $g_{\rho_s}x_s$ represents the class after
unramified specialization.

Let $h_j$ denote projection of a $\psi$ invariant to cohomology at
$F_j=\Qp(\mu_{p^j})$ as in \cite[\S II.1]{CC}, and let $w_s$
generate the $\omega_s^{-1}$ line. The full specialization equals
\begin{equation}\label{mvloc:sp}
 \operatorname{cor}_{F_e/\Qp} h_e(g_{\rho_s}x_s\otimes w_s).
\end{equation}
Indeed, modulo $p^b$ choose $j\ge e$ so that $\omega_s$ is trivial
on $\Gal(F_\infty/F_j)$ modulo $p^b$. Shapiro gives the
corestriction of $h_j(g_{\rho_s}x_s)\otimes w_s$ modulo $p^b$.
On $G_{F_j}$ the untwisted and twisted actions agree modulo $p^b$.
Apply the same sublattice argument to the two actions there, using
that $\omega_s$ is trivial on $\ker\chi$. We may thus place $w_s$
inside $h_j$. Corestrict to $F_e$ and pass to the limit over $b$.
This proves \eqref{mvloc:sp}, including the linear term in $s$.

We use the Herr complex over $F_e$, writing the $\gamma$ coordinate
first and the $\psi$ coordinate second. Take invariants of the full
finite group $\Delta$ after inverting $p$. This computes cohomology
over $\Qp$ by restriction. In particular the generator here is
that of $\Ga_*$, even when the convention in
\cite[Notation 2.3.1]{KPX} takes only the $p$-torsion subgroup.
Remove both character bases and project $x_s$ to the $\omega$
branch of $\Delta$. By restriction of \eqref{mvloc:sp} back to
$F_e$, the representative in the $(\gamma,\Psi_{u_s})$ complex is
\begin{equation}\label{mvloc:herr}
   [c|\Delta|x_s,0],\qquad c=p^{-e}\log_p\chi(\gamma),
   \qquad \gamma\text{ acting through }\omega_s(\gamma)^{-1}\gamma .
\end{equation}
The factor $c$ is the normalization of \cite[\S I.4 and \S II.1]{CC}
and $|\Delta|$ comes from summing the conjugates. Equivalently,
in the order of \cite[(2.3.3.1)]{KPX} the pair is $(0,c|\Delta|x_s)$.
These arguments apply to linear combinations over $R_s$ as well.

\subsection{Enlarging the differential lattice}

Let $D=D_{\rm rig}(B)$ over the Robba ring, $M=t^{-h}D\subset D[1/t]$
and $P(N)=N^{\psi=0}$ for $N=D,M$. Choose $h\ge0$ large enough
that $t^{-h}B_{\dR}^+\otimes B$ contains $D_0$. This inclusion
continues to hold for the de Rham space of every finite twist
after tensoring by its character line, since the latter has
filtration jump zero. Increase $h$ so that
\begin{equation}\label{mvloc:surj}
                  \Psi_u-1:M\longrightarrow M
                 \quad\text{is onto for every }u=\rho(\sigma).
\end{equation}
For this, over the affinoid algebra $E\langle U_0,U_0^{-1}\rangle$
multiply Frobenius on $D$ by $U_0$. Apply
\cite[Proposition 3.3.2(2)]{KPX} to this one family before setting
$U_0=u$. Specialization to the residue field of this closed point
is onto on the Robba modules, as one can lift the coefficients
using a fixed linear section on that finite extension, preserving
convergence on an outer annulus. Thus one $h$ works throughout.
In particular every $\Psi_u$ invariant in $M$ lifts to a
$\Psi_{u_s}$ invariant over $R_s$, by solving the linear equation
for the coefficient of $s$. We may project the lift to its branch.

We use the inclusion
\[
                         J:P(D)\longrightarrow P(M).
\]
Both the spaces and the inclusion are independent of $u_s$.
By \cite[Theorem 3.1.1]{KPX} these modules on a sufficiently small
outer annulus in character space are finite projective of rank $d$.
One can use free coordinates there. For $P(D)$ take the $u_i$
by \cite[Corollary V.1.13(ii)]{Col}, and for $P(M)$ use
$P(M)=t^{-h}P(D)$ with the action changed by $\chi^{-h}$, since
$\psi(t^{-h}x)=p^ht^{-h}\psi(x)$. We use analytic coordinates
for $J$. Boundedness was needed for the source columns in
\eqref{mvloc:ring}.

The radii can be chosen uniformly for the varying representatives.
For either module $N$, take a fixed model $N^{r_0}$ in the
valuation parameter of \cite[Definition 2.2.6]{KPX}. For sufficiently
small $r$ the operator $\psi$ maps $N^{r/p}$ into $N^r$
\cite[(3.3.2.2)]{KPX}. An invariant originally defined on a thinner
annulus belongs to the fixed model by repeated application of
$\Psi_{u_s}$, which leaves it unchanged. The same argument works with
$u$ in place of $u_s$. Shrink the annulus once for $1-\Phi_{u_s}$.
In the following formulas, a subscript $\omega_s$ on $P(N)$ means
the fiber in this fixed model, taking the branch of $\omega$ and
putting $Z=\omega_s(\gamma)-1$. This substitution is valid at all
large $n$ by \eqref{eq:radius}. On the source the coordinate of
the class \eqref{mvloc:herr} is
\[
                X_s=\big((1-\Phi_{u_s})x_s\big)_{\omega_s}.
\]
In particular this convention uses precisely the columns computed
above. A change of the parameters in a column acts by the ordinary
Taylor formula over $R_s$.

\subsection{Evaluation of the derivative}

In the notation of Section~\ref{sec:transport}, define
\[
 R_\omega:P(M)_\omega\longrightarrow D_0\otimes_E E',
 \qquad R_\omega(y)=b_\omega^{-1}e_\omega[t^0]\iota_n y .
\]
The localization uses the original Frobenius on $D[1/t]$.
The map descends to the fiber by equivariance and the division
argument of \eqref{eq:evaluate}. For the analytic ring one divides
$\lambda(Z)-\lambda(\alpha_\omega)$ by $Z-\alpha_\omega$ on the
fixed annulus, removing the singularity there. The argument permits
the extra finitely many negative powers of $t$ in $M$.

For $v\in M^{\Psi_u=1}$ in the indicated branch let
$\operatorname{sp}_\omega(v)$ be the class \eqref{mvloc:herr}
with $x_s$ replaced by $v$, at $s=0$, in the complex for $M$ with
the same twists. We claim
\begin{equation}\label{mvloc:trace}
 [\operatorname{sp}_\omega(v)]_{\dR}
      =k_{n,u}R_\omega\big((1-\Phi_u)v\big),\qquad
             k_{n,u}=|G_n|p^{-n}u^{-n}.
\end{equation}
Here we use the coordinate $g_\rho b_\omega$ for the character
line, with its representation basis understood. The same formula
holds on $D$.

Indeed, one can lift the representative to the $(\gamma,\Phi_u)$
complex keeping the first coordinate. The comparison of complexes
acts by the identity there and by $-\Psi_u$ on the other coordinate
\cite[(2.3.3.1) and Proposition 2.3.6]{KPX}. One may lift exactly
by subtracting a coboundary in the source, since the map in
degree zero is the identity. On restriction to $F_n$, the first
coordinate acquires the factor
\[
            \sum_{l=0}^{p^{n-e}-1}
                       \big(\omega(\gamma)^{-1}\gamma\big)^l .
\]
Compute the differential image at a layer $F_j$, $j\ge n$, large
enough for the lifted pair. The map takes the localization of the
first coordinate, as in \cite[Proposition 2.16, Theorem 2.21 and
the proof of Theorem 3.10]{Nak}. In the coinvariants of
$\gamma^{p^{n-e}}$ only the constant term in $t$ and the normalized
trace from $F_j$ to $F_n$ survive. Indeed on a nonzero degree the
eigenvalues of the field action are multiplied by a nontrivial
integral power of $\chi(\gamma^{p^{n-e}})$ and hence cannot be $1$.
The de Rham coordinate divides by
$\log_p\chi(\gamma^{p^{n-e}})$. Together with $c$ this gives
$p^{-n}$, and the sum with the branch projector gives $|G_n|e_\omega$.

The unramified period contributes $u^{-j}$ at $F_j$.
For $j>n$ the decomposition over residue classes modulo $p$ gives
\[
 p^{-1}\operatorname{Tr}_{F_j/F_{j-1}}\iota_j v
           =\iota_{j-1}\psi v=u\,\iota_{j-1}v .
\]
Thus the accumulated factor at $F_n$ is $u^{-n}$. The term
$\iota_n\Phi_u v$ has its coefficients in $F_{n-1}$ and is killed
by the primitive projection. This proves \eqref{mvloc:trace}.
The bound on $n$ used only the first coordinate, since the trace
can descend from an arbitrarily large $j$.

Return to $z_s$ represented by $x_s$ in $D$ and assume
$z_0$ finite. Set $W=B\omega^{-1}\rho^{-1}$ and
$W_s=W(1-s\ell)$. The high conductor kills the crystalline
modules of $W$ and $W^!$ by the inertia argument of
Lemma~\ref{lem:localdim}, uniformly in $\rho$. In particular $z_0$
is an exponential class. Its image in the cohomology of the twisted
$M$ is zero. To see this, choose a cocycle for $z_0$ and its
primitive $b$ over $B_e=B_{\rm cris}^{\varphi=1}$. By the exponential
sequence we can write $b-d_0\in B_{\dR}^+\otimes W$ with $d_0$
representing $\log_{\BK} z_0$ in $D_{\dR}(W)$. Thus $b$ belongs
also to $t^{-h}B_{\dR}^+\otimes W$. The associated $B$-pair for
the twisted $M$ retains the $B_e$ component and has this enlarged
positive lattice. The two copies of $b$ give a common primitive
there, so \cite[Theorem 2.21]{Nak} proves the assertion.

By \eqref{mvloc:herr} there exists $w\in M^{\Psi_u=1}$ with
$x_0=(\gamma-\omega(\gamma))w$ in the chosen branch.
Lift $w$ to $w_s$ by \eqref{mvloc:surj}. Then
\[
        x_s-(\gamma-\omega_s(\gamma))w_s=sv,\qquad
                                  v\in M^{\Psi_u=1}.
\]
The subtracted term gives a coboundary in \eqref{mvloc:herr}.
The de Rham image of $\operatorname{sp}_\omega(v)$ is
$\partial_e z_s$. In fact its $B_e$ image, multiplied by $s$,
is the image of $z_s$ in $H^1(B_e\otimes W_s)$, just as for the
class defining \eqref{eq:mvderivative}. The map from
$H^1(B_e\otimes W)$ induced by multiplication by $s$ is injective
since $H^0(B_e\otimes W)=0$. Here the comparisons with $B$-pairs
apply also to the deformation by forgetting to the underlying
finite dimensional coefficient space. Applying $1-\Phi_{u_s}$
and passing to the $\omega_s$ fiber kills the subtracted term.
Equation~\eqref{mvloc:trace} gives
\begin{equation}\label{mvloc:der}
 J(\omega)X_0=0,\qquad
 \partial_e z_s=k_{n,u}\,R_\omega\big([s]J(\omega_s)X_s\big).
\end{equation}
The constant term in the target vanishes, so its linear coefficient
is a well-defined element of the ordinary target fiber, independent
of a trivialization.

\subsection{A common linear map}

Take $C_\omega=\ker J(\omega)$. To determine its dimension first
put $\rho=1$. All classes at $\omega$ arise by cyclotomic
specialization by Lemma~\ref{lem:spec}. The coordinates on the source
fiber are those of the basis $u_i$, by \eqref{eq:colmez}. The
calculation \eqref{mvloc:der} applies to these classes using only
the cyclotomic tower, taking $g_\rho=1$. By \eqref{eq:CC} and
\eqref{eq:localexp}, $R_\omega J(\omega)$ has image $F_{E'}$.
Consequently $\dim C_\omega\le\dim_E Q$.

Use the auxiliary deformation $\omega_s'=\omega(1+s\log_p\chi)$.
For $X\in C_\omega$ choose any lift $X'_s$ in the source fiber
at $\omega_s'$ and put
\[
 \mathcal L_\omega(X)=
    R_\omega\big([s]J(\omega_s')X'_s\big)\bmod F_{E'}.
\]
The ambiguity is in $\im(R_\omega J(\omega))=F_{E'}$. For a
finite class in the proposition before translation, hold $\rho$
fixed and use its Iwasawa representatives with the constant
combination coefficients to give an auxiliary lift. Equations
\eqref{eq:mvmod} and \eqref{mvloc:der} give
\begin{equation}\label{mvloc:log}
              \log_{\BK}z_0=k_{n,u}\mathcal L_\omega(X_0).
\end{equation}
At $\rho=1$ the same argument with all cyclotomic classes shows
that $\mathcal L_\omega$ is onto $Q_{E'}$, since the finite
logarithm is onto. The dimension bound makes it an isomorphism.
For any $\rho$, membership of $X_0$ in $C_\omega$ implies that
the de Rham image of $z_0$ vanishes by \eqref{mvloc:trace}.
Since $H_g^1=H_f^1$ here, this proves the converse to the first
assertion of \eqref{mvloc:der}.

Apply the block multiplication $M_\xi$ of \eqref{eq:blocks} to
both $P(D)$ and $P(M)$. It commutes with $J$, since the block
projections are functorial. The semilinearity in \eqref{eq:tw}
holds on the analytic modules by the same subgroup decomposition
\cite[Proposition V.1.14]{Col}. It gives a map from the
$\omega_s\xi$ fiber to the $\omega_s$ fiber. Furthermore
\[
                    R_\omega M_\xi=R_{\omega\xi}.
\]
Indeed the field coefficient of each block at $F_n$ belongs to
$\zeta_{p^n}^b F_{n-m}$ as in Section~\ref{sec:transport}, also
for elements with a pole in $t$. The field operator sends
$b_{\omega\xi}$ to $b_\omega$. In particular $M_\xi$ identifies
$C_{\omega\xi}$ with $C_\omega$. On a section vanishing at $s=0$,
taking the linear coefficient after transport uses only the
ordinary fiber of the transport. Applying this to $J(\omega_s')$
on lifts gives $\mathcal L_\omega M_\xi=\mathcal L_{\omega\xi}$
on $C_{\omega\xi}$. This also proves \eqref{mvloc:condition} for
the translated columns.

For the common lift $C_s$ define
\[
 G:C_\omega\longrightarrow D_0\otimes_E E',\qquad
 G(X)=R_\omega\big([s]J(\omega_s)X_s\big),\qquad X_s\in C_s,\quad X_0=X .
\]
Any two lifts differ by $sC_\omega$, so $G$ is well defined and
linear. Put $u_i'=(\rho\tau_i)(\sigma)$. After transport the two
formulas \eqref{mvloc:der} and \eqref{mvloc:log} read
\[
 \partial_e z_{i,s}=k_{n,u_i'}G(X_{i,0}),\qquad
 \log_{\BK}x_i=k_{n,u_i'}\mathcal L_\omega(X_{i,0}).
\]
The unramified factor cancels separately for each $i$. This proves
\eqref{mvloc:common} with $A=\pr_F G\mathcal L_\omega^{-1}$.
Only the auxiliary deformation used a prescribed nonzero
cyclotomic derivative.

\subsection{Purely unramified variation}

Let $L/\Qp$ be finite of residue degree $f$. Now $U$ is the local
unramified $\Zp$ quotient and $g\mapsto \sigma^{u(g)}$ is the
quotient map. Put $R=\cO_E[[Y]][1/p]$. We construct
$\dim_E Q$ columns in $\cH_U(B)$ that span the finite classes at
all characters of sufficiently large order and remain exponential
under unramified deformation.

Let $\mathcal W=W(\overline{\mathbf F}_p)$ with Witt Frobenius
$\sigma_0$. Choose $r_0=1$ and successively solve
\[
  (\sigma_0^f-1)r_j=r_{j-1}\quad(j\ge1),\qquad
                       r(Y)=\sum_{j\ge0}r_jY^j\in\mathcal W[[Y]] .
\]
This is possible by surjectivity of $x\mapsto x^{p^f}-x$ on the
residue field and successive lifting modulo powers of $p$.
The unit $r$ satisfies $gr=(1+Y)^{u(g)}r$, first on integral
powers of Frobenius and then by continuity. Multiplication by
$r$ at $Y=\rho_s(\sigma)-1$ trivializes the unramified twist
over $B_{\rm cris}$ and preserves the positive de Rham lattice.

Choose de Rham representatives $d_j$ of an $E$-basis of $Q$. For
a common large $h$ take the classes of $r(Y)d_j$ coefficient by
coefficient in the right term of the Banach exact sequence
\cite[\S8.2]{FontaineCp}
\[
 0\longrightarrow B\longrightarrow
  (B_e\cap t^{-h}B_{\dR}^+)\otimes_{\Qp}B
  \longrightarrow (t^{-h}B_{\dR}^+/B_{\dR}^+)\otimes_{\Qp}B
  \longrightarrow0 .
\]
These coefficients are bounded, since $\mathcal W\subset A_{\rm inf}$
has bounded image in each $B_{\dR}^+/t^h$. The open mapping theorem
gives lifts $b_j(Y)$ with bounded coefficients in the middle space.
Then
\[
             g\longmapsto (1+Y)^{-u(g)}g b_j(Y)-b_j(Y)
\]
takes values coefficientwise in $B$. The compact group acts by a
uniformly bounded family of operators, and the binomial coefficients
are integral. A single power of $p$ therefore clears denominators
into $T_B[[Y]]$, where continuity follows coefficientwise. This
gives the promised Iwasawa columns. The bounded lifts converge also
at the deformed point, where the columns are the exponential
boundaries of $r(\rho_s(\sigma)-1)d_j$.

For a finite character $\rho$, multiplication by its period
identifies the crystalline space with that of $B$ and changes
$\varphi^f$ to $\rho(\sigma)\varphi^f$. Thus only finitely many
values of $\rho(\sigma)$ can yield a Frobenius fixed vector,
and likewise for the dual with the inverse character.
By \cite[Proposition 3.8 and Corollary 3.8.4]{BK}, away from
these values the exponential is an isomorphism onto the finite
space. Hence the columns are independent over $\operatorname{Frac}R$.
Complete them to a basis there and project to the complementary
coordinates, clearing a common denominator on the finitely generated
module $\cH_U(B)$. This gives the asserted map over $R$.

Indeed the argument of Lemma~\ref{lem:spec} applies to $U$ over
$L$ and also to evaluation at $Y=\rho_s(\sigma)-1$. For the latter
first extend scalars to $R_s^+$, then impose the single linear
parameter after translation. The next cohomology group has no
kernel for this parameter away from its finite torsion support,
as follows also by filtering by $s$. The chosen basis and the
projection therefore specialize as claimed away from finitely
many values, including on the first infinitesimal neighborhood.
A class with zero projected column there is a combination of the
exponential columns. It has a primitive $b_0+sb_1$ over $B_e$,
so subtracting the deformed coboundary of $b_0$ and dividing by
$s$ leaves the coboundary of $b_1$. This proves $\partial_e=0$
and completes the proof of Proposition~\ref{mvloc:comparison}.

If the entire local quotient is trivial, one simply uses the
constant projection $H^1(L,B)\to H^1(L,B)/\fH(L,B)$.
When the finite classes are exponential and $H^0(L,B_e\otimes B)=0$,
vanishing of this projection in both degrees again gives
$\partial_e=0$, since the local deformation is constant.

\section{Simultaneous lifting in several variables}\label{sec:mvlifting}

We show how to deform global classes at several translates of one
character. At each place above $p$ a single linear map will describe
part of the local derivative for all the translates. Its number of
entries is independent of the number of characters. The construction
starts with an arbitrary infinite set of characters, so it applies to
a putative infinite set of exceptions.

\subsection{Choosing the quotient}

Let $S$ contain the places above $p$ and all places of ramification
under consideration. We allow the archimedean places in $G_{K,S}$.
In this section $\Gamma$ denotes a free abelian pro-$p$ quotient
of the global group, written additively. We denote the torsion free
cyclotomic quotient over $\Qp$ by $\Gamma_*(\Qp)$.

\begin{lemma}\label{mvli:sequence}
From any infinite set of distinct characters of $G_{K,S}$ of finite
$p$-power order, one can extract a sequence of the form
$\theta_*(\theta_n\circ q)$, where $\theta_*$ is fixed of finite
$p$-power order and
\[
 q\colon G_{K,S}\twoheadrightarrow\Gamma\simeq\Zp^r,\qquad r>0 .
\]
For a fixed ordered basis $b_1,\ldots,b_r$ of $\Gamma$, write
$m_{n,j}=\log_p\operatorname{ord}(\theta_n(b_j))$. Then
\begin{equation}\label{mvli:gaps}
 m_{n,r}\longrightarrow\infty,\qquad
 m_{n,j}-m_{n,j+1}\longrightarrow\infty\quad(1\le j<r).
\end{equation}
If the original characters factor through a given free abelian
pro-$p$ quotient of finite rank, the new quotient and the fixed
character may both be taken through it.
\end{lemma}

\begin{proof}
The maximal abelian pro-$p$ quotient unramified outside $S$ is a
finitely generated $\Zp$-module. Indeed, by class field theory the
inertias are images of the local units, with finitely generated
pro-$p$ quotients at $p$ and finite ones elsewhere. The remaining
unramified quotient is finite by finiteness of the class group.
The infinite places can add only finite groups. Split off the torsion
and pass to a subsequence on which its character is constant.

On the free part the orders are unbounded. Take a subsequence of
orders tending to infinity, attained on one fixed basis vector $b_1$.
For each remaining basis vector write its value as a $\Zp$-power
of the value on $b_1$. By compactness the vector of exponents has a
convergent subsequence. Subtract the respective limiting multiples
of $b_1$ from the remaining vectors. The order exponents on the new
vectors fall below the first by amounts tending to infinity. Indeed
the differences of the exponents from their limits tend to zero
$p$-adically. Repeat on the span of the remaining vectors whenever
their orders are unbounded. Changes within that span preserve the
previous gaps. When their orders are bounded, pass to a subsequence
with constant values on the remaining basis vectors. Extend these
values trivially on the already selected vectors and combine them
with the torsion character to obtain $\theta_*$. Dividing by it
allows us to discard the constant directions. The construction
works equally on a prescribed quotient.
\end{proof}

Absorb $\theta_*^{-1}$ into the coefficient and suppress $q$ in
character twists. Every fixed $0\ne h\in\Gamma$ satisfies
$\operatorname{ord}\theta_n(h)\to\infty$, by its first nonzero
coordinate in the basis of Lemma~\ref{mvli:sequence}. Fix finitely
many characters $\delta_i$ of finite order trivial on
$b_2,\ldots,b_r$. For every fixed finite extension $E/\Qp$, each
$\theta_n\delta_i$ is conjugate to $\theta_n$ over $E$ for all large
$n$. In fact, if $\delta_i$ has order dividing $p^d$, multiplication
of the first value by $\delta_i(b_1)$ is effected by a power
congruent to $1$ modulo $p^{m_{n,1}-d}$. This fixes the other
values by \eqref{mvli:gaps} and fixes
$E\cap\Qp(\mu_{p^\infty})$ for large $n$. This also works at $2$.

\subsection{The lifting statement}

Fix a nonzero continuous additive character
$\ell\colon\Gamma\to\Qp$. Put $s^2=0$, so the deformation of
$\theta_n$ is $\theta_{n,s}=\theta_n(1+s\ell)$. For the restriction
$B=V|_{G_{K_v}}$ at $v\mid p$ set
\[
 D_v=D_{\dR,K_v}(B),\qquad F_v=\Fil^0D_v,\qquad Q_v=D_v/F_v .
\]
Fix a $K_v\otimes_{\Qp}E$-linear complement to $F_v$ and denote the
corresponding projection by $\pr_{F_v}$. We use the same complement
tensored with the twist line. We enlarge $E$ for fixed local data
and extend scalars further for character values. Dimensions of
$D_v,F_v,Q_v$ over the coefficient field count all embeddings at $v$.

\begin{proposition}\label{mvli:lift}
Let $V$ be semisimple geometric of weight $-1$ over $K$, unramified
outside $S$. At every $v\mid p$ assume at least one of the following.
\begin{enumerate}
\item On inertia the map $q$ factors through the cyclotomic character.
\item There is a $G_{K_v}$-stable subspace $B^+\subset B$ whose
Hodge--Tate labels are all positive at every embedding, with all
labels of $B^-=B/B^+$ nonpositive at every embedding.
\end{enumerate}
For all sufficiently large $n$, put
$W_i=V\otimes(\theta_n\delta_i)^{-1}$ and
$W_{i,s}=W_i(1-s(\ell\circ q))$ over the dual numbers.
For any $x_i\in\fH(K,W_i)$ there exist lifts
$z_{i,s}\in H^1(G_{K,S},W_{i,s})$ of $x_i$ and, for each $v\mid p$,
a common linear map
$A_v\colon Q_v\to F_v$ over the enlarged coefficient field such that
\begin{equation}\label{mvli:common}
 \pr_{F_v}\partial_e(z_{i,s}|_v)
        = A_v\log_{\BK}(x_i|_v)\qquad\text{for all }i .
\end{equation}
Here $\partial_e$ is defined in \eqref{eq:mvderivative}, and both
sides are read after removing the same one dimensional twist by
the local identifications below. The maps may vary with $n$.
In algebraic de Rham coordinates the comparison requires at most
$\sum_{v\mid p}\dim_E F_v\dim_E Q_v$ matrix entries, even when a
map mixes the embeddings above a single place.
\end{proposition}

Both alternatives persist under passage to a free quotient and
absorption of a fixed finite character. The first is automatic over
$\Qp$ by local class field theory. In the second, often called the
Panchishkin condition, either piece may be zero. At a place with
trivial local quotient the assertion makes sense without any
growth of the local conductor. Indeed by the weight calculation
of \cite[Proposition 2.1]{XIII}, the eigenvalues on the monodromy
kernel have weights $-1-l$ for $l\ge0$, also after finite twisting.
Thus $H^0(K_v,B_e\otimes W_i)=0$, and the finite classes are
exponential by \cite[Corollary 3.8.4]{BK}. The same holds for the
Tate duals.

\subsection{Evaluation and differentiation along a sequence}

Let $\Lambda=\cO_E[[\Gamma]]$, $Z_j=[b_j]-1$, and let $\mu(P)$
be the least valuation of the coefficients of a nonzero element
of $\Lambda[1/p]$, with $\mu(0)=+\infty$. Write $\varpi$ for a
uniformizer of $E$. Use the derivation
\[
             \nabla=\sum_j\ell(b_j)(1+Z_j)\frac{\partial}{\partial Z_j}.
\]
For a finite list $D_a=\zeta_a[h_a]-1$ with $0\ne h_a\in\Gamma$
and $\zeta_a$ a fixed root of unity of $p$-power order in $E$,
consider the series
\begin{equation}\label{mvli:series}
 \sum_{\nu\in\mathbf N^l}\frac{P_\nu}{\prod_a D_a^{\nu_a}},
 \qquad P_\nu\in\Lambda[1/p],\qquad
 \mu(P_\nu)\ge c|\nu|-C,\quad c>0,\qquad |\nu|=\sum_a\nu_a .
\end{equation}
Each $D_a$ is nonzero modulo $\varpi$. Indeed, writing $h_a$ as
$p^u$ times a primitive vector and completing the latter to a basis
gives a $p^u$th power of a variable modulo $\varpi$. Thus the series
converges in the fraction field of the $\varpi$-adic completion of
$\Lambda_{(\varpi)}$. Let $\cL$ be the subfield generated by such
series, allowing any fixed finite lists.

\begin{lemma}\label{mvli:evaluation}
The field $\cL$ is closed under $\nabla$. Any fixed finite list of
expressions in $\cL$ and identities among them can be evaluated at
$\theta_n$ for all large $n$. Nonzero elements then have nonzero
values, and evaluation at $\theta_{n,s}$ sends $f$ to
$f(\theta_n)+s(\nabla f)(\theta_n)$.
\end{lemma}

\begin{proof}
For a nonzero $P\in\Lambda[1/p]$ take among its terms of lowest
coefficient valuation the multi-index $\alpha$ least in lexicographic
order read from the last coordinate to the first. Put
$t_j=\vp(\theta_n(b_j)-1)=1/\varphi(p^{m_{n,j}})$ for $n$ large.
Then $t_r\to0$ and $t_j/t_{j+1}\to0$.
A competing term of the same coefficient valuation with last
differing index $j$ increases the valuation by at least
$t_j-\sum_{k<j}\alpha_k t_k>0$. All higher coefficient valuations
have a gap of at least $\vp(\varpi)$. It follows that
\[
       \vp(P(\theta_n))=\mu(P)+\sum_j\alpha_j t_j
                         \longrightarrow\mu(P).
\]

In \eqref{mvli:series} set $D=\prod_a D_a$ and write the truncation
to $\nu_a\le N$ for all $a$ as $R_N/D^N$. In the completed field
the omitted terms have valuation at least $c(N+1)-C$. At
$\theta_n$ they have valuation at least
\[
      (N+1)\bigl(c-\max_a\vp(D_a(\theta_n))\bigr)-C
\]
once the expression in parentheses is positive. If the formal value
is nonzero, choose $N$ so its valuation equals $\mu(R_N)$ and is
strictly below $c(N+1)-C$. Since $\vp(D_a(\theta_n))\to0$, the
truncation dominates its tail for all large $n$. If the formal
value is zero, $\mu(R_N)\ge c(N+1)-C$ for every $N$.
At each sufficiently high point $\vp(D(\theta_n))<c$ and letting
$N\to\infty$ gives value zero there. Finite sums and products are
again of the indicated form, using combined lists and a smaller
common $c$ if necessary. Clearing denominators proves the assertions
for the field and its identities.

Some $p^u\nabla$ preserves $\Lambda_{(\varpi)}$ and is continuous
for its valuation, since $p^u\ell(\Gamma)\subset\Zp$ for large $u$.
Differentiating a denominator raises its exponent by at most one,
so the differentiated series obeys the same kind of bound.
The tail estimate also applies to its first order terms. Substitution
into the ordinary power series and the quotient rule now give the
claimed formula.
\end{proof}

\subsection{Lifting the incidences}

We use the following form of Price's argument \cite[Lemma 2.1]{Price}.
It is essential that the coefficients of a global class receive the
same correction at all places, while the lifts of the subspaces may
be chosen separately at different places.

\begin{lemma}\label{mvli:incidence}
Fix finitely many matrices $X_{vi}\in\operatorname{Mat}_{l_v\times b_i}(\cL)$.
For all sufficiently large $n$, suppose vectors $t_i$ and subspaces
$C_v$ over a finite coefficient extension satisfy
$X_{vi}(\theta_n)t_i\in C_v$ for all $v,i$.
There exist lifts $t_{i,s}$ and free direct summands $C_{v,s}$ over
the dual numbers, reducing to $t_i,C_v$, with
\begin{equation}\label{mvli:inc}
     \bigl(X_{vi}(\theta_n)+s(\nabla X_{vi})(\theta_n)\bigr)t_{i,s}
                 \in C_{v,s}\qquad\text{for all }v,i .
\end{equation}
The threshold is independent of the subspaces, vectors and finite
scalar extensions. The lift of the zero subspace is zero.
\end{lemma}

\begin{proof}
Use a Grassmann chart at each $v$ with basis matrix $Y_v$ whose
pivot rows form an identity matrix. In these charts the incidence
equations and the equations for the corrections are
\begin{align*}
 X_{vi}t_i&=Y_v b_{vi},\\
 X_{vi}\dot t_i+(\nabla X_{vi})t_i
      &=Y_v\dot b_{vi}+\dot Y_v b_{vi},
                  \qquad (\dot Y_v)_{\rm pivot}=0.
\end{align*}
Over an algebraic closure of $\cL$ the derivation extends by
separability. Applying it to any solution of the first equations
supplies a solution of the second. Failure of solvability of
the second system is a rank inequality for a linear system in
the dotted variables. For each possible rank $u$ impose vanishing
of the $(u+1)$-minors of its coefficient matrix, nonvanishing of a
chosen $u$-minor, and nonvanishing of a chosen augmented
$(u+1)$-minor. The empty minor is $1$. Encode each nonvanishing by
adjoining a multiplicative inverse as a variable.
Together with the original incidences and pivot equations these
polynomial systems have no geometric solutions over $\cL$.
The Nullstellensatz gives identities expressing $1$ in their
ideals over $\cL$. There are only finitely many dimensions, charts
and minors. Lemma~\ref{mvli:evaluation} specializes all the identities
simultaneously for large $n$. The correction equations therefore have
solutions, which by linearity can be taken over the field of the
given data. The pivot rows ensure the required direct summands.
\end{proof}

\subsection{Cohomology over the chosen quotient}

Use a stable lattice $T_V$ and the inverse tautological action
$g(t\otimes f)=gt\otimes[-q(g)]f$ on $T_V\otimes_{\cO_E}\Lambda$.
For $G=G_{K,S}$ or a local group with the restricted action, put
\[
         M^j_G=H^j(G,T_V\otimes_{\cO_E}\Lambda).
\]
The same construction applies to any fixed local coefficient.
Each module is finitely generated over $\Lambda$. Indeed the
cohomology is the inverse limit for finite coefficient quotients
because finiteness of the preceding cohomology groups kills the
derived limit \cite[Chapters I and II]{Milne}. Modulo any one variable,
the cohomology injects into cohomology for the quotient coefficient
by the long exact sequence. Repeating the argument on the quotient
coefficients and using compact Nakayama successively reduces the
assertion to finite coefficients. This argument includes the real
places at $p=2$.

Choose $0\ne f\in\Lambda$ so that the modules in degrees
$1,\ldots,r+1$ become free after inverting $pf$. This follows by
choosing bases over the fraction field and clearing denominators.
By Lemma~\ref{mvli:evaluation} the values $f(\theta_n\delta_i)$ are
eventually nonzero. Here translation is the substitution
$[h]\mapsto\delta_i(h)[h]$ on the ordinary group algebra.

At $\eta=\theta_n\delta_i$ this gives
\begin{equation}\label{mvli:spec}
 M^1_G\otimes_{\Lambda,\eta} E'
                  \simeq H^1(G,V\otimes\eta^{-1})
\end{equation}
over any finite extension $E'$ containing the values in use.
The analogous map for $\eta_s=\theta_{n,s}\delta_i$ over
$E'[s]/(s^2)$ is also an isomorphism. To see this first extend
integral coefficients by a finite free extension and, for the
second assertion, adjoin a square-zero variable. Rescale it by a
power of $p$ so that $s\ell$ is integral. Successively impose
$Z_j-(\eta_s(b_j)-1)$, or the corresponding ordinary parameters.
At each step multiplication on the coefficient module is injective
and the quotient map admits a continuous section, by translation
of a formal variable. In the resulting long exact sequence invert
$pf$. At the first step the next degree has no parameter torsion
in degrees needed to compute $1,\ldots,r$. Thus in these degrees
cohomology is obtained by reduction of free modules and remains
free over the localized quotient ring. Repeating, with the upper
degree decreasing by one each time, reaches degree one. The image
of $f$ is a unit at the final rational specialization, also over
the dual numbers. This proves \eqref{mvli:spec} and its variant.
No assertion on the generic rank of $M^2_G$ enters this calculation.

In particular, fixed generators $z_1,\ldots,z_b$ of
$M^1_{G_{K,S}}[1/p]$ span the entire global $H^1$ at all the
indicated points for $n$ large. Their deformations at $\eta_s$
give global lifts. We shall impose the local conditions by varying
the coefficients of these lifts.

\subsection{Substitution from a local tower}

We detail one base change used to express the localizations of the
$z_j$ in fixed local coordinates. Let $P\simeq\Zp^a$ be a local
Galois quotient, $u\colon P\to\Gamma$ a nonzero homomorphism, and
$N^j$ the integral local cohomology formed with $\cO_E[[P]]$ and
a fixed lattice. The map $u$ need not be injective.
Local Tate duality at finite layers identifies $N^2$ with the
Pontryagin dual of the invariants over the local tower of the
discrete Tate dual of the lattice. In particular $N^2$ is finitely
generated over $\cO_E$,
and $N^j=0$ for $j>2$. Choose a generator $g$ of a basis of $P$
with $u(g)\ne0$. A nonzero one variable polynomial in $[g]-1$
annihilates $N^2$, by Cayley--Hamilton on its free quotient and a
power of $p$ on its finite torsion. Its image $f_u$ under $u$ is
nonzero, since $u(g)$ spans a copy of $\Zp$.

First adjoin the $r$ variables of $\Gamma$ with trivial Galois
action on these extra variables. The cohomology becomes
$N^j[[Z_1,\ldots,Z_r]]$ since continuous cochains into the product
are taken coefficient by coefficient and products are exact.
Now impose $[g']-[u(g')]$ for the successive basis elements $g'$
of $P$. These form a regular sequence on the coefficient module by
elimination of the formal variables of $P$. Inverting $p$ and the
annihilating polynomial, the vanishing in degrees at least two
persists after every reduction. Thus degree one is obtained by
taking the successive quotients. It follows that the localized
global columns are combinations of finitely many local Iwasawa
generators with coefficients in $\Lambda[1/(pf_u)]$. Indeed the
adjoined series module in degree one is generated over the enlarged
ring by generators of $N^1$, by lifting its coefficients separately.
This description is induced by the actual coefficient maps, so
specialization also agrees on the infinitesimal neighborhoods in
\eqref{mvli:spec}. For $u=0$ the local cohomology is simply the
cohomology of the fixed lattice with formal variables adjoined.

\subsection{Local conditions in common coordinates}

We construct matrices $X_{vi}$ over one field of the form $\cL$.
Their columns are the localizations of the $z_j$ at the $i$th
translate, followed by the operations specified below. For the
place $v$ there will be one subspace $C_v$ at the given $n$, independent
of $i$, containing the coordinates of each finite class. In several
cases we take a quotient as part of the coordinate map and put
$C_v=0$. We retain both the values and the terms of degree one in
$s$ in each construction.

\smallskip
\noindent\emph{Trivial or unramified local quotient.}
Write $L=K_v$. If $q|_{G_L}=0$, project the constant local
cohomology to $H^1(L,B)/\fH(L,B)$ and take $C_v=0$. Both coefficients
of a class satisfying \eqref{mvli:inc} are finite. As the deformation
is trivial here, \eqref{eq:mvderivative} gives $\partial_e=0$.

If $q|_{G_L}$ is nonzero and unramified, take $P$ to be the unramified
$\Zp$ quotient of $G_L$. Let $k_v\ne0$ be the image in $\Gamma$
of an arithmetic Frobenius. The order of its character value tends
to infinity, even after any fixed translation. Use the quotient
matrix for the unramified tower from Proposition~\ref{mvloc:comparison},
substituting $\delta_i(k_v)[k_v]-1$ for its variable and applying
the preceding change of tower to the global columns. A nonzero
one variable denominator remains nonzero under this substitution.
With $C_v=0$, \eqref{mvli:inc} puts the lift in the span of the
unramified exponential columns to first order. Hence $\partial_e=0$.

\smallskip
\noindent\emph{Nontrivial cyclotomic inertia.}
Assume the first alternative of Proposition~\ref{mvli:lift} with
nonzero inertia image. Put
\[
 P=\Gamma_*(\Qp)\times U(\Qp),\qquad
 P_L=\im(G_L\longrightarrow P),
\]
where the factors are the torsion free cyclotomic quotient and
the unramified $\Zp$ quotient of $G_{\Qp}$. The image $P_L$ is open.
The map $q|_{G_L}$ factors through $P_L$. On inertia a homomorphism
to the torsion free group $\Gamma$ kills the finite cyclotomic
torsion. On the unramified quotient the map to $U(\Qp)$ is
multiplication by the residue degree on the $\Zp$ component.
The kernel of $G_L\to P_L$ modulo its intersection with inertia
therefore embeds in $\prod_{l\ne p}\Z_l$. Its image under $q$ is
trivial.

Extend $P_L\to\Gamma$ uniquely to $P\to\Gamma\otimes_{\Zp}\Qp$.
Choose a single $d\ge0$ such that all these extended maps have
image in $\Gamma'=p^{-d}\Gamma$. The group algebra of $\Gamma'$ is
finite free over $\Lambda$ by the coset decomposition, and the
global action still factors through $\Gamma$. Extend each $\theta_n$
and each $\delta_i$ to $\Gamma'$, keeping the translates trivial on
$p^{-d}b_j$ for $j>1$. In the basis $p^{-d}b_j$ all the exponents
$m_{n,j}$ increase by $d$ for large $n$. Hence the evaluation lemma
applies on the enlarged lattice. Extend $\ell$ by linearity.
We use this same lattice at every place, writing $\cL$ for the field
formed there. Evaluation of an original global column and its
first variation depends only on the restriction to $\Gamma$.

Write $\Lambda'=\cO_E[[\Gamma']]$. For the lattice $T_B$ in $B$,
Shapiro's lemma and the projection formula give
\begin{equation}\label{mvli:induce}
 H^1(L,T_B\otimes\Lambda'^\iota)
 \simeq H^1\bigl(\Qp,(\Ind_{G_L}^{G_{\Qp}}T_B)\otimes\Lambda'^\iota\bigr),
\end{equation}
where on the right the action on the group algebra uses the extended
map from $P$. The same identities hold after specialization, including
over the dual numbers, and after tensoring with $B_e$, $B_{\rm cris}$,
$B_{\dR}$ or $B_{\dR}^+$. In particular they respect the finite
condition, the logarithm and $\partial_e$. For the latter assertion
one can evaluate the induced cocycle and primitive at the identity
coset before subtracting $d_su$ and dividing by $s$. The generator
$\log_p\chi$ used to read the de Rham class restricts to the same
generator over $L$.

Use the local tower $P$ with the fixed induced coefficient on the
right of \eqref{mvli:induce}. This uses the trivial branch for
the finite cyclotomic torsion in Proposition~\ref{mvloc:comparison}.
One may use the full cyclotomic tower there and take the torsion
invariants after inverting $p$, by restriction and corestriction at
each finite layer. Let $h_v,k_v\in\Gamma'$ be the images
of generators of its two factors. Then $h_v\ne0$, so the local
cyclotomic conductors tend to infinity. In the bounded coordinates
of Proposition~\ref{mvloc:comparison}, substitute for the two variables
\[
             \delta_i(h_v)[h_v]-1,\qquad
             \delta_i(k_v)[k_v]-1 .
\]
Transport the cyclotomic coordinate back by the finite character
operator for the restriction of $\delta_i$ to the first factor.
The unramified coordinate uses the common trivialization of that
proposition. This gives $X_{vi}$. The bounded series in the two
variables have negative powers only of the first variable, with
a linear lower bound on the valuations of their coefficients in
the second variable. Hence the substitution gives expressions
\eqref{mvli:series}, including when $h_v$ and $k_v$ are dependent
or $k_v=0$. The additional coefficients from the change of local
tower are allowed fractions. The matrix of transport is of the
same bounded form, evaluated at the common cyclotomic parameter.
All the operations also apply to first order, giving exactly the
matrix in \eqref{mvli:inc}. The finite classes have their coordinates
in the common subspace $C_v$ of Proposition~\ref{mvloc:comparison}.
When \eqref{mvli:inc} holds, that proposition gives
\eqref{mvli:common}, even if the chosen direction $\ell$ vanishes
on this inertia image.

\smallskip
\noindent\emph{The Panchishkin alternative.}
Suppose the inertia image is nonzero and use the second alternative.
For $\eta=(\theta_n\delta_i)\circ q|_{G_L}$ write $B_\eta=B\eta^{-1}$
and likewise for the subspace and quotient. Choose an inertia element with nonzero image under $q$.
The order of its value under $\eta$ tends to infinity.
It follows that the finite Weil inertia of each of $B,B^+,B^-$
and their Tate duals cannot cancel this character at large $n$.
Indeed a fixed positive power of the chosen inertia element lies
in the kernels of all these finite actions. Thus the twisted
coefficients and their duals have no $B_e$-invariants, and their
local $H^0$ and $H^2$ vanish. The label conditions, the local Euler
formula and Bloch--Kato dimensions give
\[
 \fH(L,B^+_\eta)=H^1(L,B^+_\eta),\quad
 \fH(L,B^-_\eta)=0,\quad
 \fH(L,B_\eta)=
  \ker\bigl(H^1(L,B_\eta)\to H^1(L,B^-_\eta)\bigr).
\]
For the last equality the image from $B^+_\eta$ is finite by
functoriality, and every finite class maps to zero in the quotient.

Take the local cohomology of $B^-$ over the global parameter ring,
with the restricted Galois action. After one localization it is
free in degree one and specializes as in \eqref{mvli:spec}, also
to first order. Write the projected global columns in that basis
and translate by $\delta_i$ to obtain $X_{vi}$. For $C_v=0$ the
lift provided by \eqref{mvli:inc} therefore comes from the deformed
$B^+_\eta$ by the cohomology exact sequence. Formula
\eqref{eq:mvderivative} is functorial for this inclusion by
uniqueness of the primitive. Since the positive piece has zero
$\Fil^0$, \eqref{eq:mvmod} determines the entire derivative there.
Writing $a_v\in L$ for the local de Rham coordinate of $\ell\circ q$,
we may take
\[
 A_v=\pr_{F_v}\circ (a_v\,\iota_v^+),\qquad
 \iota_v^+\colon Q_v\xrightarrow{\ \sim\ }D_{\dR,L}(B^+)
                             \hookrightarrow D_v .
\]
The first arrow in $\iota_v^+$ inverts the filtered quotient map
from the positive piece, an isomorphism because the negative or
zero labels of $B^-$ give zero filtration quotient. This $A_v$ is
$L\otimes_{\Qp}E$-linear.

\subsection{Completion of the lifting argument}

\begin{proof}[Proof of Proposition~\ref{mvli:lift}]
For each $x_i$ choose a column $t_i$ expressing it in the specializations
of the global generators. This is possible by \eqref{mvli:spec},
since finite classes are unramified outside $S$. The local
constructions give $X_{vi}(\theta_n)t_i\in C_v$ at every $v\mid p$.
Apply Lemma~\ref{mvli:incidence} to the full list of matrices.
Use the coefficients $t_{i,s}$ on the same global generators at
$\theta_{n,s}\delta_i$ to obtain $z_{i,s}$. All the local equations
\eqref{mvli:inc} now hold at once. The three local constructions
give \eqref{mvli:common}, with $A_v=0$ at trivial and unramified
places of the quotient.

We explain the coordinate assertion when the de Rham bases and
complements are chosen in an algebraic realization of $V$.
Keep one such realization and the same identification with $V$
for every twist. In \eqref{mvli:induce} the local twist line
comes from $\Qp$. A change of its basis multiplies both sides
of \eqref{mvli:common} by one common scalar on all embeddings at $v$.
Thus the local period basis can first be replaced by an algebraic
basis of this finite character line. Such a basis is obtained by
applying the character projector to an algebraic element in the
splitting field. Indeed one can take a number field whose completion
contains the local splitting field, by Krasner's lemma, and then its
normal closure. Density and the nonzero character projector give
a nonzero projected element. For the global Artin line the same
construction uses a finite \'etale algebra. Under evaluation at
the identity coset the bases at individual embeddings consequently
differ by algebraic factors, with roots of unity from the coset
representatives. Thus in global algebraic coordinates each map is
obtained from one $A_v$ by algebraic changes on its two sides.
The Panchishkin map already commutes with a line change over
$L\otimes_{\Qp}E$. In every case only the entries of one matrix
of size $\dim_E F_v$ by $\dim_E Q_v$ need be counted at $v$.
\end{proof}

One can choose lifts linear in the finite class for each $i$.
Indeed repeat each matrix $b$ times, where $b$ is the fixed number
of global generators, and use basis vectors for the finite classes,
padding with zeros. The same argument gives one map at each place
for all these columns. Extend by linearity. For several additive
directions one may also perform this construction for a basis of
$\Hom_{\rm cts}(\Gamma,\Qp)$ with the same constant columns and take
linear combinations of the first order corrections. The derivative
and the maps in \eqref{mvli:common} then depend linearly on the
direction.

\section{Commutators and independence of central coordinates}
\label{sec:mvperiods}

Two translations of extension classes have a commutator that fixes every
extension between pure objects. On an object of length three it can
change the map from the top grade to the bottom grade. We compute this
change after induction to $\Q$, retaining one bottom coordinate for
each embedding of $K$. This will distinguish symmetric from alternating
Tate pairings.

\subsection{The period field and the lower bound}
Use the algebraic systems, de Rham fibre $D$, local Weil fibre $\Omega$
and $k_0=\Qb\hookrightarrow\Qpb$ of \S\ref{sec:inputs}. Write
$\iota_p$ for this embedding. Fix one comparison $P:\Omega\to D$
over $\Qpb$ made generic on its geometric component by the torus
and monodromy adjustments of \cite[Proposition 50.3]{XXIX}.
These choices are simultaneous on finite tensor stages, which we
may enlarge to contain the Kummer object $K(p)$ of that proposition.
Let $\mathcal P$ be the field generated over $k_0$ by the entries of
$P$ in algebraic bases on all pure objects and all extensions of
pure objects by pure objects over $\Q$. We take these objects in the
category with coefficients extended to $k_0$. We will need the actual
values of certain invariant periods. Both adjustments fix Weil
invariants killed by monodromy and preserve the comparison of
Weil--Deligne morphisms.

Let $V$ be semisimple and pure of weight $-1$ over $K$. Fix a
continuous surjection $q:G_{K,S}\to\Gamma\simeq\Zp^r$, $r>0$, and
a sequence of finite characters $\theta_n$ of $\Gamma$ such that
\begin{equation}\label{mvper:escape}
       \ord\bigl(\theta_n(b)\bigr)\longrightarrow\infty
                  \qquad(0\ne b\in\Gamma).
\end{equation}
Here $\ord$ of a root of unity denotes its multiplicative order.
Inflate $q$ to $G_K$. Choose a nonzero continuous homomorphism
$\ell:\Gamma\to\Qp$, and use $\ell\circ q$ in \S\ref{sec:mvobs}.
For $\Sigma=\Hom(K,k_0)$ write $\sigma_p:K_v\to\Qpb$ for the
extension of $\iota_p\sigma$ at the corresponding $v\mid p$.
Set $a_\sigma=\sigma_p(a_v)$ and fix
$\alpha=a_{\sigma_0}\ne0$. We normalize only the resulting scalar
identities, so $\ell$ can remain $\Qp$-valued.

\begin{proposition}[Independent central coordinates]\label{mvper:lower}
Fix $m$ finite characters $\delta_i$ of $\Gamma$ of pairwise distinct
orders, with each nontrivial order sufficiently large in terms of
$K,V,q$. For all sufficiently large $n$, put
\[
 W_i=V\bigl((\theta_n\delta_i)\circ q\bigr)^{-1},
 \qquad I_i=\Ind_{G_K}^{G_\Q} W_i .
\]
Suppose that for each $i$ there is an absolute simple constituent
$J_i$ of $I_i$ satisfying one of the following conditions.
\begin{enumerate}
\item $J_i\not\simeq J_i^!$ and $\fH(\Q,J_i)\ne0$.
\item $J_i\simeq J_i^!$ and $\dim\fH(\Q,J_i)\ge2$.
\item $J_i$ has a nondegenerate symmetric Tate pairing and
      $\fH(\Q,J_i)\ne0$.
\end{enumerate}
There are classes $x_i\in\fH(K,W_i)$, $y_i\in\fH(K,W_i^!)$ and
finite lifts $r_i\in\fH(K,D_{y_i})$ of $x_i$ as in
\eqref{mvobs:three} with the following properties. In algebraic
de Rham coordinates, using fixed algebraic complements for $V$ tensored with
the twist lines, the entries of $\log_{\BK} x_{i,v}$ and
$\beta_{y_i,v}$ belong to $\mathcal P$ at every embedding. For the
central coordinates of \eqref{mvobs:centre} put
\begin{equation}\label{mvper:H}
 H_i=\alpha^{-1}\sum_{v\mid p}\operatorname{Tr}_{K_v/\Qp}
                            (a_v c_{i,v}).
\end{equation}
Then
\begin{equation}\label{mvper:bound}
 \operatorname{trdeg}_{\mathcal P}\mathcal P(H_1,\ldots,H_m)
                  \ \ge\ m-[K:\Q]+1 .
\end{equation}
\end{proposition}

We prove the proposition in several steps. All cohomology spaces
may be extended to $\Qpb$. Each finite collection of classes under
consideration is defined over a finite extension of $\Qp$.

\subsection{Separating the conjugate restrictions}
Let $F$ be the normal closure of $K$ and choose lifts
$\widetilde\sigma\in G_\Q$ of the embeddings $\sigma\in\Sigma$.
The maps
\[
 q_\sigma(g)=q(\widetilde\sigma^{-1}g\widetilde\sigma)
                     \qquad(g\in G_F)
\]
are independent of the lifts since $\Gamma$ is abelian.
Write $\mathcal Q=\{q_\sigma:\sigma\in\Sigma\}$, retaining each
distinct map once. Their common image $q(G_F)$ is open in $\Gamma$.
On restriction to $G_F$ the summand indexed by $\sigma$ of $I_i$ is
\[
 W_{i,\sigma}=V^\sigma|_{G_F}\otimes
                       ((\theta_n\delta_i)\circ q_\sigma)^{-1}.
\]
We claim that, for large $n$,
\begin{align}
 \Hom_{G_F}(W_{i,\sigma},W_{j,\tau})\ne0
    &\ \Longrightarrow\ i=j,\quad q_\sigma=q_\tau,
       \label{mvper:cross}\\
 \Hom_{G_F}(W_{i,\sigma},W_{j,\tau}^!)\ne0
    &\ \Longrightarrow\ i=j,\quad q_\sigma=-q_\tau .
       \label{mvper:dual}
\end{align}
Indeed take the finite list of absolute simple constituents of
the restrictions $V^\sigma|_{G_F}$ and of their Tate duals.
For any two members $S_1,S_2$ only finitely many characters $\zeta$
can satisfy $S_1\otimes\zeta\simeq S_2$. Each such character occurs
in $S_1^\vee\otimes S_2$. Bound the orders of the finite characters
on this list by $p^M$ and choose $h$ with
$p^h\Gamma\subseteq q(G_F)$. It suffices to take the nontrivial
orders of the $\delta_i$ greater than $p^{M+h}$.
If $q_\sigma-q_\tau$ is nonzero, evaluate it at one element where
it is nonzero. By \eqref{mvper:escape}, the orders of the resulting
$\theta_n$-values tend to infinity even after multiplication by the
fixed character values. For the dual comparison use
$q_\sigma+q_\tau$ instead. If the relevant map is zero, the
remaining character is $(\delta_i/\delta_j)\circ q_\sigma$ or its
inverse. For $i\ne j$ its order is at least the larger of the two
orders divided by $p^h$. This proves both claims. In particular
there are no isomorphisms across distinct indices among the $J_i$
and their Tate duals.

The same groupings control the local weights. We have
\begin{equation}\label{mvper:weight}
        q_\sigma=\pm q_\tau\quad\Longrightarrow\quad
                           a_\sigma=\pm a_\tau .
\end{equation}
To see this, use the place $w$ of $F$ fixed by $\iota_p$ and restrict
$\ell\circ q_\sigma$ to $G_{F_w}$. Its coordinate under
\eqref{mvobs:dR} is the image of $a_v$ under
$K_v\xrightarrow{\sigma_p} F_w$, identifying $F_w$ with its chosen
image. This follows by conjugation and restriction of cocycles,
since the generator $\log_p\chi$ is invariant under conjugation.
The same calculation for $\tau$ proves \eqref{mvper:weight}.
It uses all embeddings above each place, including at ramified primes.

\subsection{Algebraic choices of the extensions}
By \cite[Theorem 9.2 and the proof in \S42]{XXIX}, systems over $K$
are modules over the Artin algebra
$A=H^0(\operatorname{Spec}K)$ in the category over $\Q$. Induction
retains the underlying object, the de Rham fibre restricts scalars
from $K$, and the Betti fibre is the sum over the embeddings.
After extension to $k_0$, $D(A)=k_0^\Sigma$. We use its idempotents
$e_\sigma$. These label the de Rham factors of induced objects.
Under the comparison with the Galois realization, they label precisely
the summands used in \eqref{mvper:cross} and \eqref{mvper:dual}.
Indeed over $B_{\dR}$ the Artin comparison evaluates $x\in K$
at $\iota_p\sigma(x)$ in the $\sigma$-summand. One may check
vanishing of matrix blocks after this faithful scalar extension.
Individual $e_\sigma$ need not be global Galois endomorphisms.

As in the proof of Lemma~\ref{lem:joint}, choose a representative
of $V$ over $k_0$ by taking primitive idempotents on pure grades.
Use this one representative tensored with the respective Artin
lines for all $W_i$. Choose splittings over $k_0$
\[
        J_i\xrightarrow{j_i} I_i\xrightarrow{\pi_i} J_i,\qquad
                         \pi_i j_i=1 .
\]
The one-dimensional space of pairings in a self-dual case also
descends to $k_0$, with the same symmetry. Denote a chosen isomorphism
by $B_i:J_i\to J_i^!$. For an object $M$ write $E_f(M)$ for its
space of everywhere finite unit extensions over $k_0$.
This space realizes the entire finite Selmer space after extension
to $\Qpb$ by \cite[Theorems 9.2 and 42.3]{XXIX}. For an object with
algebraic coefficients one can first descend the finite diagram
to a number field, restrict coefficients to $\Q$, then extend
to $k_0$ and take the required summand. The local conditions commute
with these projectors.

Choose $X_i\in E_f(J_i)$ and $Y_i\in E_f(J_i^!)$ as follows.
In case (1) take any nonzero class in each space. Their dimensions
are equal by \cite[Proposition 2.4 and proof of Lemma 6.3]{XIII},
since the tangent and plus dimensions of $J_i$ both equal
$\dim J_i/2$ and there are no invariants. In case (2) take two
independent classes $X_i,Z_i\in E_f(J_i)$ and set
$Y_i=(B_i)_*Z_i$. In case (3) take $X_i\ne0$ and set
$Y_i=(B_i)_*X_i$. Under Shapiro, $(j_i)_*X_i$ and
$(\pi_i^!)_*Y_i$ give the desired classes $x_i,y_i$ over $K$.
These identifications of finite classes also hold over $k_0$.
Indeed inducing an extension over $K$ and pulling back its quotient
$A$ along $\one\to A$ realizes inverse Shapiro, and the finite
local tests agree by the orbit decomposition in
\cite[proof of Theorem 9.2, \S42]{XXIX}.

By \cite[Theorem 5.1]{XIII}, the map
$E_f(D_{y_i})\to E_f(W_i)$ is onto after realization. Surjectivity
descends by faithful scalar extension. Choose any algebraic lift
$r_i$ and its middle term $N_i$ in \eqref{mvobs:three}.
Choose algebraic complements of $\Fil^0$ for the embedding factors
of $V$. They define the complements for every twist by tensoring.

\subsection{Central coordinates as functions of the comparison}
Fix $i$ temporarily and suppress it. Induce $N$ to $\Q$ and pull
the quotient $A$ back along the unit $\one\to A$. Denote the result
by $\widetilde N$. From top to bottom its graded pieces are
\begin{equation}\label{mvper:graded}
                   \one,\qquad I,\qquad A(1).
\end{equation}
In $\Omega(\widetilde N)$ there is a unique lift $z$ of the unit
fixed by Weil and killed by monodromy. Existence follows by finiteness
and \cite[Corollary 4.2]{XIII}. Uniqueness follows on the two lower
grades from the weight $-1$ vanishing and the Tate twist of the
Artin algebra. These equations have an algebraic solution by
\cite[Theorem 43.1]{XXIX}. The same construction for $N_y$ gives a
lift of the diagonal unit, which by multiplication by $A$ gives a
local splitting of $\Ind N_y\to A$. Dualize using the trace on $A$
to split $\Ind D_y$ locally. These lifts give the local invariant
lifts over the various $K_v$. On each orbit of the decomposition
group, an invariant vector in an induced representation is determined
by its value at one embedding, invariant under the stabilizer.
We transport the whole lift before applying the idempotents $e_\sigma$.
This order allows several embeddings at a single place.

Choose an algebraic lift $f\in\Fil^0 D(\widetilde N)$ of the unit.
In the splitting of $D(\Ind D_y)$ transported by $P$, write
$f-Pz$ in the coordinates of \eqref{mvobs:graph}. Subtract the
unique graph vector making the $I$-component lie in the chosen
complement. Its remaining $A(1)$-component, in the Tate basis of
\cite[Lemma 50.2]{XXIX}, has coordinates
\[
              c_{i,\sigma}=(\sigma_p\otimes 1)c_{i,v}
                       \qquad(\sigma\mid v)
\]
where the tensor factors are multiplied in $\Qpb$.
In fact, if $u_0$ is a vector space lift of the unit, the pair
$(u_0-z,u_0-f)$ in the fundamental sequence has diagonal coboundary
equal to the given cocycle and difference $f-Pz$ at the actual
comparison. This identifies its class with $\log_{\BK}r_v$.
The adjusted comparison has the same value on $z$ and gives the
same splitting. The analogous construction on the two adjacent
extensions gives $\log_{\BK} x_{i,v}$ and $\beta_{y_i,v}$ in
$\mathcal P$, since those extensions have pure endpoints.
All these coordinates are algebraic functions of the comparison
on its component. In particular the graph correction uses the
inverse of the fixed isomorphism
$\Fil^0D(\Ind D_y)\to\Fil^0D(I)$ induced by projection.

We record a compatibility of bases useful when the local twist is
the restriction of a finite character of $G_{\Qp}$. A basis of its
de Rham line over $\Qp$ changes the coordinates at all embeddings
above $v$ by one common scalar. One can choose such a basis whose
comparison with the algebraic Artin bases on the separate factors
is algebraic at each embedding. Indeed take a finite Galois extension
of $\Qp$ splitting the character and project an element of it onto
the required character line by the character idempotent. The
projection is nonzero for some element algebraic over $\Q$, by
density of such elements in the finite extension (or by Krasner's
lemma and approximation). Its conjugates and the idempotent
coefficients are algebraic. The global Artin bases likewise come
from finite \'etale algebras, so comparison on each factor uses
algebraic scalars. This matters when a common linear map on the
restriction of scalars mixes embedding factors.

\subsection{The operators on a simple summand}
For $b\in k_0^{\mathcal Q}$ put
\[
    A_b=\sum_{\sigma\in\Sigma} b_{q_\sigma}e_\sigma,\qquad
    A_{b,J}=\pi A_bj .
\]
Here and below we write morphisms also for their de Rham fibres.
By \eqref{mvper:cross} every global endomorphism of $I$ commutes
with $A_b$, in particular $j\pi$. Thus
$A_bj=jA_{b,J}$ and $\pi A_b=A_{b,J}\pi$. Moreover
\begin{equation}\label{mvper:faithful}
                      b\longmapsto A_{b,J}\quad\text{is injective}.
\end{equation}
Indeed $e_\sigma j$ is nonzero for every $\sigma$. A vanishing block
would give a vanishing block in the Galois fibre, and transitivity on
the embeddings would then force $j=0$. Apply $e_\sigma$ to $A_bj$
to obtain \eqref{mvper:faithful}. The same proof shows $\pi e_\sigma\ne0$.

Suppose $J$ is Tate self-dual, and write $B(u,v)=(Bu)(v)$ and
$B(v,u)=\varepsilon B(u,v)$, where $\varepsilon=\pm1$ by simplicity.
The global map $R=\pi^! B\pi:I\to I^!$ has a nonzero block in every
column, since $\pi^! B$ is injective. A nonzero $(\tau,\sigma)$
block requires $q_\tau=-q_\sigma$ by \eqref{mvper:dual}.
Consequently $\mathcal Q$ is closed under negation, without fixed
points as each map has open image. For $b_{-Q}=-b_Q$ we get
$R A_b=-A_b^!R$, where the superscript on a fibre operator means
the transpose with its Tate factor. Restricting to $J$ gives
\begin{equation}\label{mvper:sign}
 B(A_{b,J}u,v)=-B(u,A_{b,J}v),\qquad
 B(v,A_{b,J}u)=-\varepsilon B(u,A_{b,J}v).
\end{equation}

\subsection{Translations on the three grades}
Take a finite tensor stage containing these objects, their morphisms
and the algebra and module structures for $A$. Write $G$ for its
de Rham tensor group and $U$ for its unipotent radical. For a unit
extension $L$ by a pure coefficient $M_L$, let $\xi_L(u)$ be the
translation of a unit lift by $u\in U$. It is independent of the
lift because $U$ fixes the pure grades. Make a list of extensions
using $X_i,Y_i$ in case (1), $X_i,Z_i$ in case (2), and just $X_i$
in case (3). Then
\begin{equation}\label{mvper:full}
             U\longrightarrow\bigoplus_L D(M_L),\qquad
                   u\longmapsto(\xi_L(u))_L
              \quad\text{is surjective}.
\end{equation}
Its image is a linear subspace stable under $G/U$ by conjugation.
If proper it is killed by a nonzero simple quotient of the target.
Push out the simultaneous extension along this quotient. The result
factors through the reductive quotient $G/U$ and splits.
By \eqref{mvper:cross}, \eqref{mvper:dual} and Schur's lemma
this gives a nontrivial dependence among the listed classes for
one simple type, contrary to their choice. The proof applies after
adjoining any finite list of further pure objects and extensions.

On the upper pair of grades in \eqref{mvper:graded} the translation
is $j\xi_X(u)$. To compute the lower one, the translation on
$\Ind N_y$ is $A$-linear from $A$ to $I^!$ because $U$ fixes $A$
and respects its action. Its value on $1$ is $\pi^!\xi_Y(u)$ by
the diagonal pullback. Under the trace pairing the duality between
$I$ and $I^!$ is the sum of the evaluations at the embeddings.
The inverse transpose action on $\Ind D_y$ therefore has lower block
\begin{equation}\label{mvper:lowerblock}
       t\longmapsto
           -\bigl((\pi^!\xi_Y(u))_\sigma(t_\sigma)\bigr)_\sigma
                       \quad\text{from }D(I)\text{ to }D(A(1)).
\end{equation}
Keeping all of $A(1)$ in \eqref{mvper:graded} retains every one of
these evaluations.

Set $C_{i,Q}=\sum_{q_\sigma=Q}c_{i,\sigma}$. For $u,v\in U$ let
$g=uvu^{-1}v^{-1}$ and replace $P$ by $gP$. On every extension
between two pure objects the action of $U$ is by additive translations,
so $g$ fixes its entire fibre. In particular it fixes the splitting
and graph correction above. In three grades the commutator has
only the block from top to bottom in addition to the identity.
Multiplying the lower triangular matrices using \eqref{mvper:lowerblock},
and taking the negative of the change of $Pz$ in $f-Pz$, gives
\begin{equation}\label{mvper:comm}
 \Delta_g\left(\sum_{Q\in\mathcal Q} b_Q C_{i,Q}\right)
   =\xi_Y(u)\bigl(A_{b,J}\xi_X(v)\bigr)
    -\xi_Y(v)\bigl(A_{b,J}\xi_X(u)\bigr).
\end{equation}
The original blocks from top to bottom cancel in this product.

In cases (1) and (2), \eqref{mvper:full} permits arbitrary
$\xi_Y(u),\xi_X(v)$ with $\xi_X(u)=\xi_Y(v)=0$. In case (2) use
the isomorphism $B$ on the independent $Z$-translation.
By \eqref{mvper:faithful}, every nonzero $b$ detects a change.
In case (3) restrict to $b_{-Q}=-b_Q$. With $t=\xi_X(u)$ and
$t'=\xi_X(v)$ the change is
\[
                    (1+\varepsilon) B(t,A_{b,J}t')
\]
by \eqref{mvper:sign}. For the symmetric pairing the factor is two,
nonzero even for $p=2$. For a single class with an alternating
pairing it would be zero. This explains the need for two independent
classes in that case.

\subsection{Independence and the parameter count}
For each $i$ in cases (1) and (2) retain every $C_{i,Q}$.
In case (3) retain $C_{i,Q}-C_{i,-Q}$ for one $Q$ in each pair.
No nonzero linear functional kills all the commutator translations,
so they span the space of retained coordinates.
By \eqref{mvper:full} we may move one index $i$ at a time.
Products of commutators add the changes, and scaling the translation
data of one argument scales the change. Thus all translations by
$k_0$-vectors occur.

These retained coordinates are jointly algebraically independent
over $\mathcal P$. Indeed a putative polynomial relation uses only
finitely many entries of the adjusted comparison on pure objects
and their first extensions. Adjoin these objects to the stage and
clear denominators, with some coefficient still nonzero at $P$.
Genericity of $P$ makes the resulting identity hold on its entire
component. Each of our commutators lies in the identity component,
so $gP$ still satisfies the relation, with unchanged coefficients.
The translates by all $k_0$-vectors are Zariski dense, a contradiction.

Finally, \eqref{mvper:weight} expresses each $H_i$ as a nonzero
linear form in its own group of retained coordinates with coefficients
among the $a_\sigma/\alpha$. In case (3) these multiply the
differences, since the opposite groups have opposite coefficients.
If $s_0$ coordinates were retained, one can recover them all from
the $H_i$, the normalized weights and $s_0-m$ other coordinates by
solving one equation in each group. Therefore
\[
 s_0\leq
 \operatorname{trdeg}_{\mathcal P}\mathcal P(H_1,\ldots,H_m)
   +([K:\Q]-1)+s_0-m ,
\]
since one normalized weight is $1$. This proves
Proposition~\ref{mvper:lower} without any algebraicity hypothesis
on the additive direction.

\section{Central orders and the cyclotomic direction}\label{sec:mvproof}

\subsection{Excluding excess Selmer classes}
Fix the tower and the pure coefficient of Theorem~\ref{thm:multi}.
We first prove, with a finite exceptional set of characters, that
\begin{equation}\label{eq:boundmv}
 h_f^1(\Q,J)\le
    \begin{cases}
     1 &\text{if $J$ admits an alternating Tate pairing},\\
     0 &\text{otherwise}.
    \end{cases}
\end{equation}
Here and below $h_f^1$ denotes the dimension of $\fH$.
Suppose instead that infinitely many characters have a constituent
violating this inequality. Use Lemma~\ref{mvli:sequence} on this set,
absorbing the fixed inverse twist into $V$ and replacing the original
quotient by $q\colon G_{K,S}\twoheadrightarrow\Gamma$ of that lemma.
The two local hypotheses are preserved. For each nonzero $b\in\Gamma$
the orders of $\theta_n(b)$ tend to infinity. Choose a nonzero
$\ell\colon\Gamma\to\Qp$, and use the resulting $a_v$ of
\S\ref{sec:mvobs}. At least one embedding weight
$\alpha=a_{\sigma_0}$ is nonzero.

With $F_v=\Fil^0 D_{\dR,K_v}(V)$ and
$Q_v=D_{\dR,K_v}(V)/F_v$, put
\[
      B=\sum_{v\mid p}(\dim_E F_v)(\dim_E Q_v),\qquad
      m=B+[K:\Q].
\]
Choose $m$ fixed characters $\delta_i$ trivial on all the basis
vectors except $b_1$ in \eqref{mvli:gaps}. Choose their orders
pairwise distinct and large enough for Proposition~\ref{mvper:lower}.
For all large $n$, each $\theta_n\delta_i$ is conjugate to $\theta_n$
over a fixed field of definition of $V$. On extending coefficients,
conjugacy preserves the finite local conditions, absolute simplicity,
and the symmetry type of any pairing. Hence each of the $m$ inductions
has a constituent as in Proposition~\ref{mvper:lower}. Indeed a
self-duality on a simple constituent is either symmetric or alternating,
by transposition and Schur's lemma. At this step we use only the
algebraic bound \eqref{eq:boundmv}, so no conjugation of complex signs
is involved.

Choose the classes and finite lifts of Proposition~\ref{mvper:lower}.
For this same list of $x_i$ apply Proposition~\ref{mvli:lift}.
Write $D^Q_{i,v},D^F_{i,v}$ for the changes from the local
coordinates of Proposition~\ref{mvli:lift} to the algebraic
coordinates of \S\ref{sec:mvperiods} on the two ends. Use the
dual bases for the dual twist lines. As shown at the end of
\S\ref{sec:mvlifting}, in case \textup{(C)} we can take a basis
of the local character line over $\Qp$ coming from algebraic
numbers. Both changes of coordinates then have algebraic entries.
A common scalar on this line cancels. In case \textup{(P)} the
map commutes with line changes and we may take both matrices to
be identities. Put
\[
      A_{i,v}'=D^F_{i,v}(\alpha^{-1} A_v)(D^Q_{i,v})^{-1}.
\]
Substituting \eqref{mvli:common} into \eqref{mvobs:sum} yields
\begin{equation}\label{eq:upperH}
 H_i=-\sum_{v\mid p}\operatorname{Tr}_{K_v/\Qp}
     \big(\beta_{y_i,v}(A'_{i,v}\log_{\BK}x_{i,v})\big).
\end{equation}
The trace here is extended linearly on coefficients. In particular
$\alpha^{-1}$ is a common coefficient scalar. Even when $A_v$
mixes embeddings, all the right sides use at most $B$ numbers
over $\mathcal P$, namely the entries of the single rescaled
matrix $\alpha^{-1} A_v$ at each place. But \eqref{mvper:bound}
gives
\[
 B+1=m-[K:\Q]+1
    \le \operatorname{trdeg}_{\mathcal P}\mathcal P(H_1,\ldots,H_m)
    \le B .
\]
The contradiction proves \eqref{eq:boundmv}. The extraction began with an arbitrary infinite set of violations,
so this proves finiteness in the entire character group.

\subsection{Parity and localization}
For any simple $J$ in the induction we have
$h_f^1(\Q,J)=\ord_{s=0}L_\Q(J,s)$ by \cite[Theorem 1.1]{XII}.
For $J\simeq J^!$ the completed functional equation interchanges
$s$ and $-s$. To check conventions, insert $J^\vee$ in
\cite[Theorem 1.2]{VI}, which uses arithmetic Frobenius on the
monodromy cokernel. Its arithmetic weight is $-1$ and the reflected
coefficient is $J(-1)\simeq J^\vee$. Its gamma factors at zero are
regular and nonzero, since their arguments there are $-a$ for
integral $a<-1/2$. The parity of the order therefore gives
$(-1)^{h_f^1(\Q,J)}=\epsilon(J)$. Together with \eqref{eq:boundmv}
this proves \eqref{eq:mainmulti}. Shapiro's lemma for finite classes,
as in \eqref{eq:shapiro}, and the central order formula over $K$
give \eqref{eq:multisum}.

We need injectivity into local cohomology even for a summand of
order one. Let $J$ be simple of weight $-1$ with $h_f^1(\Q,J)=1$.
Choose a nonzero finite class over the algebraic numbers in the
simultaneous category. The filtered lift of $1$ minus the comparison
of the unique Weil--Deligne invariant lift represents its logarithm
modulo $\Fil^0$. Existence and uniqueness of the latter lift follow
from finiteness and the weights on $\ker N$, as in \S\ref{sec:mvobs}.
The unipotent radical translates the lift by all of $D(J)$:
a proper image would be zero by simplicity and would make the extension
split through the reductive quotient. The tangent quotient has
dimension $\dim J/2>0$ by the Hodge labels. Thus this logarithm is not
identically zero on the component. The invariant period assertion
of \cite[Proposition 50.3]{XXIX}, used here over $k_0$, makes its
actual value nonzero. This proves injectivity on the Selmer space.

Apply this observation to all the $J$ and their Tate duals, whose
finite dimensions agree by duality at weight $-1$. At every finite
place the local invariants of both coefficients vanish by
\cite[Proposition 2.1]{XIII}. Indeed all weights on the monodromy
kernel are $-1-l$ with $l\ge0$. Thus local $H^1$ away from $p$
vanishes. The kernel of full localization at $p$ consists of finite
classes, so it vanishes for $W_\theta$ and $W_\theta^!$. For later
use we record the general Poitou--Tate identity
\begin{equation}\label{eq:ptmv}
 h^2(G_{K,S},Y)=
 \dim\ker\loc_{S_f}(Y^!)+
          \sum_{v\in S_f}h^0(K_v,Y^!)-h^0(K,Y^!),
\end{equation}
where $S_f$ consists of the finite places of $S$ and localization
uses full local $H^1$. See \cite[Theorem I.4.10]{Milne} and
\cite[proof of Proposition 2.4]{XIII}. This proves vanishing in
degree two for $W_\theta$. The global Euler characteristic gives
\eqref{eq:multicoh}, and the kernel of the map modulo the finite
conditions has dimension $b_\theta$. This completes the proof of
Theorem~\ref{thm:multi}.

\subsection{Uniform nonvanishing under transfer}

\begin{proof}[Proof of Corollary~\ref{cor:diagonal}]
Write $\lambda=\theta\circ\rho$ and let $F$ be a normal closure of
$K/\Q$. If a central zero occurs outside the finite exceptional set,
then $\Ind_{G_K}^{G_\Q}(V\lambda^{-1})$ has a constituent isomorphic
to its Tate dual. On restriction to $G_F$ there must be embeddings
$\sigma,\tau$ of $K$ such that
\[
       \lambda^\sigma|_{G_F}\,\lambda^\tau|_{G_F}
\]
belongs to a fixed finite list of characters. In fact this product
must identify a simple constituent of a fixed conjugate of $V$ with
one of a conjugate of $V^!$, up to reversing the character. The
finitely many possibilities follow by taking character lines in the
appropriate Hom spaces.

Compose with $\operatorname{Ver}_{F/\Q}$. Its image is invariant
under conjugation by $G_\Q$, and transfer is transitive. Inclusion
after transfer from $G_K$ to $G_F$ is multiplication by $[F:K]$
on the abelianization. The displayed product therefore gives
\[
      (\lambda\circ\operatorname{Ver}_{K/\Q})^{2[F:K]} .
\]
Its order is bounded, proving the first assertion after including the
finite exceptions. This argument requires only the finite list of
twists between the fixed constituents once Theorem~\ref{thm:multi}
has been proved.

For $K$ imaginary quadratic, complex conjugation acts by inversion on
the anticyclotomic quotient and fixes every transfer from $\Q$.
Since this quotient is torsion free, the transfer to it is zero.
On the cyclotomic factor the transfer reads $\omega^2$, whose order
tends to infinity with $n$, also at $2$. Absorb the finite list of
characters of the torsion subgroup of $\Zp^\times$ into $V$,
including the sign at $2$. Apply the first assertion to the
compositum of the two towers. This proves \eqref{eq:anti}.
\end{proof}

The same proof with the cyclotomic quotient alone gives
Theorem~\ref{thm:central} over arbitrary $K$. Condition \textup{(C)}
holds at every place in this quotient and transfer gives
$\omega^{[K:\Q]}$. The determinant argument below will give an
independent proof of Selmer vanishing and also treat projections to
individual places.

\subsection{The correction away from the center}

There is an exact form of the rank calculation for all integral
twists in the same abelian tower. In this statement we include the
local invariants, which can persist at arbitrarily high orders when
one place splits completely in a tower.

\begin{proposition}\label{prop:corrected}
Let $V$ be pure geometric of weight $w_0$ and put
$Y=V(a)\otimes(\theta\circ\rho)^{-1}$, $w=w_0-2a$.
When $w_0$ is odd impose the local hypotheses of
Theorem~\ref{thm:multi} on $V((w_0+1)/2)$. When $w_0$ is even
no such hypothesis is needed. Put $b=0$ for $w\ne-1$ and
$b=b_\theta$ for the centered coefficient when $w=-1$.
Write $e_v=h^0(K_v,Y^!)$. Outside a finite set of $\theta$,
simultaneously for all $a\in\Z$, one has
\begin{align}
 h^2(G_{K,S},Y)&=\sum_{v\in S_f} e_v,\qquad
 h^1(G_{K,S},Y)=q(Y)+\sum_{v\in S_f} e_v,\label{eq:correctedh}\\
 \rank\lambda_Y&=\min\{q(Y),f(Y)\}+\sum_{v\mid p}e_v-b,\label{eq:correctedrank}\\
 h_f^1(K,Y)&=\ord_{s=0}L_K(Y^!,s)=(q(Y)-f(Y))_++b .
\end{align}
Full localization at $S_f$ is injective. Here $\lambda_Y$ still
uses only the places above $p$.
\end{proposition}

\begin{proof}
Global invariants of $Y$ or $Y^!$ require weight zero for that
coefficient. For each of these at most two values of $a$ only
finitely many characters occur in the fixed representation. Discard
them and the exceptions in weight $-1$, which is settled already.

If $w\ge0$, strict weights give $\fH(K,Y)=0$. Moreover
$H^2(G_{K,S},Y)=0$ by \cite[Proposition 50.5]{XXIX}. To apply that
proposition, induce to $\Q$ and take pure coefficient summands
as in \S\ref{sec:inputs}. A rational pure object realizing a given
absolute summand can be taken in its weight by passing to that
grade. Enlarge $S$ to the pullback of a rational set before using
Shapiro. For the original set, inflation in degree one is injective,
and the Euler formula gives the same lower bound $q(Y)$ as for the
larger set, proving degree two vanishing there as well.
The negative weight of $Y^!$ gives $e_v=0$ for all $v$.
Away from $p$, $h^1=h^0$ locally, so all local classes are finite.
Thus $\lambda_Y$ is injective. Since $q(Y)\le f(Y)$, the assertions
follow.

If $w\le-2$, the previous case applies to $Y^!$ and $Y$ has no local
invariants. Formula \eqref{eq:ptmv} gives \eqref{eq:correctedh}
and, applied to $Y^!$, injectivity of full localization at $S_f$.
By Selmer duality \cite[Proposition 2.4]{XIII}, the map to the sum
of the local quotients over $S_f$ is onto, since $\fH(K,Y^!)=0$.
Their dimensions are $e_v$ away from $p$ and $f_v(Y)+e_v$ at $p$,
by local Euler characteristic and Bloch--Kato duality. This gives
\eqref{eq:correctedrank} since $q(Y)\ge f(Y)$. Subtracting the full
sum of dimensions gives $q(Y)-f(Y)$ for the Selmer dimension. The sign
inequalities are Lemma~\ref{lem:sign} below, whose proof uses only
Hodge labels and induction. Use \eqref{eq:ATCorder} for the orders.
\end{proof}

\begin{remark}[A persistent local term]\label{rem:split}
Take $p=11$ and $K=\Q(\sqrt{-2},\sqrt{-7})$. Both radicands are
squares modulo $11$, so there are four places above $11$ of degree
one. The maximal abelian pro-$11$ quotient unramified outside $11$
has rank at least three. Indeed the local principal units have total
rank four and the closure of the global units has rank at most one.
The decomposition group at a fixed $v\mid11$ has image of rank at
most two, since $\Q_{11}^\times$ has pro-$11$ completion of rank two.
There is therefore a $\Z_{11}$ quotient killing this decomposition
group. In this tower take the trivial coefficient with $a=1$, so that
$Y=E(1)\theta^{-1}$ for a nontrivial tower character. Now $Y^!=E(\theta)$
has no global invariants but $e_v=1$. Even the classical identity
\eqref{eq:ptmv} gives $h^2\ge1$ at arbitrarily large orders. Also
$f(Y)=0$ whereas \eqref{eq:correctedrank} gives rank at least one.
For cyclotomic twists Lemma~\ref{lem:localdim} eliminates every such
term uniformly in $a$.
\end{remark}

\section{Character loci and growth in a tower}\label{sec:growth}

\subsection{The contribution of each character subgroup}

Return to Theorem~\ref{thm:multi}. Index twists by
$\lambda\in\mathcal T=\Hom_{\rm cts}(\Gamma,\mu_{p^\infty})$
without inversion and put $b(\lambda)=\dim\fH(K,V\otimes(\lambda\circ\rho))$.
For a direct summand $D\subset\Gamma$ and a finite character $\xi$
of $D$ call
\[
       P(D,\xi)=\{\lambda\in\mathcal T:\lambda|_D=\xi\}
\]
a flat of dimension $\rank_{\Zp}(\Gamma/D)$. Intersections of finitely
many flats are empty or finite disjoint unions of flats, by the
elementary divisors of the sum of the defining submodules. This is the
geometry of character sets familiar from Monsky's theorem
\cite[Theorem 2.6]{Monsky}. We obtain the relevant flats from the
constituents and their root numbers.

\begin{theorem}\label{thm:growth}
There are finitely many flats $P(D_j,\xi_j)$ and integers $c_j$
such that on the entire group $\mathcal T$
\begin{equation}\label{eq:flats}
       b=\sum_j c_j\,\mathbf 1_{P(D_j,\xi_j)} .
\end{equation}
If every place above $p$ satisfies \textup{(C)}, each set
$\{\lambda:b(\lambda)\ge h\}$ is itself a finite union of flats.
The latter conclusion also holds if the monodromy of $V$ vanishes
at all places above $p$ where \textup{(C)} fails.

Let $K_\infty/K$ be the extension defined by $\rho$ and
$K(H)=K_\infty^H$ for an open subgroup $H\subset\Gamma$. Then
\begin{equation}\label{eq:opens}
 \dim\fH(K(H),V)=\ord_{s=0}L_{K(H)}(V,s)
    =\sum_{j:\xi_j|_{D_j\cap H}=1} c_j[\Gamma:D_j+H].
\end{equation}
For $H=p^n\Gamma$ this is a polynomial $B(p^n)$ with $B\in\Z[T]$
for all sufficiently large $n$.
\end{theorem}

\begin{proof}
\emph{Descent on a flat.}
Fix a positive dimensional flat, extend its fixed character to
$\lambda_0\in\mathcal T$ and put $V_0=V\otimes(\lambda_0\circ\rho)$.
The residual characters run over the finite characters $\omega$ of
$\Lambda'=\Gamma/D$. Let $u\colon G_K\to\Lambda'$ be the resulting
quotient and let $u_0=u|_{G_F}$, where $F$ is the normal closure of
$K$. Write $G=\Gal(F/\Q)$ and $H_0=\operatorname{Stab}_G(u_0)$
for the action by conjugation on the source. Then
$L=F^{H_0}\subseteq K$. There is a unique continuous extension
\[
 u_L\colon G_L\longrightarrow\Lambda'\otimes_{\Zp}\Qp
                 \quad\text{of }u_0.
\]
Indeed use $[F:L]^{-1}\operatorname{cor}_{F/L}u_0$ and restrict back.
Uniqueness follows from torsion freeness and finite index, so its
restriction to $G_K$ is $u$. Its image is a lattice containing
$\Lambda'$ with finite index. In elementary divisor bases we can
extend $\omega$ to this lattice by extracting a $p$-power root in
each coordinate. Denote the pullback to $G_L$ by $\tau$. Decompose
$\Ind_{G_K}^{G_L} V_0=\bigoplus_i U_i^{m_i}$ into distinct absolute
simple types. Induction in stages gives
\begin{equation}\label{eq:stages}
 \Ind_{G_K}^{G_\Q}(V_0\otimes(\omega\circ u))
        =\bigoplus_i J_i(\tau)^{m_i},\qquad
 J_i(\tau)=\Ind_{G_L}^{G_\Q}(U_i\otimes\tau).
\end{equation}
Changing the extension multiplies $\tau$ by a character trivial on
$G_K$ and hence only permutes this list with multiplicities.

\emph{The simple types away from proper subflats.}
After restriction to $G_F$, blocks of $J_i(\tau)$ are indexed by
$sH_0\in G/H_0$ and twisted by $\omega\circ(su_0)$. As in
\S\ref{sec:mvperiods}, a common simple constituent of two blocks
requires $\omega\circ(su_0-tu_0)$ to belong to a fixed finite list.
For the dual comparison replace the difference by a sum. If the map
inside the parentheses is nonzero, this condition cuts out a finite
union of proper subflats. Indeed restrict $\omega$ to the closed
image and use elementary divisors. Outside these subflats any
intertwiner between the inductions preserves the coset blocks and
is determined on the identity block by a $G_L$-map. Consequently
$\Hom_{G_\Q}(J_i(\tau),J_j(\tau))\simeq\Hom_{G_L}(U_i,U_j)$
under induction. Semisimplicity shows that the $J_i(\tau)$ are
simple and distinct there.

Self-duality there is possible only if $g u_0=-u_0$ for some $g\in G$.
Such a $g$ normalizes $H_0$ and induces an involution $c$ of $L$,
since $g^2\in H_0$ and $g\notin H_0$. Uniqueness of extension yields
$u_L^c=-u_L$, so $\tau^c=\tau^{-1}$. In particular
\[
 J_i(\tau)^!\simeq
       \Ind_{G_L}^{G_\Q}\bigl((U_i^!)^c\otimes\tau\bigr).
\]
Adding $(U_i^!)^c$ to the fixed list in the preceding Hom calculation
shows that outside finitely many additional proper subflats
$J_i(\tau)$ is self-dual exactly when
\begin{equation}\label{eq:conj}
                         U_i^c\simeq U_i^!.
\end{equation}
If there is no $g$, the list of such $i$ is empty.

\emph{Root numbers.}
For each $i$ in \eqref{eq:conj}, even on the excluded subflats,
$(U_i\tau)^c\simeq(U_i\tau)^!$. The completed functional equation over
$L$ and invariance under relabelling the places give
\begin{equation}\label{eq:flatparity}
 (-1)^{h_f^1(L,U_i\tau)}=w_L(U_i\tau),
\end{equation}
where $w_L$ is the global root number. We use the same normalization
as in \S\ref{sec:mvproof}. Apply \cite[Corollary 18.3]{VIII}
to $(U_i\tau)^\vee$ to pass from the arithmetic convention to ours.
This gives the product of the local root numbers of the centered
parameter, with the standard trace additive characters. For a
parameter $R$ write $w_v(R)$ for the phase of its epsilon factor.
At finite places we use the relation
$w_v(R)w_v(R^\vee)=\det R(-1)$, with $-1$ read by local reciprocity
\cite[\S3.9(c)]{Ces}.

At a pair $v,cv$ of distinct finite places the two parameters are dual
under the field identification. Their product of root numbers is
constant since $\tau_v(-1)=1$, the map $u_L$ taking values in a
torsion free group. At a fixed finite place away from $p$ the local
map is unramified and negated by $c$. Since $c$ acts trivially on
the unramified quotient, this map is zero. At infinity it is zero
as well. At a fixed $v\mid p$, if some place above it in $K$ satisfies
(C), then locally $u_L$ is the sum of a vector times the cyclotomic
logarithm and an unramified map. Indeed extend that description from
the open subgroup by dividing the unramified coefficient by the
residue degree. Both terms are invariant under $c$ and so the map
again vanishes.

It remains to consider fixed $v\mid p$ with nonzero local $u_L$ and
only (P) above $v$. Local induction of the positive subspaces
gives the same positive and nonpositive filtration on the induced
coefficient. Such a positive subspace is unique, since any map from
an object with positive labels to one with nonpositive labels is zero.
Thus the idempotents cutting out the $U_i$ preserve it. Write the local
pieces of $U_i$ as $U_i^+,U_i^-$. Duality takes $h$ to $1-h$ on
labels, so \eqref{eq:conj} gives $(U_i^+)^c\simeq(U_i^-)^!$.
This persists after twisting. The underlying Weil representations
of the two pieces, normalized by the same centering twist as $U_i$,
are conjugate dual. Multiplicativity and the determinant relation
\cite[\S3.9(a),(c)]{Ces} show that the product of phases of
the two underlying Weil representations is constant. We treat
the monodromy determinant separately.

The monodromy contribution for a Weil--Deligne pair $(R,N)$ is the
phase of the determinant of negative geometric Frobenius on
$R^{I_v}/(\ker N)^{I_v}$ \cite[\S5]{VIII}. Here $u_L$ is nonzero
on inertia, since an unramified map negated by $c$ is zero. Take an
open inertia subgroup $I_0$ trivial on the fixed Weil representations.
Outside the proper subflats given by
$\omega|_{u_L(I_0)\cap\Lambda'}=1$, the twisted representations have
no inertia invariants. Thus the monodromy contribution is one there.
If monodromy was zero at all places of $K$ above $v$, it is zero on
the induced coefficient too, as can be checked after restriction to
a normal closure. In this case no subflats need be excluded here.

\emph{Recursion and counting.}
We have shown that on the chosen flat each sign in \eqref{eq:flatparity}
is constant outside finitely many proper subflats. Denote the constant
by $w_i$. Remove also the previous subflats and the finitely many
exceptions of Theorem~\ref{thm:multi}. The remainder is nonempty.
Indeed a flat of positive dimension $d$ has $p^{nd}$ characters
of order dividing $p^n$ for large $n$, and the removed sets contain
only $O(p^{n(d-1)})$ such characters. On the remainder we have
\[
                   b_P=\sum_{i\ \mathrm{in}\ \eqref{eq:conj}}
                              m_i(1-w_i)/2.
\]
Indeed the non-self-dual types contribute zero, and every self-dual
type has order at most one, determined by parity. Here we use Shapiro
for $J_i(\tau)$ over $L$. If the signs are constant everywhere on
the flat, \eqref{eq:flatparity} still gives $b\ge b_P$ at the
discarded characters, even when the inductions split there.

Apply the same argument to each proper subflat, using its smaller
free quotient and fixed twist. The process stops at points. Finite
unions, intersections and differences of flats therefore give a finite
partition into sets on which $b$ is constant. Inclusion and exclusion
give \eqref{eq:flats}. In the cases where the lower bound holds on
every entire flat, a set $b\ge h$ contains the whole current flat
if $b_P\ge h$, and otherwise is obtained recursively on the proper
subflats. This gives the assertion about unions.

Finally, in the character decomposition for $K(H)$ one sums $b$
over the characters trivial on $H$. The number on $P(D_j,\xi_j)$
is zero unless $\xi_j$ is trivial on $D_j\cap H$, in which case
it is $[\Gamma:D_j+H]$. This proves \eqref{eq:opens} by Shapiro
and \cite[Theorem 1.1]{XII}. For $H=p^n\Gamma$ every compatibility
condition holds eventually and the index is $p^{n\dim P(D_j,\xi_j)}$.
\end{proof}

The polynomial assertion also holds for a finitely generated
abelian pro-$p$ group with finite torsion. Split off that torsion,
absorb each of its characters into $V$ and sum the resulting
polynomials. The layers defined by $p^n$ include every torsion
character for large $n$.

\begin{corollary}[Localization in finite layers]\label{cor:layerloc}
Keep the free quotient of Theorem~\ref{thm:growth}, let
$K_n=K(p^n\Gamma)$, and write $S_n$ for the places above $S$.
Put $Q_n=[K_n:\Q]\dim V/2$. There are nonnegative integers $C,C'$
such that, for all sufficiently large $n$,
\begin{align*}
 h^2(G_{K_n,S_n},V)&=C,
 & h^1(G_{K_n,S_n},V)&=Q_n+C,\\
 \rank\locp&=Q_n+C-C',
 & \rank\lambda_V&=Q_n+C-B(p^n).
\end{align*}
Here $\locp$ and $\lambda_V$ are taken over $K_n$, with the full
local spaces and their quotients by the finite subspaces, respectively.
\end{corollary}
\begin{proof}
For $V$ and $V^!$ the contributions to degree two are supported
on finitely many characters by Theorem~\ref{thm:multi}. Shapiro
therefore gives eventual constants $C,C'$ for these dimensions.
The Euler formula gives the dimension in degree one. Local invariants
at all finite places vanish, as does local degree one away from $p$.
By \eqref{eq:ptmv} applied to $V^!$, the kernel of full localization
has dimension $C'$. The other kernel has dimension $B(p^n)$.
\end{proof}

\subsection{Growth numbers over an imaginary quadratic field}
\label{sec:mazurproof}

\begin{proof}[Proof of Corollary~\ref{cor:mazur}]
We work with one $\Zp$-extension at a time. This allows us to
treat $p=2$ without assuming that the cyclotomic and anticyclotomic
extensions are disjoint. The essential point is that each simple
factor contributing to the growth has the same sign at every
character of the anticyclotomic extension, including the trivial
character.

\smallskip
\noindent\emph{The finite layer calculation.}
For a finite extension $D/K$, the Kummer sequence gives
\[
 0\longrightarrow A(D)\otimes_\Z(\Qp/\Zp)
 \longrightarrow \Sel_{p^\infty}(A/D)
 \longrightarrow \Sha(A/D)[p^\infty]\longrightarrow0 .
\]
Here $\Sha(A/D)$ is the Tate--Shafarevich group.
The left term is divisible, so this sequence splits as a sequence
of abelian groups. The right term has finite $p$-torsion, by
finiteness of the $p$-Selmer group. Apply $T_p$ and use
\cite[Theorem 1.1 and Corollary 1.3]{XII} to obtain
\begin{equation}\label{eq:mazurBK}
 \begin{aligned}
 r_p(A/D)&=\rank A(D)+\dim_{\Qp}V_p\Sha(A/D)\\
         &=\ord_{s=1}L(A/D,s)=\dim_{\Qp}\fH(D,V_pA).
 \end{aligned}
\end{equation}
Here $V_p B=(T_p B)\otimes_{\Zp}\Qp$. This comparison holds for
every prime and does not require finiteness of $\Sha(A/D)$.

Write $V=V_p A|_{G_K}$ and let $q:G_K\twoheadrightarrow\Zp$
cut out $L/K$. For a finite character $\theta$ of $\Zp$ put
$\nu=\theta\circ q$ and $b(\theta)=h_f^1(K,V\otimes\nu)$.
As in \eqref{eq:opens}, Shapiro gives
\begin{equation}\label{eq:mazursum}
              r_p(A/L_n)=\sum_{\theta^{p^n}=1} b(\theta).
\end{equation}
The quotient $q$ is unramified away from $p$ by local class field
theory. Good ordinary reduction supplies \textup{(P)} at every
place above $p$, and good reduction gives zero monodromy there.
We can therefore use Theorem~\ref{thm:multi} and the sign
calculation of Theorem~\ref{thm:growth}.

\smallskip
\noindent\emph{The only possible direction of growth.}
Let $c$ be complex conjugation and set $q^c(g)=q(cgc^{-1})$.
The condition $q^c=-q$ singles out $K^-$. Indeed, by class field
theory the pro-$p$ completion of the product of the local unit
groups above $p$ maps with finite kernel and cokernel to the maximal
abelian pro-$p$ quotient unramified outside $p$, since the unit
group and the class group of $K$ are finite.
The local logarithms identify the resulting rational space
with $K\otimes_\Q\Qp$, whose minus space has dimension one.
Thus every nonzero additive character negated by $c$ has the
same kernel. This argument only splits the action over $\Qp$.

Suppose $L\ne K^-$. The restriction to $G_K$ of
$\Ind_{G_K}^{G_\Q}(V\otimes\nu)$ is
$(V\otimes\nu)\oplus(V\otimes\nu^c)$ because $A$ descends to
$\Q$. A Tate self-dual constituent gives a nonzero map from
this restriction to its Tate dual. Since $V\simeq V^!$ by the
Weil pairing, at least one of
\[
             \nu^2,\qquad (\nu^c)^2,\qquad \nu\nu^c
\]
must occur in $V^\vee\otimes V$. Only finitely many character
types occur there. Each of $2q,2q^c,q+q^c$ has open image in
$\Zp$, so only finitely many $\theta$ work. This includes $p=2$,
since the image of multiplication by $2$ still has finite index.
Theorem~\ref{thm:multi} now gives $b(\theta)=0$ outside a finite set.

\smallskip
\noindent\emph{The simple factors on the anticyclotomic line.}
Suppose now $L=K^-$, so $\nu^c=\nu^{-1}$. Over $\Qpb$ write
$V=\bigoplus_{i=1}^d U_i$ as follows.
In the generic case $\End_K^0(A)=\Q$. Indeed the action on
invariant differentials embeds the geometric endomorphism
algebra in $\Qb$ equivariantly, so in the CM case all
endomorphisms are defined over the CM field and only the rational
scalars are fixed over a different quadratic field. Semisimplicity
and the endomorphism theorem of Faltings \cite{Faltings} give
$d=1$ and $U_1=V$ absolutely simple. We have $U_1^c\simeq U_1^!$
by descent and the Weil pairing.

In the exceptional case $\End_K^0(A)=K$. The two primitive idempotents of
$K\otimes_\Q\Qpb$ split $V$ into distinct lines $U_1,U_2$,
by the same endomorphism theorem. Complex conjugation exchanges
them, and the alternating pairing pairs the two lines perfectly.
Thus $d=2$ and again $U_i^c\simeq U_i^!$ for each $i$. The
induction of either line is $V_pA$ over $\Q$ after scalar
extension, since the two lines are exchanged. Their finite
$L$-functions at $s$ are therefore both $L(A/\Q,s+1)$.
In particular their individual signs at the center are both
$w(\phi)$, in the notation of \S\ref{sec:mazurstatement}.
Equivalently, the equality of orders at the center and the
functional equations give this sign equality. In both cases
\[
                   w_K(U_i)=s(A,K)\qquad(1\le i\le d).
\]

For all but finitely many $\theta$ the inductions
$J_i(\nu)=\Ind_{G_K}^{G_\Q}(U_i\otimes\nu)$ are absolutely simple
and pairwise distinct. Indeed their restrictions have two blocks
$U_i\otimes\nu$ and $U_i^c\otimes\nu^{-1}$. An isomorphism from
a block of the first kind to one of the second kind would put
$\nu^2$ in the fixed list of character constituents of
$U_i^\vee\otimes U_j^c$. The blocks of the same kind are distinct
across $i$, and $c$ interchanges the two blocks for each $i$.
This argument also allows a nontrivial finite self-twist
in the generic case.

\smallskip
\noindent\emph{The sign and the error term.}
For every $\theta$, including the finitely many just excluded,
$(U_i\nu)^c\simeq(U_i\nu)^!$. We apply \eqref{eq:flatparity}
and the local calculation following it over $K$. At split places
the local signs pair up. Their product is independent of $\nu$,
since $\nu_v(-1)=1$ by torsion freeness of the quotient $\Zp$.
At fixed finite places away from $p$, the unramified map $q_v$
is both fixed and negated by $c$ and is therefore zero.
The character at infinity is trivial. At a fixed place above $p$,
the positive subspace and the nonpositive quotient have centered
Weil parameters $R$ and $(R^\vee)^c$ after twisting, by uniqueness
of the positive subspace. The trace additive character is invariant
under $c$ even in the ramified case. The product of the two phases
is $\det R(-1)$ and the twist again contributes $1$. Good reduction
makes the monodromy factor trivial. Consequently
\begin{equation}\label{eq:mazurparity}
       (-1)^{h_f^1(K,U_i\nu)}=w_K(U_i\nu)=s(A,K)
                        \qquad\text{for every }\theta.
\end{equation}
In particular $h_f^1(K,U_i\nu)\ge (1-s(A,K))/2$. When the
inductions are simple and $\theta$ is outside the exceptional
set of Theorem~\ref{thm:multi}, Shapiro and that theorem bound
each dimension by one. Parity then forces equality. Summing
over $i$ gives $a=d(1-s(A,K))/2$ on this line.

In either direction $b(\theta)-a$ is nonnegative and supported
on a finite set. Hence \eqref{eq:mazursum} gives \eqref{eq:mazurgrowth}
with
\[
                  e_n=\sum_{\theta^{p^n}=1}(b(\theta)-a).
\]
The sets in this sum increase and eventually contain the support,
as required. Equation~\eqref{eq:mazurBK} gives the assertion about
central orders. Finally \cite[Theorem 1.1]{Artin}, applied with
the trivial character over $L_n$, identifies that order with
$\rank A(L_n)$.
\end{proof}

\subsection{A degree bound from quadratic subextensions}\label{sec:mvpoints}

Write $r_2(L)$ for the number of complex places of a number field $L$.
Set
\[
 d_K=\max_{\substack{\Q\subseteq M\subset L\subseteq K\\{}[L:M]=2}}
                          \bigl(r_2(L)-r_2(M)\bigr),
\]
with empty maximum zero. In particular $d_K=0$ for a field of odd
degree and for any totally real field.

\begin{corollary}\label{cor:quad}
In Theorem~\ref{thm:growth} the support of $b$ lies in a finite union
of flats of dimension at most $d_K$, and $\deg B\le d_K$ if $B\ne0$.
If $d_K=0$, all but finitely many twists have nonzero central value.
\end{corollary}
\begin{proof}
On a positive dimensional flat with $b_P>0$ the descent gives
a field $L\subseteq K$ with an involution $c\ne1$ and a map $u_L$
of full rank negated by $c$. Put $M=L^{\langle c\rangle}$.
The coordinate homomorphisms of $u_L$ are independent in
$\Hom_{\rm cts}(G_L,\Qp)^{c=-1}$. For any number field $D$,
\[
                 \dim_{\Qp}\Hom_{\rm cts}(G_D,\Qp)=1+r_2(D).
\]
Indeed these characters are unramified away from $p$. Apply
\cite[Proposition 50.5]{XXIX} to $\Ind_{G_D}^{G_\Q}\Qp$ and use
Shapiro with a rational set containing all ramified primes. Its
minus dimension is $r_2(D)$ and its invariant dimension is one.
Restriction identifies the plus space for $L/M$ with the characters
over $M$, by averaging. The minus space therefore has dimension
$r_2(L)-r_2(M)$. This bounds the dimension of the given flat.
Recursing on the exceptional subflats gives the support bound.
Counting characters of order dividing $p^n$ on this finite union
gives $O(p^{nd_K})$ for the sum, since the function takes only
finitely many values. This bounds the degree.
\end{proof}

\subsection{Point groups over abelian towers}

\begin{lemma}\label{lem:mvtor}
Let $\mathcal K/K$ be an abelian pro-$p$ extension unramified
outside finitely many places, and let $A/K$ be an abelian variety.
The torsion in $A(\mathcal K)$ is finite if $V_pA$ has no
one dimensional subrepresentation over $\Qpb$. This holds, in
particular, if $K$ has no CM subfield.
\end{lemma}
\begin{proof}
We adapt the inertia argument of \cite[Lemma 1.3]{Price}. Choose
a finite extension $K'/K$ over which $A$ has semistable reduction
at every place above $p$. The compositum $K'\mathcal K$ is still
abelian and pro-$p$ over $K'$. At a place above $p$, inertia acts
unipotently on every $T_l A$ with $l\ne p$. Its elements therefore
act with $l$-power order on $A[l^j]$. On the points defined over
$K'\mathcal K$ the order is also a power of $p$, so the action
is trivial. The subgroup generated topologically by these inertia
groups is open. Indeed the other allowed inertia groups have finite
abelian pro-$p$ images by local class field theory, and the everywhere
unramified abelian quotient is finite. All torsion of order prime
to $p$ is thus defined over a single number field and is finite.

Infinite $p$-primary torsion would supply a compatible sequence of
points of exact orders $p^j$ by finite branching. Then
$(V_pA)^{G_{\mathcal K}}\ne0$. The commuting action of
$\Gal(\mathcal K/K)$ on this space has an eigenline over $\Qpb$,
contrary to the hypothesis. Finally a geometric line of weight $-1$
has integral Hodge--Tate labels at a pair of conjugate embeddings
summing to $1$. By \cite[Theorem 112.1]{VI} the labels depend only
on restriction to the largest totally real or CM subfield. In the
absence of a CM subfield the two labels would be equal.
\end{proof}

We shall use a simple integral observation. If a closed subgroup
$D$ of $\Gal(\mathcal K/K)$ fixes $A(\mathcal K)\otimes_\Z\Q$
and the torsion is finite, an open subgroup of $D$ fixes
$A(\mathcal K)$. Indeed first pass to an open subgroup $D_0$
fixing the torsion. For each point $P$, the map
$\sigma\mapsto\sigma P-P$ is then a homomorphism of $D_0$ to the
torsion subgroup. Multiplication by its exponent kills all these
homomorphisms at once. The resulting subgroup is open in $D$ since
$\Gal(\mathcal K/K)$ is finitely generated over $\Zp$.

\begin{corollary}\label{cor:noquad}
Suppose $d_K=0$. Under Theorem~\ref{thm:multi} with $V=V_pA$,
one has $A(K_\infty)=A(K_0)$ for some finite subextension $K_0/K$.
For the maximal abelian pro-$p$ extension unramified outside $S$
this point stabilization holds if $p$ splits completely in $K$,
or if $A$ has good ordinary reduction at every place above $p$.
\end{corollary}
\begin{proof}
Corollary~\ref{cor:quad} applies on each of the finitely many
torsion branches. By Shapiro and Kummer, an open subgroup killing
the finitely many characters with nonzero Selmer space fixes
$A(K_\infty)\otimes_\Z\Q$. There is no CM subfield, as any such
field is quadratic over its maximal real subfield and contributes
positively to $d_K$. Lemma~\ref{lem:mvtor} and the integral
observation finish the proof.
\end{proof}

\subsection{The anticyclotomic line}\label{sec:acline}

Let $K$ be imaginary quadratic, $p$ odd, and let $\mathcal K$ be
the compositum of its cyclotomic and anticyclotomic $\Zp$-extensions
$K^+$ and $K^-$. The two extensions are disjoint over $K$ since
complex conjugation $c$ acts on their Galois groups by $+1$ and
$-1$, respectively. Write a finite character of $\Gal(\mathcal K/K)$
as $\lambda=\omega\nu$, with factors in that order.

\begin{corollary}\label{cor:acline}
Let $A/\Q$ be an abelian variety with $\End^0_{\Qb}(A)=\Q$.
Suppose that $p$ splits in $K$ or that $A$ has good ordinary
reduction at $p$. Write $w(A/K)$ for the root number and put
$\delta=(1-w(A/K))/2$. Outside a finite set of pairs $(\omega,\nu)$,
\begin{equation}\label{eq:acline}
 \ord_{s=1}L(A/K,\omega\nu,s)
       =h_f^1(K,V_pA\otimes\omega\nu)
       =\delta\,\mathbf 1_{\{\omega=1\}} .
\end{equation}
There is a finite subextension $M/K$ of $\mathcal K/K$ and a
nondecreasing function $e$ on the intermediate fields of $M/K$,
with values in the nonnegative integers, such that for \emph{every}
finite $T/K$ in $\mathcal K$,
\begin{align}
 \rank A(T)&=\delta[T\cap K^-:K]+e(T\cap M), \label{eq:acrank}\\
 A(T)&=A\bigl(T\cap(MK^-)\bigr). \label{eq:acpoints}
\end{align}
If $\delta=0$, one has $A(T)=A(T\cap M)$.
\end{corollary}
\begin{proof}
Put $V=V_pA$. A polarization gives $V\simeq V^!$. Faltings'
theorems \cite{Faltings} show that $V$ remains absolutely irreducible
over every number field. In particular its restriction to $G_K$
has no nontrivial finite self-twist. Indeed an intertwiner must
be scalar upon restriction to the kernel of the twisting character.

The restriction to $G_K$ of the induction of $V\lambda$ is
$V\lambda\oplus V\lambda^c$. A Tate self-dual constituent thus
requires $\lambda^2=1$ or $\lambda\lambda^c=1$. Either implies
$\omega=1$, since $p$ is odd. When $\omega=1$ and $\nu\ne1$,
the two summands are distinct and exchanged by $c$, so the
induction is simple. It has an alternating Tate pairing, the
tensor product of the polarization with the symmetric pairing
between the two opposite character lines of $\Ind_{G_K}^{G_\Q}\nu$.

The sign over $K$ is $w(A/K)$ on the entire anticyclotomic line.
Indeed the calculation in Theorem~\ref{thm:growth} applies with
$L=K$ and $U=V|_{G_K}$. At a pair of split places the local duality
formula gives a product independent of the twist. At a fixed place
away from $p$ the varying character is trivial. At a fixed place
above $p$ in the ordinary case we have the positive subspace and
zero monodromy, so no character is excluded in the sign calculation.
Thus the order on the line is at least $\delta$, including at the
trivial character. Theorem~\ref{thm:multi} and parity give
\eqref{eq:acline}.

Subtract the right side of \eqref{eq:acline} from the actual order
at every character. The differences are nonnegative with finite
support. Choose $M$ containing the fields cut out by this support.
Summing the differences over characters through a subextension of
$M$ defines $e$ there. Of the characters through $T$, exactly
$[T\cap K^-:K]$ are anticyclotomic. This proves \eqref{eq:acrank}
for the Selmer dimension and central order by Shapiro. For the
equality with the rank use \cite[Theorem 1.1]{Artin} with the
trivial twist over $T$.

Finally the character description and Kummer imply that
$\Gal(\mathcal K/MK^-)$ fixes the rational point space. For
$\delta=0$ use $\Gal(\mathcal K/M)$ instead. Lemma~\ref{lem:mvtor}
applies by absolute irreducibility. Enlarge $M$ by a finite
subextension so that the new subgroup lies in the open subgroup
given by the integral observation. This is possible by the subspace
topology. Pull back $e$ by intersection with the original $M$.
Taking invariants for $\Gal(\mathcal K/T)$ gives \eqref{eq:acpoints}
and the last assertion.
\end{proof}

In particular a non-CM elliptic curve over $\Q$ satisfies the
endomorphism hypothesis. When $p$ splits, its reduction at $p$
can be arbitrary. Formula \eqref{eq:acline} describes all but
finitely many characters of the two variable tower, even on a
line with a fixed nontrivial cyclotomic character. In particular the
same field $M$ in \eqref{eq:acrank} controls the error for all
finite intermediate fields simultaneously.

\section{A finite test for all large conductors}\label{sec:det}

Fix a branch and a geometric $X/\Q$ of dimension $d$.
Set $q=q(X_\eta)$ and
\[
 L_X(\eta)=\locp H^1(G_{\Q,S},X_\eta)\subset\cH_\eta(X),\qquad
 L_{X,\delta}(\eta)=J_{\delta,X}(\eta)L_X(\eta\delta).
\]
All these transported spaces lie in the same vector space at $\eta$.
We begin with a criterion involving $\binom dq$ groups of classes.

\begin{theorem}[Exterior product criterion]\label{thm:criterion}
Let $\ell=\binom dq$ and fix distinct finite order characters
$\delta_1=1,\ldots,\delta_\ell$ trivial on $\Delta$. Suppose that at
one $\eta_0=\chi^{-k}\theta_0$ on this branch the following hold.
\begin{enumerate}
\item The finite level is large enough for Lemma~\ref{lem:localdim},
the local bases and Proposition~\ref{prop:transport} at the indicated
translates and their duals. We require $\Fil^0\Dd(X(k))=0$.
\item For $X_\nu=X_{\eta_0\delta_\nu}$ we have
$H^2(G_{\Q,S},X_\nu)=0$ for every $\nu$.
\item Take a basis of $H^1(G_{\Q,S},X_\nu)$ for each $\nu$. Take its
local logarithms, remove the one dimensional twist factors, and wedge
the resulting $q$ vectors. The $\ell$ wedges form a basis of
$\wk^q\Dd(X)$ after extending scalars.
\end{enumerate}
Then at every sufficiently high $\eta$ on the branch,
\eqref{eq:degree} holds for $X_\eta$, localization at $p$ is injective,
and
\[
 \rank\lambda_{X_\eta}=\min(q,f(X_\eta)),\qquad
 \dim\fH(\Q,X_\eta)=(q-f(X_\eta))_+ .
\]
The threshold is uniform in $j$. If $q=0$, only one vanishing of $H^2$
is needed.
\end{theorem}

Once the local data have been fixed, the lower bound on the test
level in the first condition concerns only those data. It is independent
of the global columns to be chosen in the proof. At this test point
the local exponential is an isomorphism onto the entire $H^1$ by
\eqref{eq:localexp}, so the logarithms are defined.

\begin{proof}
Write $M^i=M^i_{G_{\Q,S}}(X)$ on the chosen branch. By
Lemma~\ref{lem:spec} and the Euler formula, $M^2$ is torsion and
$M^1$ has rank $q$. This already settles $q=0$. We may first make
all the test points rational by a finite extension of $E$.
At their distinct maximal ideals $\mathfrak m_\nu$,
$M^2/\mathfrak m_\nu M^2=0$ by the injection in \eqref{eq:spec}.
Thus $(M^2)_{\mathfrak m_\nu}=0$, and the specialization of $M^1$
is the full $H^1$ at each point. These spaces have dimension $q$.
By the Chinese remainder theorem we can lift the selected bases
simultaneously to $q$ elements $z_i$ of $M^1$. They generate after
localization at any of these ideals by Nakayama, hence form a basis
over the fraction field. They specialize to bases at all high levels.

Put $B=X^!$ and take the local Iwasawa basis lifts $y_s$ of
\S\ref{sec:transport} on the inverse branch. Define the $q$ by $d$
matrices
\begin{equation}\label{eq:P}
 C_{is}=[\locp z_i,y_s]_{\Iw},\qquad
 P_\nu(\eta)= C(\eta\delta_\nu)
                    A_{\delta_\nu,B}((\eta\delta_\nu)^{-1}).
\end{equation}
By \eqref{eq:pair} and \eqref{eq:J} these are the rows of the
transported localization map, viewed as functionals on
$\cH_{\eta^{-1}}(B)$ in the basis $y_s(\eta^{-1})$.
For a matrix $P$ with $q$ rows let $w(P)$ be their exterior product,
recorded as a column of all maximal minors in a fixed order. The
function
\begin{equation}\label{eq:det}
      \cD=\det\big[\, w(P_1)\ \cdots\ w(P_\ell)\,\big]
\end{equation}
belongs to $\cB_E$. Indeed $C$ is bounded on the disc and the other
factor is bounded on an outer annulus. The substitutions in
\eqref{eq:P} preserve boundedness by Lemma~\ref{lem:boundary}.

At $\eta_0$ the dual exponential on the common dual space is an
isomorphism, by filtered duality and \eqref{eq:localexp}. If
$D_\nu$ is the $d$ by $q$ matrix of logarithms in the last hypothesis,
\eqref{eq:log} and Tate duality give
\begin{equation}\label{eq:common}
          P_\nu(\eta_0)=R_\nu D_\nu^{\,t} Q_0,
     \qquad R_\nu\in\GL_q,\qquad Q_0\in\GL_d .
\end{equation}
The matrix $Q_0$ is common to all $\nu$. It expresses the pairing
with the dual exponential of the same $d$ local vectors. Scalar choices
for the lines and independent changes of the global bases go into
$R_\nu$. Thus no algebraicity of $Q_0$ or $R_\nu$ is needed.
The third hypothesis gives $\cD(\eta_0)\ne0$.

By Lemmas~\ref{lem:boundary} and \ref{lem:orbit}, $\cD(\eta)\ne0$
for every $\eta$ of sufficiently high level, uniformly in $j$. In
particular the first matrix has rank $q$, proving injectivity into
the full local group. To examine the quotient let
$F=U_{\eta^{-1}}(B)$, of dimension $f=f(X_\eta)$. It is precisely the
annihilator of $U_\eta(X)$. If the rank after projection drops below
$\min(q,f)$, the same happens at every $\eta\delta_\nu$ by coefficient
conjugacy. Indeed the coefficient, localization map and finite condition
are all defined over the fixed field before twisting. By
Proposition~\ref{prop:transport}, all $P_\nu(\eta)$ now have rank
less than $\min(q,f)$ on the same subspace $F$.

Choose the first $f$ vectors of a common basis to span $F$. If
$q\le f$, the minor on the first $q$ columns is zero for every $\nu$.
If $q>f>0$, the first $f$ columns are dependent, so the same minor
is again zero. In either case one coordinate vanishes on all the
wedges, contradicting \eqref{eq:det}. For $f=0$ the quotient has
dimension zero. Taking the dimension of the kernel proves the assertion
about finite classes.
\end{proof}

\subsection{Several representations and higher degrees}
For a vector space $H$ define
\[
 \cP_h(q,H)=
 \operatorname{span}\{(v_1\wedge\cdots\wedge v_q)^{h}:v_i\in H\}
                \subset\Sym^h(\wk^q H),\qquad h\ge1 .
\]
Its dual is the space of degree $h$ Pl\"ucker polynomials restricted
to $\Gr(q,H)$. Indeed a homogeneous polynomial annihilates the indicated
span precisely when its restriction is zero. Using the span removes
the linear dependencies imposed by the Pl\"ucker relations. Put
$b_h(q,d)=\dim\cP_h(q,E^d)$, with $b_h(0,d)=b_h(d,d)=1$.

\begin{proposition}[Simultaneous test]\label{prop:test}
Fix a list $X_i$ with $d_i=\dim X_i$, $q_i=q((X_i)_\eta)$ on the
branch, and integers $h_i\ge1$. Choose
\[
        \ell=\prod_i b_{h_i}(q_i,d_i)
\]
distinct translates, including the identity. Assume the first two
conditions of Theorem~\ref{thm:criterion} simultaneously for this
list and these translates at one $\eta_0$. Denote the logarithm
wedges there by $w_{\nu i}$. Suppose that the $\ell$ tensors
\begin{equation}\label{eq:testtensor}
       \bigotimes_i w_{\nu i}^{\,h_i}\quad (1\le\nu\le\ell)
       \quad\text{span}\quad
       \bigotimes_i\cP_{h_i}(q_i,\Dd(X_i)).
\end{equation}
Then at every sufficiently high $\eta$ on the branch the spaces
$L_{X_i,\delta_\nu}(\eta)$ have dimensions $q_i$ and the tuples
\begin{equation}\label{eq:tuple}
     \big(L_{X_i,\delta_\nu}(\eta)\big)_i
     \in\prod_i\Gr(q_i,\cH_\eta(X_i)),\qquad 1\le\nu\le\ell,
\end{equation}
do not all lie in the zero set of any nonzero Pl\"ucker restriction
of multidegree $(h_i)_i$. The polynomial may depend on $\eta$ and
have coefficients in $\Qpb$.
\end{proposition}
\begin{proof}
Lift bases for each $i$ as before and form $P_{\nu i}$ by
\eqref{eq:P}. In coordinates the relevant span has a rational
basis, since decomposable tensors are parametrized by matrices over
an infinite field and the parametrization is defined over $\Q$.
Use the columns $\bigotimes_i w(P_{\nu i})^{h_i}$ in that basis.
Their determinant is bounded and overconvergent. At $\eta_0$,
\eqref{eq:common} applies with one common $Q_{0,i}$ for each $i$.
Its induced transformation on $\cP_{h_i}$ is invertible. The
remaining changes multiply each column by a nonzero scalar.
Hence \eqref{eq:testtensor} gives a nonzero determinant, and
Lemma~\ref{lem:boundary} propagates this to all high levels.
Every wedge with positive degree is nonzero there. A simultaneous
vanishing would supply a linear functional annihilating a basis.
\end{proof}

The distinction between \eqref{eq:det} and a product of separate
maximal minors is essential. Nonzero individual wedges give injectivity
into local cohomology. Their spanning property gives maximal rank
against a subspace which may change with the conductor.

\section{A nonzero value of the determinant}\label{sec:period}

\subsection{Global classes at the test point}
Let $X_1,\ldots,X_s$ be pairwise nonisomorphic absolutely irreducible
geometric representations over $\Q$. Fix a branch and a finite set
of translates $\delta_\nu$ as in \S\ref{sec:det}, subject to
\begin{equation}\label{eq:distinct}
       X_i\delta_\nu^{-1}\quad\text{pairwise nonisomorphic
                         as $(i,\nu)$ varies}.
\end{equation}
Arbitrarily many translates, including the identity, are available.
Choose an open subgroup of inertia at $p$ acting trivially on all
the Weil--Deligne modules. Choose successive $\delta_\nu$ of strictly
increasing conductor above the level seen by the quotient. The
ratio of two such characters has the larger conductor, and is
nontrivial on that open subgroup. This rules out an isomorphism
between different translates. The argument uses the finite Weil
inertia of the modules.

Take $k$ large enough that $\Fil^0\Dd(X_i(k))=0$ and that the Tate
duals of the $X_i(k)$ have nonnegative weight. Next take a finite
character $\theta_0$ of sufficiently high level such that
$\eta_0=\chi^{-k}\theta_0$ belongs to the specified branch. Such
characters exist at every large level by prescribing the component
on $\Delta$. In particular the point lies on every annulus required
for the fixed local data. Put
\[
       D_{\nu i}=X_i(k)(\theta_0\delta_\nu)^{-1}.
\]
These representations are again pairwise nonisomorphic.

\begin{lemma}\label{lem:testcoh}
For every $(\nu,i)$,
\[
 H^2(G_{\Q,S},D_{\nu i})=0,\qquad
 H^1(G_{\Q,S},D_{\nu i})=\fH(\Q,D_{\nu i}),\qquad
 \dim\fH(\Q,D_{\nu i})=q_i .
\]
\end{lemma}
\begin{proof}
Write $D=D_{\nu i}$. Lemma~\ref{lem:localdim} kills local degree
one away from $p$ in $S$. At $p$ all classes are exponential.
Outside $S$ a class on $G_{\Q,S}$ is unramified. This proves the
middle assertion. By strict weights $\fH(\Q,D^!)\subset
H_g^1(\Q,D^!)=0$. Global Selmer duality gives
\[
 h_f^1(\Q,D)-h_f^1(\Q,D^!)=
 h^0(\Q,D)-h^0(\Q,D^!)+q(D)-f(D).
\]
This is Poitou--Tate duality with the finite local dimensions
\cite[Theorem I.4.10]{Milne}, in the form
\cite[Proposition 2.4]{XIII}. Both invariant terms vanish and
$f(D)=0$. The rational Euler formula proves $H^2=0$.
\end{proof}

\subsection{Joint variation of the logarithms}

We give the argument for all the translates at once. It is the
simultaneous form of the translation argument in the proof of
\cite[Proposition 50.5]{XXIX}. Linear independence of the logarithms
for each individual representation would not suffice.

\begin{lemma}\label{lem:joint}
There are bases of the finite spaces of Lemma~\ref{lem:testcoh}
after scalar extension and compatible algebraic de Rham coordinates
in which all the entries of their local logarithm matrices are jointly
algebraically independent over $k_0$. For fixed $i$ the coordinates
can be chosen from a single system for $X_i$ by tensoring with lines.
\end{lemma}
\begin{proof}
\emph{Choice of algebraic objects.}
By simultaneous realization, after restricting coefficients to
$\Qp$ a geometric representation embeds in a rational object's
realization. After scalar extension each desired simple occurs in a
pure grade. The endomorphism algebra of a rational pure grade is
semisimple. Its primitive matrix idempotents after extension to
$k_0$ realize every absolute simple type over $\Qpb$, by the Hom
comparison and splitting over $k_0$. Thus we may take a representative
$\mathcal X_i$ over $k_0$ once for $X_i$ and then use
$\mathcal X_i(k)(\theta_0\delta_\nu)^{-1}$ in the category with
extended coefficients. This makes all identifications tensorial.
The finite comparison \eqref{eq:rational} passes to each summand.
For clarity, extension of scalars for $\operatorname{Ext}^1$ follows
by writing the off-diagonal block of a coaction in a vector space
splitting. Its cocycle equations are linear, and one quotients by
the image of changes of splitting, as in the proof of
\cite[Theorem 42.3]{XXIX}. The finite subspaces are preserved by
the projectors. Select a $k_0$-basis of each such space.

\emph{The functions on the comparison torsor.}
Write $D_\alpha$ temporarily for one coefficient, with $\alpha=(\nu,i)$.
For a basis extension
$0\to D_\alpha\to M\to\one\to0$, the unit has a unique lift
$z\in\Omega(M)$ fixed by Weil and killed by monodromy. Indeed the
local class is finite, so the unit lifts over $B_{\rm cris}$.
The lift is unique since $\Dcris(D_\alpha)=0$, and uniqueness makes
it Frobenius fixed. It gives the required invariant in the local
pair, also described in \cite[Corollary 4.2]{XIII}. The local arrow
comparison descends the solution of these linear equations to $k_0$.
There is also a unique $f_0\in\Fil^0D(M)$ above $1$, by strictness
and $\Fil^0D(D_\alpha)=0$. With $J$ a variable comparison, the vector
\begin{equation}\label{eq:period}
                       f_0-Jz\in D(D_\alpha)
\end{equation}
has regular coordinates over $k_0$ on the component. Its value at
$J_p$ is the logarithm of the localized extension, up to the common
choice of sign for the exponential.

Here is the comparison with the logarithm explicitly. Take an
underlying vector space lift $v$ of $1$ in the local representation.
In the fundamental sequence with difference map
\[
 0\longrightarrow\Qp\longrightarrow
 B_{\rm cris}^{\varphi=1}\oplus B_{\dR}^+
 \longrightarrow B_{\dR}\longrightarrow0
\]
tensored with the coefficient, the pair $(v-z,v-f_0)$ maps to
$f_0-J_pz$ in de Rham coordinates. Its coboundary is the diagonal
cocycle $g\mapsto gv-v$. Thus the connecting homomorphism sends
\eqref{eq:period} to the given class. This is the Bloch--Kato
exponential, with no quotient lost since $\Fil^0=0$.

Every coordinate of \eqref{eq:period} is right $H^\circ$-invariant,
because $z$ is fixed by both generating actions. Consequently a
polynomial relation over $k_0$ among the actual entries would hold
identically on the comparison component, by
\cite[Proposition 50.3]{XXIX}. This use of genericity concerns
invariant functions. It does not require the unmodified comparison
to be generic for arbitrary functions.

\emph{Independent translations.}
Work on a finite tensor stage containing the coefficients and these
extensions. One may include the auxiliary Kummer object in the stage.
Let $G$ be its de Rham tensor group over $k_0$ and $U$ its unipotent
radical. The group $U$ acts trivially on every simple endpoint and
on the unit. Its translations on our list of extensions have image
a linear subspace
\[
       W\ \subset\ \bigoplus_{\alpha}D(D_\alpha)^{q_i}.
\]
Indeed the maps to the additive groups are homomorphisms and algebraic
subgroups of vector groups in characteristic zero are linear.
The subspace is stable under the reductive quotient $G/U$.
If it were proper, a simple quotient of the right hand side killing
$W$ would, by Schur's lemma and \eqref{eq:distinct}, be a nonzero
linear combination of the copies for a single $\alpha$. Form the
corresponding linear combination of the extensions. It is trivial
on $U$, hence factors through $G/U$ and splits by complete reducibility.
This contradicts the chosen independence in $\operatorname{Ext}^1$.
Thus $W$ is the entire direct sum.

Left multiplication of $J$ by $U$ therefore moves all the vectors
\eqref{eq:period} by arbitrary independent translations, since the
$f_0$ are fixed choices and $Jz$ lies over $1$. This action stays
in the same component because $U$ is connected. A polynomial vanishing
on that component must vanish for every tuple of vectors. Its
coefficients are zero, proving the lemma.
\end{proof}

\begin{theorem}[Translated localization spaces]\label{thm:planes}
For the absolutely irreducible $X_i$ above and any fixed positive
multidegree $(h_i)_i$, choose $\ell$ translates as in
Proposition~\ref{prop:test} satisfying \eqref{eq:distinct}. For all
sufficiently high levels the conclusion of that proposition holds
for every $j$ on the branch.
\end{theorem}
\begin{proof}
Use the test point of Lemma~\ref{lem:testcoh}. In the de Rham
coordinates of Lemma~\ref{lem:joint} the determinant of the tensors
in \eqref{eq:testtensor} is a polynomial over $k_0$ in independent
matrix entries. It is nonzero as a polynomial. Indeed the pure tensors
of powers of decomposable wedges span the target by definition, so
one can choose $\ell$ of them as a basis and realize each by matrices
of columns. Joint algebraic independence makes the actual determinant
nonzero. If $q_i=0$ the corresponding factor is the scalar $1$.

Comparing these coordinates with the original $p$-adic realization
may involve a nonalgebraic change of basis. For each $i$ it is one
common invertible map, as we used the same $\mathcal X_i$ throughout.
Changes of the twist lines act by scalars. Both preserve spanning,
as do independent changes of the global bases. Apply
Proposition~\ref{prop:test}.
\end{proof}

Taking a single $X$ and $h=1$ verifies the three hypotheses of
Theorem~\ref{thm:criterion}. This proves \eqref{eq:degree},
injectivity and \eqref{eq:mainrank} for absolutely irreducible
coefficients over $\Q$. Taking a maximum over the finitely many
branches gives one threshold.

\section{Number fields and mixed coefficients}\label{sec:weights}

\subsection{One weight}
We first record why the minimum in the rank formula commutes with
summing over a single weight. This will also explain the role of the
center.

\begin{lemma}\label{lem:sign}
For a pure $Y/K$ of geometric weight $w$,
\[
 \begin{array}{ll}
 q(Y)\le f(Y) & \text{if }w\ge0,\\
 q(Y)\ge f(Y) & \text{if }w\le-2,\\
 q(Y)=f(Y)=[K:\Q]\dim Y/2 & \text{if }w=-1.
 \end{array}
\]
For any odd $w$, $q(Y)=[K:\Q]\dim Y/2$.
\end{lemma}
\begin{proof}
Both functions are additive and unchanged by induction to $\Q$
when evaluated with the conventions for the respective fields.
For $q$ this follows by pairing the complex embeddings and counting
the real ones. For $f$ it follows from the filtered identification
\begin{equation}\label{eq:dRind}
 \Dd(\Ind_{G_K}^{G_\Q}Y)
    \simeq\bigoplus_{v\mid p}D_{\dR,K_v}(Y)
\end{equation}
obtained by the local decomposition of induction and the projection
formula with $B_{\dR}$. The induction is pure of weight $w$ by
\cite[Proposition 2.1]{XIII}.

Over $\Q$ the Hodge--Tate labels come in pairs $u,v$ with
$u+v=-w$ for the nondiagonal archimedean characters. The label $u$
has filtration jump $-u$. Each exchanged pair contributes one to
$q$, and the number of nonpositive labels in it to $f$.
Indeed these pairs contribute zero to the trace of complex conjugation
by the real trace comparison of \cite[Theorem 1.1]{VI}, as in
\cite[proof of Lemma 6.3]{XIII}. The remaining diagonal part, of
dimension $b$ say, contributes between $0$ and $b$ to $q$. Its
contribution to $f$ is $b$ for $w\ge0$ and zero for $w<0$.
If $w\ge0$, a pair has at least one nonpositive label. If $w<0$,
it has at most one. Odd weight excludes the diagonal, and when
$w=-1$ the two integral labels sum to $1$, so exactly one is
nonpositive.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rank} for pure coefficients]
For pure $X/\Q$ extend coefficients to split $X$ into absolutely
irreducible summands. The conclusion of \S\ref{sec:period} applies
to each, and ranks add under direct sums. All differences $q-f$
have the same weak sign by Lemma~\ref{lem:sign}. Hence the sum of
the minima is the minimum of the sums.

For $V/K$ apply this result to $\Ind_{G_K}^{G_\Q}V$. A common
cyclotomic twist commutes with induction. Initially enlarge $S$ to
the pullback of a rational set containing the ramification of $K$
and of the induction. Shapiro's lemma identifies global cohomology,
and the local Mackey decomposition gives
\begin{equation}\label{eq:shapiro}
 H^1(\Qp,\Ind_{G_K}^{G_\Q}Y)
           \simeq\bigoplus_{v\mid p}H^1(K_v,Y).
\end{equation}
The finite subspaces match by applying the same operation after
tensoring with $B_{\rm cris}$ and taking kernels. Thus the localization
maps correspond. At each extra finite place away from $p$ the local
$H^1$ is zero at all high levels by Lemma~\ref{lem:localdim}.
The classes for the enlarged set therefore descend to the original
set, since their restrictions to the extra inertia groups vanish.
The global Euler formula for the original set then gives $H^2=0$.
This proves \eqref{eq:degree}, injectivity and \eqref{eq:mainrank}.
The kernel is the finite Selmer group. Formula \eqref{eq:ATCorder}
and the vanishing of global invariants give \eqref{eq:order}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:central}]
At weight $-1$ the map $\lambda_{V\otimes\omega}$ is an isomorphism
by Lemma~\ref{lem:sign} and Theorem~\ref{thm:rank} in the pure case.
The central order formula \cite[Theorem 1.1]{XII} applied to
$V\otimes\omega$ gives order zero. Equivalently one can apply
\eqref{eq:ATCorder} to $(V\otimes\omega)^!$, also pure of weight $-1$.
A fixed finite image factor preserves purity and semisimplicity.
Twisting by $(w+1)/2$ takes odd weight $w$ to $-1$ and translates
the argument of the $L$-function by $(w+1)/2$.
\end{proof}

\subsection{The finite functor on extensions}

\begin{proof}[Proof of Theorem~\ref{thm:rank} for general coefficients]
Fix a finite list of simple coefficients and take a common threshold
for the pure result and Lemma~\ref{lem:localdim}. On the category of
geometric coefficients unramified outside $S$ with these composition
factors, twist all objects by the same $\chi^a\omega$. Vanishing of
$H^0$ and $H^2$ over $G_{K,S}$ passes to extensions by the long
exact sequence. Thus the global $H^1$ functor is exact. The same is
true for the local $H^1$ at $p$, by local duality. This proves
\eqref{eq:degree} by additivity. Injectivity of full localization
passes from the simple factors to all objects by the diagram of
these two exact functors.

By \eqref{eq:localexp} and strictness of the de Rham filtration the
target of $\lambda$ is also an exact functor. For $Y_-=W_{-1}Y$
the maps on the negative weight grades are surjective, by
Lemma~\ref{lem:sign} and the pure result. Successive short exact
sequences give surjectivity for $Y_-$. On the grades of $Y/Y_-$
they are injective and hence so is $\lambda_{Y/Y_-}$. The two exact
rows for $Y_-\to Y\to Y/Y_-$ now give
\begin{equation}\label{eq:mixed}
 \begin{split}
  \fH(K,Y)&\simeq \fH(K,Y_-),\\
  h_f^1(K,Y)&=q(Y_-)-f(Y_-)
       =\sum_w\big(q(\gr^W_wY)-f(\gr^W_wY)\big)_+ .
 \end{split}
\end{equation}
Subtract from $q(Y)$ to obtain the rank. Apply \eqref{eq:ATCorder}
directly to $Y$ for the order. In particular we need no assumption
that the Euler polynomial of a mixed local pair factors over its
weight grades in the presence of monodromy. The proof has used bounds
only for the fixed simple factors.
\end{proof}

\begin{corollary}\label{cor:exact}
For a fixed list as in Theorem~\ref{thm:rank}, the functor
$V\mapsto\fH(K,V(a)\otimes\omega)$ is exact on the indicated category
for all high levels and all $a$.
\end{corollary}
\begin{proof}
It is the kernel of a map between exact functors, hence left exact.
Its dimension is additive by \eqref{eq:mixed} and exactness of
the weight grades. This gives surjectivity at the last term.
\end{proof}

For instance, let $K=\Q$, $V=E(1)\oplus E$ and let $\omega$ be even
of high level. With $a=0$ the pairs $(q,f)$ are $(1,0)$ and $(0,1)$.
The localization map modulo finite classes has rank zero, though the
source and target both have dimension one. The same rank holds for
any geometric extension with these factors unramified outside the
fixed set $S$.

\section{Localization at selected places}\label{sec:places}

An irreducible coefficient over $K$ may induce to a sum with repeated
constituents over $\Q$. Projection to one place above $p$ can mix these
constituents. We first compute the rank as a maximum over maps commuting
with the global endomorphisms, then evaluate the maximum for odd weight.

\subsection{Induction and the possible images}
Take any semisimple geometric $V/K$. After a fixed finite enlargement
of $E$ write
\[
 W=\Ind_{G_K}^{G_\Q}V=\bigoplus_i W_i\otimes M_i,\qquad
 D=\End_{G_\Q}W=\bigoplus_i\End(M_i).
\]
Here the $W_i$ are distinct absolutely irreducible representations,
$m_i=\dim M_i$, $d_i=\dim W_i$, and on the given branch
$q_i=q((W_i)_\eta)$. Put
\[
 X_0=\bigoplus_i E^{q_i}\otimes M_i,\qquad Q=\dim X_0,\qquad
 H=\cH_\eta(W)=\bigoplus_i H_i\otimes M_i,\quad H_i=\cH_\eta(W_i).
\]
Scalar extensions of $X_0$ and $D$ will be implicit. Thus $Q=q(Y)$.
Use \eqref{eq:shapiro} to identify $H$ with the sum over $v\mid p$.
By Theorem~\ref{thm:rank}, full localization at high levels is a
$D$-linear injection of a module isomorphic to $X_0$. The possible
images of all such injections are
\begin{equation}\label{eq:images}
       \bigoplus_i P_i\otimes M_i,\qquad P_i\in\Gr(q_i,H_i).
\end{equation}

Choose $s_0\ge0$ such that all finite characters $\delta$ trivial on
$\Delta$ with $W_i\simeq W_j\delta$ for some $i,j$ have order
dividing $p^{s_0}$. Such a bound exists. For a fixed pair the
characters, if any, form a coset of a group of self twists whose
orders divide $d_i$ by determinants. Define
\begin{equation}\label{eq:drop}
 \ell=\prod_i b_{m_i}(q_i,d_i),\qquad
 C=s_0+\lceil\log_p\ell\rceil,\qquad E_h=E(\mu_{p^h}).
\end{equation}
We may increase $C$ to cover all branches. Among characters trivial
on $\Delta$ with order dividing $p^C$ choose $\ell$ translates
$\delta_\nu$, including $1$, distinct modulo the subgroup of order
$p^{s_0}$. This gives \eqref{eq:distinct}. When $m=n-e$ is large,
Lemma~\ref{lem:orbit} gives $\sigma_\nu\in\Gal(E_m/E_{m-C})$ taking
$\eta$ to $\eta\delta_\nu$. Here $E$ includes the fixed branch values.

\begin{proposition}\label{prop:max}
Let $Z_\eta\subset H$ be a local condition such that
\begin{equation}\label{eq:transferZ}
      J_{\delta_\nu,W}(\eta)\,\sigma_\nu(Z_\eta)=Z_\eta
                     \quad(1\le\nu\le\ell).
\end{equation}
Here $\sigma_\nu$ acts on the coefficient field, with target the space
at $\eta\delta_\nu$. For every sufficiently high level, uniformly
over all such conditions over $E_m$, the rank of localization modulo
$Z_\eta$ equals
\begin{equation}\label{eq:max}
 \max_{A\in\Hom_D(X_0,H)}\rank(\pi A),\qquad
                       \pi\colon H\longrightarrow H/Z_\eta .
\end{equation}
\end{proposition}

\begin{proof}
The actual rank is at most the displayed maximum $h$. If $h>0$, the
open sets of injective maps and of maps attaining $h$ meet in the
affine space $\Hom_D(X_0,H)$. Take an image \eqref{eq:images} there.
Choose $h$ linear forms from $(H/Z_\eta)^*$ independent on the image
and extend their restrictions to a basis of the dual of the image
by $Q-h$ forms from $H^*$. Their wedge is nonzero there and vanishes
on every $Q$-plane whose projection has rank below $h$.

Pull back this exterior form under \eqref{eq:images}. In a basis
of $M_i$, the same plane $P_i$ occurs $m_i$ times. Thus the result
is a nonzero Pl\"ucker restriction of multidegree $(m_i)_i$.
If the actual rank were below $h$, conjugacy of the localization
map and \eqref{eq:transferZ} would make the restriction vanish at
every tuple \eqref{eq:tuple} for the $W_i$. Here naturality gives
$J_{\delta,W}=\bigoplus_i J_{\delta,W_i}\otimes1_{M_i}$.
This contradicts Theorem~\ref{thm:planes}. The case $h=0$ is immediate.
\end{proof}

For the conditions of Theorem~\ref{thm:places}, let
$Z_\eta$ be the direct sum of $0$ on $T$, $U_v$ on $M$ and $H_v$ on
$R$. The projection onto each local summand comes from a
$G_{\Qp}$-endomorphism of $W$. Hence naturality and \eqref{eq:J}
give \eqref{eq:transferZ}. More generally \eqref{eq:max} is the rank
of a finite matrix over a rational function field. Choose bases in
the $H_i$ and replace $A$ by $\bigoplus_i (X_i\otimes I_{m_i})$,
where the $X_i$ are $d_i$ by $q_i$ matrices of independent
indeterminates. Repeating the same matrix on all $m_i$ copies
is essential.

\subsection{One orbit of blocks}
Let $F$ be the normal closure of $K$ over $\Q$, let
$G=\Gal(F/\Q)$, and write $\Sigma=\Hom(K,F)$. Put
\[
 B=\End_{G_F}(W),\qquad D=B^G,\qquad
 W|_{G_F}=\bigoplus_{b\in\Sigma}V^b|_{G_F}.
\]
Write $e_b$ for the projections in this decomposition. Conjugation by
lifts of $G$ acts on $B$ and permutes the $e_b$. The algebra $B$ is
semisimple because the restriction of a simple representation to a normal
subgroup of finite index is a sum of simple submodules, since the
conjugates of one simple submodule span it. Enlarge $E$ to split the
algebras and contain all embeddings of $F$ at $p$. Index the primitive
central idempotents of $B$ by $u$, and write $uB=\End(P_u)$.
In particular $e_bP_u$ is a well-defined subspace.

\begin{lemma}\label{lem:orbitblocks}
If $V$ is absolutely irreducible over $K$, then
\[
                  \mathcal I=\{(b,u): e_bu\ne0\}
\]
is a single $G$-orbit. All nonzero $e_bP_u$ have the same dimension $r$.
\end{lemma}
\begin{proof}
The idempotents $e_bu$ are pairwise orthogonal and sum to $1$.
The sum over any orbit belongs to $D$ and commutes with every $e_b$.
On the summand for the given embedding of $K$ it is therefore an
idempotent commuting with $G_K$, hence zero or the identity. Transitivity
on the embeddings gives the same answer on every summand. A nonempty
orbit must exhaust $\mathcal I$. Conjugation preserves the ranks
of the idempotents in the corresponding matrix algebras.
\end{proof}

Put $D_0=\Dd(W)$. To see the $B$-action on $D_0$, fix a place $w$ of
$F$ above $p$ and use the filtered comparison
\[
 F_w\otimes_{\Qp}D_0
        \simeq D_{\dR,F_w}(W|_{G_{F_w}}).
\]
Project to the factor for a chosen embedding $F_w\hookrightarrow E$.
The endomorphisms in $B$ act there and preserve every filtration
step. Under \eqref{eq:dRind}, $e_b$ cuts out the embedding $b$ of
the corresponding $K_v$, as one sees by evaluation at $b$ in the
function model of induction. Write $D_b=e_bD_0$.

If $G_w\subset G$ is the decomposition group, then $D'=B^{G_w}$
acts on $W$ over $\Qp$ and contains $D$ and the projections
$e_v=\sum_{b\mid v}e_b$. This algebra is semisimple. In fact the
regular trace pairing on $B$ is nondegenerate and invariant under
$G_w$. Averaging the second argument shows that its restriction to
$D'$ is nondegenerate. The radical of $D'$ pairs to zero with $D'$,
since every product of a radical element with an element of $D'$
is nilpotent.

Remove the common twist line and set $F_a=\Fil^a D_0$. The exact
sequence \eqref{eq:localexp} for $W_\eta$ is $D'$-linear. Splitting it
over $D'$, and the filtration on $D_0$ over $B$, gives identifications
\begin{equation}\label{eq:split}
        H\simeq(D_0/F_a)\oplus F_a\simeq D_0 .
\end{equation}
Both respect the places above $p$. In particular the first splitting
is only required to be $D'$-linear. The individual $e_b$ need not act
on local cohomology. In these coordinates write
$D_0=\bigoplus_u P_u\otimes N_u$. For the strict, finite and
unrestricted conditions the quotient has the form
\begin{equation}\label{eq:blockquot}
 \pi\colon D_0\longrightarrow
   \bigoplus_{(b,u)\in\mathcal I} e_bP_u\otimes T_{b,u},\qquad
       1\otimes\pi_{b,u},\quad
       \pi_{b,u}\colon N_u\twoheadrightarrow T_{b,u}.
\end{equation}
Indeed the filtration is by $B$-submodules and the place projections
sum the corresponding embedding projections. The same description
holds whenever the subspace being divided out is a direct sum over
$b$ of $e_b B e_b$-submodules of $D_b$.

\subsection{A maximal minor with repeated entries}

\begin{lemma}\label{lem:blockrank}
Suppose $\mathcal I$ is a single orbit. For any finite $B$-module
$X=\bigoplus_u P_u\otimes X_u$ and any quotient
\eqref{eq:blockquot},
\[
       \max_{A\in\Hom_D(X,D_0)}\rank(\pi A)
           =\min\{\dim X,\dim\im\pi\}.
\]
\end{lemma}
\begin{proof}
Choose bases of the $X_u$. A source block indexed by $(b,u,j)$
is $e_bP_u$ in the $j$th copy of $P_u$. Each target pair $(c,v)$
has $\dim T_{c,v}$ blocks of size $r$. Reduce to a square matrix
by retaining entire source blocks on the source side or by taking
further quotients of the $T_{c,v}$ on the target side. It suffices
to prove that its determinant is a nonzero polynomial on $\Hom_D$.

For $\sigma\in G$ the isomorphism of matrix algebras from $uB$
to $(\sigma u)B$ is implemented by an isomorphism
$S_{\sigma,u}\colon P_u\to P_{\sigma u}$. It commutes with $D$
because $\sigma$ fixes $D$ pointwise. It sends $e_bP_u$ onto
$e_{\sigma b}P_{\sigma u}$. For any $y\in N_{\sigma u}$ we can
therefore use the $D$-linear map
\[
             x\longmapsto S_{\sigma,u}x\otimes y
\]
on the $j$th copy of $P_u$, zero on the other copies.

We induct on the number of remaining blocks. Match any remaining
source block to a nonempty target pair using transitivity, and use
the indicated map with that $\sigma,u,j$. Choose $y$ with nonzero
image in every nonzero remaining quotient reached by this map, which
is possible over an infinite field. In each of these quotients choose
that image as the first basis vector. In the retained square the
map is supported on $k\ge1$ invertible $r$ by $r$ blocks with
distinct block rows and columns. Indeed $b\mapsto\sigma b$ is a
permutation and $u,j$ are fixed.

Multiply this map by a variable $t$ and add a general allowed map.
In the determinant the coefficient of $t^{kr}$ is, up to sign, the
product of the $k$ block determinants times the complementary minor
of the general map. To obtain this power one must use all the indicated
rows and columns. The complement again consists of whole source blocks
and further quotients of the target multiplicity spaces. By induction
the complementary minor is a nonzero polynomial, with the empty
determinant equal to $1$. This proves the claim even when a single
variable occurs in several blocks.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:places}]
Let $w_0$ be the odd weight of $V$ and $a_0=(w_0+1)/2$.
The $B$-module $X=F_{a_0}$, on restriction to $D$, is isomorphic to
$X_0$. Indeed on each $W_i$ the step $\Fil^{a_0}$ has dimension
$d_i/2$ by Lemma~\ref{lem:sign}, and $q_i=d_i/2$ for every branch.
Thus the maximum of Proposition~\ref{prop:max} is computed by
Lemma~\ref{lem:blockrank}. The quotient dimension is exactly
$\sum_{v\in T}d_v+\sum_{v\in M} f_v(Y)$ by \eqref{eq:localexp}.
Lemma~\ref{lem:localdim} gives the asserted condition away from $p$.
\end{proof}

\subsection{Limits of the numerical minimum}
Two examples illustrate the hypotheses of Theorem~\ref{thm:places}.

\emph{Even weight.}
Take $K=\Q(\mu_5)$, $p=11$, $V=E$ trivial and $a=0$.
Let $\omega$ be even of high level. The prime $11$ splits into four
places. The induced coefficient before twisting is the
regular representation of the cyclic group of order four. By
Theorem~\ref{thm:rank} only its two odd characters contribute to
global $H^1$, one dimension each. Complex conjugation acting by
right translation on the regular representation therefore acts by
$-1$ on the entire global image. On the four local lines it exchanges
pairs of conjugate places. Hence the projection to a conjugate pair
has rank one, since the global image fills the two dimensional minus space
by injectivity. The minimum of the total dimensions would be two.

\emph{Reducible coefficients at the center.}
Take $K=\Q(\mu_8)$, $p=17$, and the elliptic curve $A:y^2=x^3-x$.
The prime $17$ splits into four places. Arrange the first two
over the same embedding of $\Q(i)$. The action of $[i]$ decomposes
$V_pA$ into two characters over a splitting field. Their respective
$f_v$ lists are $(0,0,1,1)$ and $(1,1,0,0)$, up to interchange,
since the two conjugate eigenvalues occur on the tangent and
cotangent lines and are exchanged at the conjugate embedding.
Take the first place unrestricted, the second strict and the rest
finite. Each character has $Q=2$. By Theorem~\ref{thm:places} the
two kernel dimensions are $(2-1-2)_+=0$ and $(2-1-0)_+=1$.
Their sum is one, whereas taking a single positive part after summing
the dimensions would give zero.

\section{Local conditions that vary with the level}\label{sec:refine}

The preceding method gives information even when the subspaces are
chosen after the level is known. We first compare the two descriptions
of transport. This additional step is useful when specifying subspaces
in both the logarithm and the dual exponential coordinates.

\begin{lemma}\label{lem:both}
For $X$ de Rham over $\Qp$, $J_{\delta,X}(\eta)$ and
$A_{\delta,X}(\eta)$ agree up to a nonzero scalar on the entire
local $H^1$, uniformly for all high levels in the sense of
Proposition~\ref{prop:transport}. In particular $J$ acts by a scalar
on each end of \eqref{eq:localexp} after removing the twist lines.
\end{lemma}

\begin{proof}
Write $M=D_{\rm rig}(X)$ and $M^*=D_{\rm rig}(X^!)$ over the Robba
ring. Denote the residue pairing of \cite[Notation 2.3.13]{KPX}
by $\{u,v\}$. It is the residue of the coefficient pairing against
$d\pi/(1+\pi)$ after removing the Tate basis. For blocks indexed
by $b,c$ modulo $p^m$ in \eqref{eq:blocks}, the relation
$\{\varphi u,v\}=\{u,\psi v\}$ reduces the pairing to one with
$\psi^m((1+\pi)^{b+c}\varphi^m v_c)$ on the second side.
This vanishes unless $b+c\equiv0\bmod p^m$. Thus on the two
$\psi=0$ modules
\[
       \{M_\delta u,M_{\delta^{-1}}v\}
                         =\delta(-1)\{u,v\}.
\]
By \cite[Lemma 4.2.5 and Corollary 4.2.6]{KPX} the corresponding
pairing $P$ with values in the group Robba ring $\mathcal R_E(\Ga)$
is characterized by
\[
 \operatorname{Res}_{\Ga}(\lambda P(u,v)\,\omega_{\log\circ\chi})
                         =\{\lambda u,v\}
           \qquad(\lambda\in\mathcal R_E(\Ga)).
\]
It is linear in $u$ and uses inversion in $v$. The group residue is
unchanged by $\operatorname{Tw}_\delta$: compute it by trace to a
torsion free open subgroup inside $\ker\delta$, as in
\cite[Definition 2.1.20]{KPX}. The substitution is an automorphism
over that subring and the differential descends to it.
Formula \eqref{eq:tw} holds on the full Robba ring by the same
subgroup decomposition. It follows that
\begin{equation}\label{eq:res}
  P(M_\delta u,M_{\delta^{-1}}v)
          =\delta(-1)\operatorname{Tw}_\delta P(u,v).
\end{equation}

For precision, on $u=(1-\varphi)x$, $v=(1-\varphi)y$ with
$\psi x=x$, $\psi y=y$, the specialization of $P$ at $\eta$ is
the local Tate pairing of the specializations at $\eta,\eta^{-1}$
up to a common nonzero normalization
\cite[Definition 4.2.8 and Proposition 4.2.9]{KPX}. The signs in
the two factors cancel. We recall how the specialization here agrees
with that of \cite{CC}. If $x'=x\otimes e_{\eta^{-1}}$ denotes the
twisted vector, the specialization is
$\operatorname{cor}_{F_e/\Qp}h_e(x')$, where $h_i$ is the projection
of \cite[Theorem II.1.3]{CC}. Indeed first take the $-j$ moment at
$F_n$ as in \cite[proof of Theorem IV.2.1]{CC}, tensor by the line
of $\theta^{-1}$ which is trivial there, and use compatibility of
$h_i$ with corestriction. In the $\psi,\gamma$ complex, restriction
back to $F_e$ gives the representative
\[
       \left(0,\ p^{-e}\log\chi(\gamma)
                          \sum_{\epsilon\in\Delta}\epsilon x'\right).
\]
This follows by sending the pair
$((\gamma-1)^{-1}(\varphi-1)x',x')$ to $(0,x')$ with the
normalization preceding \cite[Theorem II.1.3]{CC}.
The map in \cite[(4.2.3.1) and Proposition 4.2.9]{KPX} uses
$\log\chi(\gamma)$ times the torsion average. One can pass from
their $p$-torsion subgroup to all of $\Delta$ by
\cite[Remark 2.1.21]{KPX}. Explicitly for odd $p$ choose a generator
$g$ of $\Ga$ with $g^{p-1}=\gamma$. Restriction multiplies the
second coordinate by $\sum_{r=0}^{p-2}g^r$, equal to the torsion sum
in the $\gamma$ coinvariants, and
$\log\chi(g)=\log\chi(\gamma)/(p-1)$. At $2$ their torsion subgroup
is already $\Delta$. Hence the two specializations differ only by a
factor independent of the vector. Restriction is injective over the
coefficient field.

Apply \eqref{eq:res} to the basis lifts on both sides. Expand the
translated vectors in the bases of \eqref{eq:colmez} before evaluation,
so they need not themselves come from Iwasawa classes. All matrix
entries and all pairings of the fixed bases converge on a common
outer annulus. Specialization gives
\[
 \langle A_{\delta,X}(\eta)x,\,
         A_{\delta^{-1},X^!}(\eta^{-1})y\rangle_\eta
                =c\,\langle x,y\rangle_{\eta\delta},\qquad c\ne0 .
\]
Here $c$ is independent of $x,y$. By \eqref{eq:tw} the second matrix
is inverse to $A_{\delta,X^!}((\eta\delta)^{-1})$. The definition
\eqref{eq:J} proves the lemma.
\end{proof}

\subsection{A rank formula over a smaller coefficient field}
Keep the notation of \S\ref{sec:places}. View $F_a=\Fil^aD_0$ and
$T_a=D_0/F_a$ over $E_m$ and use a common line basis for $W_\eta$.
At each $v\mid p$ choose a subspace $Z_v\subset H_v(Y)$ independently
by one of the rules
\begin{equation}\label{eq:options}
   \exp N_v,\quad N_v\subset e_v T_a,
          \qquad\text{or}\qquad
   (\exp^*)^{-1}P_v,\quad P_v\subset e_v F_a .
\end{equation}
Here we use the maps for the induced representation in
\eqref{eq:shapiro}, restricted by $e_v$. The subspaces may mix
embeddings at the same place.

\begin{theorem}\label{thm:moving}
Let $V/K$ be semisimple geometric of arbitrary weights, with $E$
chosen as in \S\ref{sec:places}. Take $C$ as in \eqref{eq:drop}.
For every sufficiently large $n$, all $\omega,a$ and all the choices
\eqref{eq:options} defined over $E_{m-C}$, $m=n-e$, the rank of
localization modulo $\bigoplus_v Z_v$ is
\begin{equation}\label{eq:matrix}
  \rank_{E_m(\mathbf X)}
       \left[(D_0\longrightarrow D_0/Z^0)
                \circ\bigoplus_i(\mathbf X_i\otimes I_{m_i})\right].
\end{equation}
Here $Z^0\subset D_0$ is the image of the local condition in
\eqref{eq:split}, and $\mathbf X_i$ is a $d_i$ by $q_i$ matrix of
independent variables in a basis of $\Dd(W_i)$.

Suppose moreover that $V$ is absolutely irreducible of odd weight,
and that each chosen $N_v$ or $P_v$ is a direct sum over $b\mid v$
of $e_bBe_b$-submodules. Then the rank is
\[
             \min\{Q,\ \textstyle\sum_v\codim_{H_v(Y)} Z_v\}.
\]
If $V|_{G_F}$ is absolutely irreducible, the submodule requirement
allows arbitrary subspaces separately at each embedding.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:both}, on the two ends of \eqref{eq:localexp}
the map $J$ is scalar in the twist coordinates. Naturality preserves
the places, and the automorphisms $\sigma_\nu$ fix $E_{m-C}$.
Thus \eqref{eq:transferZ} holds. In the first type of
\eqref{eq:options} the condition in split coordinates is $N_v\oplus0$,
and in the second it is $e_vT_a\oplus P_v$. These descriptions are
independent of the choice of splitting of the exponential sequence.
Changing the filtration splitting of $D_0$ changes coordinates by
a $D$-linear automorphism and leaves the maximum unchanged.
Proposition~\ref{prop:max} proves \eqref{eq:matrix}.
In the second assertion the quotient has the form
\eqref{eq:blockquot}, so the proof of Theorem~\ref{thm:places}
applies. Finally $e_bBe_b=\End_{G_F}(V^b)$ is scalar under the last
hypothesis.
\end{proof}

\begin{corollary}[Minors at the center]\label{cor:minors}
Assume $V$ has weight $-1$ and remains absolutely irreducible over
$F$. Let $R,T$ be disjoint subsets of the places above $p$. At all
high levels, prescribe arbitrary classes in the quotients at $R$
and zero in the quotients elsewhere. Localize the unique resulting
global class at $T$. This gives a map
\[
       \bigoplus_{v\in R} H_v(Y)/U_v(Y)
                            \longrightarrow\bigoplus_{v\in T} U_v(Y),
              \qquad Y=V\otimes\omega .
\]
In dual exponential and logarithm coordinates, with arbitrary
$E_{m-C}$-bases separately at each embedding, every square minor
of positive size is nonzero.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:rank} gives existence and uniqueness. For a minor
of size $h$, allow only the $h$ chosen source coordinates in the
singular quotients at $R$ and require the $h$ selected logarithm
coordinates to vanish at $T$. Impose finiteness elsewhere. The
resulting conditions have total codimension $Q-h+h=Q$.
Theorem~\ref{thm:moving} gives zero kernel, which proves the assertion.
\end{proof}

\section{Central values and cyclotomic towers}\label{sec:apps}

\subsection{Odd cohomology and automorphic representations}

\begin{corollary}\label{cor:odd}
Let $X/K$ be smooth and proper, let $i=2r-1>0$, and let $\tau$ be
a fixed representation of finite image. Write $V_i=H^i_{\mathrm{\acute et}}
(X_{\overline K},\Qp)$. At every sufficiently high level,
\[
     L_K(V_i\otimes\tau\otimes\omega,r)\ne0,\qquad
     \fH(K,V_i(r)\otimes\tau\otimes\omega)=0 .
\]
\end{corollary}
\begin{proof}
The coefficient is geometric, and its simple constituents before
twisting have geometric weight $i$ by purity at good places
\cite{Deligne}, as in the proof of \cite[Corollary 113.3]{VI}
(which uses the opposite weight sign on cohomology).
By strict weights \cite[Theorem 2.5]{XIII} a geometric representation
with all factors of one weight is semisimple. Apply
Theorem~\ref{thm:central} to $V_i(r)\otimes\tau$.
\end{proof}

\begin{corollary}\label{cor:auto}
Let $\pi$ be a unitary cuspidal representation of
$\GL_d(\A_K)$ such that $\pi|\det|^{1/2}$ is $L$-algebraic.
Then for every sufficiently high level and every primitive Dirichlet
character $\omega$ of that level,
\[
            L\bigl(\pi\otimes(\omega\circ N_{K/\Q}),1/2\bigr)\ne0 .
\]
\end{corollary}
\begin{proof}
By algebraic cuspidal reciprocity
\cite[Theorem 18.1 and the discussion of twists in \S18]{VIII},
$\pi|\det|^{1/2}$ corresponds to a geometric representation $V$.
The arithmetic weight there is $1$, so the geometric weight here is
$-1$. The theorem matches the full local pairs at every finite place,
including those above $p$. The finite factors of the displayed value
are therefore those of $L_K(V\otimes\omega,0)$, with $\omega$
replaced by $\omega^{-1}$ if the opposite reciprocity convention
is used. Inversion permutes the primitive characters. Apply
Theorem~\ref{thm:central}.
\end{proof}

The condition at infinity says that the characters on $\C^\times$
at each embedding are $(z/|z|)^m$ with $m$ odd. Repetitions are
allowed. In particular it includes unitary $C$-algebraic cuspidal
representations in even rank with this normalization. There is no
requirement of a Shalika model, an ordinary refinement, or another
critical value.

\subsection{The contribution of a layer}

Let $K_n=K(\mu_{p^n})$ and $K_\infty=\bigcup_n K_n$. For the
partition of Theorem~\ref{thm:places}, pull the three conditions back
to the places of each $K_n$ above the given places of $K$. Denote
the resulting group for $V(a)$ by $\Sel_n(a)$, with the finite
condition away from $p$. Write
\[
 s(a)=\left(\frac{[K:\Q]\dim V}{2}
            -\sum_{v\in T}[K_v:\Qp]\dim V
            -\sum_{v\in M}\dim_E\Fil^a D_{\dR,K_v}(V)\right)_+ .
\]

\begin{corollary}\label{cor:layer}
Under the hypotheses of Theorem~\ref{thm:places}, for all sufficiently
large $n$ and every $a$,
\[
  \dim_E\Sel_n(a)-\dim_E\Sel_{n-1}(a)
             =s(a)\bigl([K_n:K]-[K_{n-1}:K]\bigr).
\]
For $s(a)=0$ restriction is then an isomorphism. For any pure
semisimple $V$ of weight $-1$, both $\fH(K_n,V)$ and the central
order of $L_{K_n}(V,s)$ stabilize.
\end{corollary}
\begin{proof}
The group $\Gal(K_n/K)$ is a subgroup of $(\Z/p^n)^\times$.
Each of its characters extends to that group, and every extension
of a character new at level $n$ has conductor exactly $p^n$.
Otherwise the character would factor through the preceding layer.
After extending scalars, Shapiro's lemma and the character
decomposition identify the new summands with the corresponding twists
over $K$. The local conditions commute with this decomposition, by
the kernel description at $p$ and unramifiedness of the tower away
from $p$. Each new summand contributes $s(a)$ by
Theorem~\ref{thm:places}. Restriction is injective since corestriction
after restriction multiplies by the relative degree. The final assertion
follows in the same way from Theorem~\ref{thm:central} and either the
central order formula or Artin formalism.
\end{proof}

\subsection{Abelian varieties and prior implications}

If $A/K$ is an abelian variety of dimension $g$, a polarization
identifies its covariant rational Tate module $V_pA$ with
$H^1_{\mathrm{\acute et}}(A_{\overline K},\Qp)(1)$. Thus
Corollary~\ref{cor:odd} includes
\[
                   L(A/K,\tau\otimes\omega,1)\ne0
\]
for any fixed Artin coefficient $\tau$. Faltings' theorems
\cite{Faltings} give semisimplicity and
$\End_{G_K}(V_pA)=\End_K^0(A)\otimes\Qp$.
When $\End_K^0(A)=\Q$, Theorem~\ref{thm:places} applies with
$d_v=2g[K_v:\Qp]$ and $f_v=g[K_v:\Qp]$ at $a=0$. The kernel
dimension is $g(\deg R-\deg T)_+$, where
$\deg R=\sum_{v\in R}[K_v:\Qp]$. Prescribing the quotient classes
at $R$ as in Corollary~\ref{cor:minors} gives a map to the finite
classes at $T$ of rank $g\min(\deg R,\deg T)$, by subtracting this
kernel dimension from $g\deg R$.

\begin{corollary}[Point stabilization, cf.\ {\cite[Theorem A]{Price}}]
For every abelian variety $A/K$ one has $A(K_\infty)=A(K_N)$ for some
$N$. For a smooth projective geometrically integral curve of positive
genus the set of points in the tower also stabilizes. In genus at
least two it is finite.
\end{corollary}
\begin{proof}
The Kummer map injects $A(K_n)\otimes_{\Z}\Qp$ into
$\fH(K_n,V_pA)$ \cite[\S3]{BK}. By Corollary~\ref{cor:layer} the
ranks are bounded and eventually constant. By Ribet \cite{Ribet}
the torsion of $A(K_\infty)$ is finite, say killed by $b$. Once
the rank has stabilized at level $N_0$, the difference between a
point in the tower and any of its conjugates over $K_{N_0}$ is
torsion. Hence $bA(K_\infty)\subset A(K_{N_0})$. The image under
multiplication by $b$ is finitely generated by Mordell--Weil and
the kernel is finite. A finite set of generators is defined at a
single layer. If a curve has a point in the tower, use it at a finite
layer for the Abel--Jacobi embedding. Apply the result to the
Jacobian and then Faltings' finiteness theorem \cite{Faltings}.
\end{proof}

For comparison, Price's Theorem A and the Artin formula give a
different proof of the abelian variety nonvanishing just stated.
Let $F/K$ be a finite Galois field trivializing $\tau$ and put
$F_n=FK_n$. By \cite[Theorem A]{Price} the group $A(F_n)$ is already
defined over $F_N$ for all $n\ge N$. For large $n$ every primitive
$\omega$ is nontrivial on $\Gal(F_n/F_N)$, since the intersection of
$F_N$ with the rational cyclotomic tower is fixed and finite.
The restriction of $\tau\otimes\omega$ to that subgroup is a sum of
copies of a nontrivial character. Consequently
\[
   \Hom_{\Gal(F_n/K)}(\tau\otimes\omega,A(F_n)\otimes_{\Z}\C)=0 .
\]
By \cite[Theorem 1.1]{Artin} this dimension is the order at $1$,
using inertia invariants after tensoring. The argument also works
with the endomorphism idempotents in that theorem. Thus the point
stabilization and this special case of nonvanishing already follow
from earlier results. The localization argument applies to arbitrary
geometric coefficients and gives the ranks before passage to a group
of points.

The bound in this paper depends on the coefficient and on $p$.
Even for a fixed coefficient, the proof of nonvanishing of
\eqref{eq:det} does not locate its last exceptional level. An effective
bound would require quantitative control of the Laurent coefficients
or another way to bound the outermost zero.

\end{document}